\documentclass[b5paper, 10pt, abstract=true, captions=tableheading, numbers=noendperiod]{scrartcl}
\usepackage[english]{babel}

\usepackage[
  textwidth=136mm,
  textheight=205mm,
  headsep=10mm,
  top=18mm
]{geometry}

\usepackage{amsmath, amssymb, mathtools}
\usepackage{amsthm, thmtools}
\usepackage{mdframed}
\usepackage{mlmodern}
\usepackage{setspace}
\usepackage{xcolor}

\usepackage{microtype}
\usepackage{hyperref}
\hypersetup{linkbordercolor=red,
            urlbordercolor=blue,
            citebordercolor=blue,
            linkcolor=teal,
            urlcolor=cyan,
            citecolor=purple,
            colorlinks=true
}
\usepackage{cleveref}
\usepackage{enumerate}
\usepackage{graphicx}
\usepackage{adjustbox}
\usepackage{booktabs}
\usepackage{placeins}
\usepackage{tikz}
\usepackage{multirow}
\usepackage{cellspace}
\usetikzlibrary{arrows.meta, fit, backgrounds, calc, decorations.pathreplacing, positioning}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\definecolor{figPrimary}{HTML}{4477AA} 
\definecolor{figSecondary}{HTML}{EE6677} 
\definecolor{figTertiary}{HTML}{228833} 

\usepackage{csquotes}
\usepackage[backend=biber, sortcites=true, style=numeric-comp]{biblatex}
\theoremstyle{plain}

\newtheorem{lemma}{Lemma}

\newtheorem{proposition}{Proposition}
\newtheorem{remark}{Remark}

\theoremstyle{definition}

\declaretheorem[style=definition,qed=$\triangle$]{example}

\newtheorem{heuristic}{Heuristic}
\crefname{heuristic}{Heuristic}{Heuristics}
\crefname{assumption}{Assumption}{Assumptions}
\crefname{example}{Example}{Examples}

\setkomafont{section}{\normalfont\large\bfseries}
\renewcommand{\sectionformat}{\thesection\autodot\enskip}
\RedeclareSectionCommand[tocbeforeskip=0pt,tocentryformat=\normalfont\itshape,tocpagenumberformat=\normalfont,toclinefill=\TOCLineLeaderFill]{section}
\setkomafont{subsection}{\normalfont\normalsize\bfseries}

\setkomafont{paragraph}{\normalfont\bfseries}
\RedeclareSectionCommand[afterskip=-.5em]{paragraph}
\setkomafont{title}{\bfseries\boldmath}
\addtokomafont{title}{}
\setkomafont{subtitle}{\large}
\setkomafont{author}{\normalsize}
\setkomafont{date}{\small}
\addtokomafont{disposition}{\rmfamily}

\usepackage{dsfont, stmaryrd}
\usepackage{xfrac, faktor}
\newcommand{\FF}{\mathds{F}}
\newcommand{\EE}{\mathds{E}}

\newcommand{\ZZ}{\mathds{Z}}

\newcommand{\CC}{\mathds{C}}
\newcommand{\RR}{\mathds{R}}
\newcommand{\Ind}{\mathds{1}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\AGL}{\operatorname{AGL}}

\newcommand{\DFR}{\operatorname{DFR}}
\newcommand{\RS}{\operatorname{RS}}
\newcommand{\RM}{\operatorname{RM}}
\newcommand{\Trunc}{\operatorname{Trunc}}
\newcommand{\intrange}[2]{\llbracket #1,#2 \rrbracket}
\newcommand{\symbf}[1]{\boldsymbol{#1}}
\renewcommand{\vec}[1]{\symbf{#1}}
\newcommand{\mat}[1]{\symbf{#1}}

\newcommand*\email[1]{\texttt{#1}}
\setkomafont{publishers}{\small}

\begin{document}
\title{Correlations in HQC Decryption Noise: \\ Weak Keys and Gaps in DFR Models}
\date{December, 2026}
\author{Kirill Vedenev\thanks{%
    \begin{tabular}[t]{@{}l@{}}
      CryptoPro, Moscow, Russia \\
      Southern Federal University, Rostov-on-Don, Russia\\
      \email{vedenevk@yandex.ru}
    \end{tabular}%
  }
}
\publishers{}
\maketitle

\begin{abstract}
HQC is a code-based key encapsulation mechanism whose IND-CCA2 security requires a negligible decryption failure rate (DFR). Because exact analysis of the decryption noise is intractable, existing DFR bounds are proved in simplified models such as Model~2 of the HQC specification, which treats the noise distribution as invariant under coordinate permutations. We show that Model~2 misses strong correlations produced by cyclic polynomial multiplication: across all three HQC parameter sets, we prove that every nonzero-frequency complex Fourier coefficient of the integer noise products has a much heavier tail than under Model~2. Because HQC's inner code blocks occupy contiguous intervals of the ring, large low-frequency components raise the error rate on roughly half of all blocks at once without increasing the expected total weight. Combining this analysis with single-block simulations gives heuristic outer-threshold failure estimates of $2^{-120.4}$ (HQC-1), $2^{-172.5}$ (HQC-3), and $2^{-225.5}$ (HQC-5). All three lie above the specification's Model~2 bounds by factors of $2^{7.5}$, $2^{23.9}$, and $2^{31.5}$. Finally, we describe a class of weak keys whose secret polynomials have large low-frequency Fourier coefficients; these keys have far higher failure rates than Model~2 predicts and account for almost all of this excess.
\end{abstract}

\section{Introduction}
\label{sec:intro}

The IND-CCA2 security of HQC~\cite{ABDGZ18,AADGLZ24} under the Fujisaki--Okamoto transformation~\cite{FO99,HHK17} depends on its decryption failure rate (DFR). Decryption failures correlate with the secret key and enable reaction and failure-boosting attacks~\cite{GJS16,DGJNVV19}, including a key-recovery attack on HQC~\cite{GJ20}. Version~5.1 of the HQC specification~\cite{HQC26} therefore targets $\DFR < 2^{-128}$, $2^{-192}$, and $2^{-256}$ for HQC-1, HQC-3, and HQC-5. Because direct simulation cannot reach such probabilities, DFR guarantees are proved as upper bounds in a simplified probabilistic model of the decryption noise.

Decrypting an HQC ciphertext leaves an error vector $\vec{z} = \vec{x}\cdot\vec{r}_2 + \vec{y}\cdot\vec{r}_1 + \vec{e}$ in $\FF_2[X]/(X^n - 1)$ for an odd prime~$n$. The five vectors $\vec{x}, \vec{y}, \vec{r}_1, \vec{r}_2, \vec{e}$ are mutually independent and uniform over binary vectors of fixed low Hamming weight: weight $\omega$ for the secret polynomials $\vec{x}, \vec{y}$, weight $\omega_r$ for the encryption randomness $\vec{r}_1, \vec{r}_2$, and weight $\omega_e = \omega_r$ for $\vec{e}$~\cite{HQC26}. Early analyses~\cite{ABDGZ18,AADGLZ24} used \emph{Model~1}, which treats the $n$ coordinates of $\vec{z}$ as independent bits with the exact single-coordinate probability $\Pr[z_c = 1]$ for each $c \in \ZZ_n$. Subsequent work showed that the coordinates of $\vec{z}$ are dependent and that Model~1 overestimates the variance of the total Hamming weight $\wt(\vec{z})$~\cite{Kaw20,BRW25,ElA25,MTV25}. As a result, Model~1 yields DFR bounds that lie above the version~5.1 targets.

To capture the concentration of $\wt(\vec{z})$, Bitzer et~al.~\cite{BDMPRW26} introduced \emph{Model~2}, adopted in specification version~5.1~\cite{HQC26}. When we lift $\vec{x}, \vec{y}, \vec{r}_1, \vec{r}_2$ to $\ZZ[X]/(X^n - 1)$ with coefficients in $\{0, 1\}$, we obtain the integer sum $\vec{N} := \vec{x}\cdot\vec{r}_2 + \vec{y}\cdot\vec{r}_1$ before reduction modulo~$2$. In each product, every coordinate $(\vec{x}\cdot\vec{r}_2)_c = \sum_{j \in \ZZ_n} x_j (r_2)_{c - j}$ (and similarly for $\vec{y}\cdot\vec{r}_1$) counts the overlap of a random $\omega$-subset and a random $\omega_r$-subset of $\ZZ_n$, so it follows a $\operatorname{Hypergeometric}(n, \omega, \omega_r)$ distribution. Moreover, the $n$ coordinates of each product always sum to $\omega\omega_r$. For each product, Model~2 starts from $n$ independent copies of this hypergeometric marginal and conditions on their sum equaling $\omega\omega_r$. Adding the two resulting independent integer vectors forms a surrogate $\vec{N}_{\mathrm{M2}}$ for $\vec{N}$, and reducing $\vec{N}_{\mathrm{M2}} + \vec{e}$ modulo~$2$ gives the Model~2 error vector.

In Model~2, both the independent draws and the sum constraint are symmetric across coordinates. Consequently, the error distribution under Model~2 is invariant under arbitrary permutations of $\ZZ_n$, and the same holds for every weight-based model~\cite{ElA25,MTV25,BDMPRW26,ABP26}. In HQC, however, the distribution of $\vec{z}$ is invariant only under cyclic shifts and invertible scalings modulo~$n$, not under arbitrary permutations. HQC's concatenated code uses $n_1$ inner blocks (each a duplicated Reed--Muller codeword) placed on contiguous intervals covering almost all of $\ZZ_n$. Its outer Reed--Solomon decoder corrects up to $t$ wrong blocks, so existing DFR analyses~\cite{HQC26,BDMPRW26} certify the version~5.1 targets through the standard upper bound $\DFR \le \Pr[\text{at least } t + 1 \text{ wrong blocks}]$.\footnote{This bound can be strict: with more than $t$ wrong blocks, decryption still succeeds whenever the systematic decoder leaves all message symbols intact (Remark~\ref{rem:rs-parity}).} Because arbitrary permutations break this contiguous layout whereas cyclic multiplication respects the cyclic order of $\ZZ_n$, a model can match the distribution of $\wt(\vec{z})$ and still mispredict how often many blocks fail together. A similar mismatch between coordinate dependencies and error-correcting codes caused large DFR underestimations in lattice-based schemes~\cite{DVV19}.

\subsection{Contributions}

We show that cyclic multiplication in HQC concentrates errors onto roughly half of the contiguous inner blocks far more often than Model~2 predicts, without increasing the expected total Hamming weight relative to an even spread. All HQC probabilities below are taken over the uniform independent key and randomness $(\vec{x}, \vec{y}, \vec{r}_1, \vec{r}_2, \vec{e})$, unless we condition on the key.

\begin{itemize}
  \item \emph{Multi-block failure estimates.} We evaluate $\vec{N}$ at complex $n$-th roots of unity and combine the resulting variation in error rates across blocks with direct simulations of the inner Reed--Muller decoder (Section~\ref{sec:block-failures}). The resulting heuristic estimates for the probability of at least $t + 1$ wrong blocks out of $n_1$ are $2^{-120.4}$ for HQC-1, $2^{-172.5}$ for HQC-3, and $2^{-225.5}$ for HQC-5 (Tables~\ref{tab:intro-summary} and~\ref{tab:hqc-fourier-comparison}). All three lie above the version~5.1 targets and exceed the specification's Model~2 upper bounds ($2^{-127.9}$, $2^{-196.4}$, and $2^{-257.0}$, which use a conservative analytic single-block union bound) by factors of $2^{7.5}$, $2^{23.9}$, and $2^{31.5}$. Against a calibrated Model~2 baseline (denoted Model~2$^*$ in Section~\ref{sec:block-failures}) that uses the same simulated single-block error rates ($2^{-130.7}$, $2^{-198.1}$, and $2^{-261.7}$), our Fourier estimates are larger by factors of $2^{10.3}$, $2^{25.6}$, and $2^{36.2}$.
  \item \emph{Proved tail separation.} Set $\zeta := e^{2\pi\mathrm{i}/n}$. For each $f \in \ZZ_n$, define the $f$-th Fourier coefficient $\widehat{N}(f) := \vec{N}(\zeta^f) = \sum_{c \in \ZZ_n} N_c \zeta^{fc}$, and define its Model~2 counterpart $\widehat{N}_{\mathrm{M2}}(f)$ analogously. Because $n$ is prime, $|\widehat{N}(f)|$ has one common distribution across all nonzero $f \in \{1, \dots, n - 1\}$, and $|\widehat{N}_{\mathrm{M2}}(f)|$ has another (Section~\ref{sec:dft-blocks}). For each parameter set, let $A^\star$ be the large threshold that governs our $f = 1$ multi-block failure estimate (explained in Section~\ref{sec:block-failures} and listed in Tables~\ref{tab:certified-fourier-bounds}--\ref{tab:certified-fourier-bounds-hqc5}). Across all three parameter sets and every nonzero~$f$, we prove non-asymptotic bounds showing that $\Pr[|\widehat{N}(f)| \ge A^\star] / \Pr[|\widehat{N}_{\mathrm{M2}}(f)| \ge A^\star]$ is at least $2^{327.6}$ for HQC-1, $2^{796.9}$ for HQC-3, and $2^{1\,368.2}$ for HQC-5 (Appendix~\ref{app:fourier-bounds}).
  \item \emph{Weak keys.} Define $\widehat{x}(f)$ and $\widehat{y}(f)$ analogously to $\widehat{N}(f)$. When we condition our Fourier multi-block estimate on the secret key $(\vec{x}, \vec{y})$, almost all of the excess failure probability above Model~2 concentrates on rare weak keys for which $|\widehat{x}(f)|^2 + |\widehat{y}(f)|^2$ is unusually large at some low frequency~$f$ (Section~\ref{sec:weak-keys}). Unlike the weak keys of QC-MDPC codes, which arise from iterative decoding~\cite{SV20}, this weakness comes directly from cyclic multiplication in $\ZZ[X]/(X^n - 1)$. We also analyze offline ciphertext filtering, in which an adversary targeting a fixed public key searches locally for ciphertexts whose encryption randomness has large low-frequency Fourier coefficients; under the Fujisaki--Okamoto transformation, this filtering lowers the security margin of individual weak keys while leaving random-key security intact.
\end{itemize}

These results isolate one concrete mechanism, namely low-frequency complex Fourier components of the integer noise, that permutation-invariant models fail to capture. Whether cyclic multiplication introduces additional correlation mechanisms that also affect HQC's DFR remains open (Section~\ref{sec:conclusion}).

\begin{table}[!htbp]
\centering
\small
\setlength{\tabcolsep}{5pt}
\caption{Summary of outer-threshold results for HQC-1, HQC-3, and HQC-5 ($t + 1$ wrong blocks out of $n_1$). Model~2 is the specification's analytic bound; Fourier is our heuristic estimate (Section~\ref{sec:block-failures}), and Ratio is Fourier divided by Model~2.}
\label{tab:intro-summary}
\begin{tabular}{@{}lccccc@{}}
\toprule
Parameter set & $(t + 1)/n_1$ & Target & Model~2 & Fourier & Ratio \\
\midrule
HQC-1 & $16/46$ & $< 2^{-128}$ & $2^{-127.9}$ & $2^{-120.4}$ & $2^{7.5}$  \\
HQC-3 & $17/56$ & $< 2^{-192}$ & $2^{-196.4}$ & $2^{-172.5}$ & $2^{23.9}$ \\
HQC-5 & $30/90$ & $< 2^{-256}$ & $2^{-257.0}$ & $2^{-225.5}$ & $2^{31.5}$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Organization}

Section~\ref{sec:prelim} fixes notation, recalls HQC and its decoder, and defines Model~1 and Model~2. Section~\ref{sec:spectral} develops the spectral analysis of the decryption noise, from an even--odd toy ring to complex roots of unity and the Fourier tail gap. Section~\ref{sec:block-failures} combines this analysis with single-block simulations to estimate multi-block failure probabilities for HQC-1, HQC-3, and HQC-5. Section~\ref{sec:weak-keys} analyzes weak-key concentration and offline ciphertext filtering. Section~\ref{sec:conclusion} concludes with five open directions. Appendix~\ref{app:gauss-integral} evaluates an auxiliary Gaussian tail integral used in Section~\ref{sec:spectral}, and Appendix~\ref{app:fourier-bounds} proves the non-asymptotic single-frequency tail bounds and summarizes our formalization of the theory and the HQC-1 separation in Lean~4~\cite{MU21} using Mathlib~\cite{Mathlib20}. 

\section{Preliminaries}
\label{sec:prelim}
\subsection{Notation}
\label{sec:notation}

For integers $a \le b$, we write $\intrange{a}{b} := \{a, a + 1, \dots, b\}$. For an integer $n \ge 1$, $\ZZ_n := \ZZ / n\ZZ$ denotes the ring of residues modulo~$n$ (identified with $\intrange{0}{n - 1}$ when indexing vectors); when $n$ is prime, $\FF_n^\times := \ZZ_n \setminus \{0\}$ is its multiplicative group. Bold lowercase letters ($\vec{a}, \vec{x}, \vec{z}$) denote vectors and polynomials identified with their coordinate vectors, and bold uppercase letters ($\mat{G}, \mat{H}_{128}, \mat{W}$) denote matrices. For a binary vector $\vec{a} \in \FF_2^n$, its support is $\supp(\vec{a}) := \{c \in \ZZ_n : a_c \neq 0\}$ and its Hamming weight is $\wt(\vec{a}) := |\supp(\vec{a})|$.

Complex conjugation is denoted by $\overline{z}$. For $\vec{a}, \vec{b} \in \CC^d$, we use the Hermitian inner product $\langle \vec{a}, \vec{b} \rangle := \sum_{j = 1}^{d} a_j \overline{b_j}$ and Euclidean norm $\|\vec{a}\| := \sqrt{\langle \vec{a}, \vec{a} \rangle}$. For a polynomial or Laurent polynomial $P(T) = \sum_j p_j T^j$, $[T^j]P(T) := p_j$ extracts the coefficient of~$T^j$ and $[T^{\ge m}]P(T) := \sum_{j \ge m} p_j$; multivariate coefficient extraction $[z_1^w z_2^k]$ is defined analogously. Finally, $\Ind\{E\}$ denotes the indicator random variable of an event~$E$, and $\Pr[\cdot]$, $\EE[\cdot]$, and $\Var(\cdot)$ denote probability, expectation, and variance.

\subsection{HQC}
\label{sec:hqc}

Decryption failures of HQC occur solely in its underlying public-key encryption scheme $\text{HQC-PKE}$, which we recall below from specification version~5.1~\cite{HQC26}.

\paragraph{Ring and encryption scheme.}
Fix a prime integer $n$ such that $2$ is a primitive root modulo~$n$ (equivalently, $(X^n - 1)/(X - 1)$ is irreducible over~$\FF_2$), and consider the quotient polynomial ring
\begin{equation}
  \mathcal{R} := \FF_2[X]/(X^n - 1).
\end{equation}
We identify each polynomial $\sum_{j=0}^{n-1} a_j X^j \in \mathcal{R}$ with its coordinate vector $\vec{a} = (a_0, \dots, a_{n-1}) \in \FF_2^n$, indexed by $\ZZ_n$. Under this identification, multiplication in $\mathcal{R}$ is cyclic convolution modulo~$2$:
\begin{equation}\label{eq:ring-mul}
  (\vec{a} \cdot \vec{b})_c = \sum_{\substack{i, j \in \ZZ_n \\ i + j = c}} a_i b_j \qquad (c \in \ZZ_n).
\end{equation}
For an integer $w \in \intrange{0}{n}$, let $\mathcal{R}_w := \{\vec{a} \in \mathcal{R} : \wt(\vec{a}) = w\}$ denote the set of elements of Hamming weight~$w$. For a code length $\ell \le n$, define the $\FF_2$-linear truncation map
\begin{equation}
  \Trunc_\ell \colon \mathcal{R} \to \FF_2^\ell, \qquad (a_0, \dots, a_{n-1}) \mapsto (a_0, \dots, a_{\ell - 1}),
\end{equation}
which retains the first $\ell$ coordinates.

For a message byte-length $k$, let $\mathcal{C} \subseteq \FF_2^\ell$ be a public binary linear $[\ell, 8k]$ code with generator matrix $\mat{G} \in \FF_2^{8k \times \ell}$ and decoding algorithm $\mathcal{D} \colon \FF_2^\ell \to \FF_2^{8k}$, and fix integer weight parameters $\omega, \omega_r, \omega_e$. At the algebraic level (omitting symmetric seed expansion), $\text{HQC-PKE}$ consists of three algorithms:
\begin{itemize}
  \item \textbf{KeyGen:} Sample $\vec{h} \in \mathcal{R}$ and $\vec{x}, \vec{y} \in \mathcal{R}_\omega$ independently and uniformly, and set $\vec{s} = \vec{x} + \vec{h} \cdot \vec{y}$. The public key is $(\vec{h}, \vec{s})$ and the secret key is $(\vec{x}, \vec{y})$.
  \item \textbf{Encrypt:} Given $(\vec{h}, \vec{s})$ and a message $\vec{m} \in \FF_2^{8k}$, sample $\vec{r}_1, \vec{r}_2 \in \mathcal{R}_{\omega_r}$ and $\vec{e} \in \mathcal{R}_{\omega_e}$ independently and uniformly, and output the ciphertext $(\vec{u}, \vec{v}) \in \mathcal{R} \times \FF_2^\ell$ defined by
  \begin{equation}
    \vec{u} = \vec{r}_1 + \vec{h} \cdot \vec{r}_2, \qquad
    \vec{v} = \vec{m}\mat{G} + \Trunc_\ell(\vec{s} \cdot \vec{r}_2 + \vec{e}).
  \end{equation}
  \item \textbf{Decrypt:} Given $(\vec{x}, \vec{y})$ and $(\vec{u}, \vec{v})$, compute $\vec{w} = \vec{v} + \Trunc_\ell(\vec{u} \cdot \vec{y}) \in \FF_2^\ell$ and output $\widehat{\vec{m}} = \mathcal{D}(\vec{w})$.
\end{itemize}
Since $\mathcal{R}$ is commutative of characteristic~$2$ and $\Trunc_\ell$ is $\FF_2$-linear, substituting $\vec{s} = \vec{x} + \vec{h} \cdot \vec{y}$ and $\vec{u} = \vec{r}_1 + \vec{h} \cdot \vec{r}_2$ gives
\begin{align}
  \vec{w}
  &= \vec{m}\mat{G} + \Trunc_\ell\bigl((\vec{x} + \vec{h} \cdot \vec{y}) \cdot \vec{r}_2 + \vec{e} + (\vec{r}_1 + \vec{h} \cdot \vec{r}_2) \cdot \vec{y}\bigr) \nonumber \\
  &= \vec{m}\mat{G} + \Trunc_\ell(\vec{z}), \label{eq:dec-input}
\end{align}
where the decryption noise vector is
\begin{equation}\label{eq:dec-noise}
  \vec{z} := \vec{x} \cdot \vec{r}_2 + \vec{y} \cdot \vec{r}_1 + \vec{e} \in \mathcal{R}.
\end{equation}
The public element $\vec{h}$ cancels identically, so decryption recovers $\vec{m}$ if and only if $\mathcal{D}(\vec{m}\mat{G} + \Trunc_\ell(\vec{z})) = \vec{m}$.

\paragraph{Concatenated code and ring-to-block layout.}
The public code $\mathcal{C}$ is a serial concatenation of an outer Reed--Solomon code and an inner duplicated Reed--Muller code:
\begin{itemize}
  \item The \emph{outer code} $\mathcal{C}_1 = \RS[n_1, k, d_1]$ over $\FF_{2^8}$ is a shortened Reed--Solomon code of length $n_1$, dimension $k$ (encoding $k$ bytes, or $8k$ bits), minimum distance \mbox{$d_1 = n_1 - k + 1$}, and error-correcting capacity
  \begin{equation}
    t := \left\lfloor \frac{d_1 - 1}{2} \right\rfloor = \left\lfloor \frac{n_1 - k}{2} \right\rfloor.
  \end{equation}
  In the specification's systematic encoding, the $n_1 - k$ parity bytes occupy positions $0, \dots, n_1 - k - 1$ and the $k$ message bytes occupy positions $n_1 - k, \dots, n_1 - 1$.
  \item The \emph{inner code} $\mathcal{C}_2$ is a binary $[n_2, 8, n_2/2]$ code with $n_2 = 128\nu$ and multiplicity $\nu \in \{3, 5\}$. Each byte $a \in \FF_{2^8} \cong \FF_2^8$ is first encoded into a $128$-bit codeword $\vec{c}(a)$ of the first-order Reed--Muller code $\RM(1, 7)$, which is a binary $[128, 8, 64]$ code. Repeating $\vec{c}(a)$ consecutively $\nu$ times then forms the $n_2$-bit block $(\vec{c}(a), \dots, \vec{c}(a)) \in \FF_2^{n_2}$.
\end{itemize}
Concatenating $\mathcal{C}_1$ and $\mathcal{C}_2$ yields a binary linear code $\mathcal{C} \subseteq \FF_2^\ell$ of length $\ell = n_1 n_2 < n$ and dimension $8k$. HQC places the $n_1$ inner blocks onto contiguous intervals of $\ZZ_n$:
\begin{equation}\label{eq:blocks}
  B_i := \intrange{i n_2}{(i + 1)n_2 - 1} \subset \ZZ_n \qquad (i \in \intrange{0}{n_1 - 1}),
\end{equation}
so that block $B_i$ contains the inner codeword for the $i$-th Reed--Solomon symbol, while the final $n - \ell$ positions $\intrange{\ell}{n - 1}$ are discarded by $\Trunc_\ell$. Figure~\ref{fig:hqc-layout} illustrates this coordinate layout on $\ZZ_n$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\footnotesize, >=Stealth]
  \fill[figTertiary!14] (0, 0) rectangle (7.4, 0.72);
  \fill[figPrimary!14] (7.4, 0) rectangle (11.4, 0.72);
  \fill[figSecondary!20] (11.4, 0) rectangle (12.4, 0.72);
  \fill[figTertiary!35] (2.3, 0) rectangle (3.3, 0.72);

  \draw (0, 0) rectangle (12.4, 0.72);
  \draw[thick] (7.4, 0) -- (7.4, 0.72);
  \draw[thick] (11.4, 0) -- (11.4, 0.72);
  \foreach \x in {1.0, 2.3, 3.3, 5.85, 8.75, 10.05} {
    \draw[black!60] (\x, 0) -- (\x, 0.72);
  }

  \node at (0.50, 0.36) {$B_0$};
  \node at (1.65, 0.36) {$\cdots$};
  \node at (2.80, 0.36) {$B_i$};
  \node at (4.575, 0.36) {$\cdots$};
  \node at (6.625, 0.36) {$B_{n_1-k-1}$};
  \node at (8.075, 0.36) {$B_{n_1-k}$};
  \node at (9.40, 0.36) {$\cdots$};
  \node at (10.725, 0.36) {$B_{n_1-1}$};

  \foreach \x in {0, 11.4, 12.4} {
    \draw (\x, 0) -- (\x, -0.08);
  }
  \node[anchor=north] at (0, -0.10) {\scriptsize $0$};
  \node[anchor=north east, xshift=4pt] at (11.4, -0.10) {\scriptsize $\ell = n_1 n_2$};
  \node[anchor=north] at (12.4, -0.10) {\scriptsize $n$};

  \draw[decorate, decoration={brace, amplitude=4pt}] (0, 0.82) -- (7.4, 0.82)
    node[midway, above=4pt] {$\RS$ parity ($n_1 - k$ blocks)};
  \draw[decorate, decoration={brace, amplitude=4pt}] (7.4, 0.82) -- (11.4, 0.82)
    node[midway, above=4pt] {$\RS$ message ($k$ blocks)};
  \draw[decorate, decoration={brace, amplitude=3pt}] (11.4, 0.82) -- (12.4, 0.82)
    node[midway, above=4pt, align=center] {\scriptsize trunc.\\[-2pt]\scriptsize ($n{-}\ell$)};

  \draw[dashed, ->, black!65] (12.4, 0.36) -- (12.72, 0.36) -- (12.72, 1.98)
    -- (-0.32, 1.98) -- (-0.32, 0.36) -- (0, 0.36);
  \node[fill=white, inner sep=1.5pt, text=black!75] at (6.2, 1.98) {\scriptsize cyclic wrap modulo $n$ on $\ZZ_n$};

  \draw[black!50, densely dotted] (2.3, 0) -- (0.6, -1.08);
  \draw[black!50, densely dotted] (3.3, 0) -- (8.4, -1.08);

  \fill[figTertiary!18] (0.6, -1.68) rectangle (8.4, -1.08);
  \draw (0.6, -1.68) rectangle (8.4, -1.08);
  \draw (3.6, -1.68) -- (3.6, -1.08);
  \draw (5.4, -1.68) -- (5.4, -1.08);
  \node at (2.1, -1.38) {$\vec{c}(a_i) \in \RM(1,7)$};
  \node at (4.5, -1.38) {$\cdots$};
  \node at (6.9, -1.38) {$\vec{c}(a_i) \in \RM(1,7)$};

  \draw[decorate, decoration={brace, mirror, amplitude=4pt}] (0.6, -1.78) -- (8.4, -1.78)
    node[midway, below=4pt] {block $B_i$: $\nu$ consecutive $128$-bit copies ($n_2 = 128\nu$ bits)};
\end{tikzpicture}
\caption{Embedding of the concatenated $\RS$--$\RM$ codeword into the cyclic index set $\ZZ_n$. The first $\ell = n_1 n_2$ coordinates partition into $n_1$ contiguous blocks $B_0, \dots, B_{n_1-1}$, with $n_1 - k$ parity blocks followed by $k$ message blocks, and the last $n - \ell$ coordinates are discarded by $\Trunc_\ell$.}
\label{fig:hqc-layout}
\end{figure}

\paragraph{Two-stage decoder.}
HQC decodes a received word $\vec{w} \in \FF_2^\ell$ in two stages:
\begin{enumerate}
  \item \emph{Inner maximum-likelihood decoding.} Map the bits of $\vec{w}$ in block $B_i$ to signs using BPSK ($0 \mapsto +1$, $1 \mapsto -1$). Add the $\nu$ consecutive segments of length~$128$ coordinatewise to obtain $\vec{\eta}^{(i)} \in \ZZ^{128}$. Each codeword of $\mathcal{C}_2$ consists of $\nu$ copies of the same $\RM(1, 7)$ codeword. To score the full codeword on $B_i$ (agreements minus disagreements), take the inner product of $\vec{\eta}^{(i)}$ with the BPSK image of one copy.

  To perform maximum-likelihood $\RM(1, 7)$ decoding on $\vec{\eta}^{(i)}$, define the Sylvester--Hadamard matrices recursively by
  \begin{equation}
    \mat{H}_1 = (1), \qquad
    \mat{H}_{2N} = \begin{pmatrix} \mat{H}_N & \mat{H}_N \\ \mat{H}_N & -\mat{H}_N \end{pmatrix}.
  \end{equation}
  Under BPSK, the $256$ codewords of $\RM(1, 7)$ are exactly the rows of
  \begin{equation}
    \mat{M} := \begin{pmatrix} \mat{H}_{128} \\ -\mat{H}_{128} \end{pmatrix},
  \end{equation}
  and the $8$-bit binary representation of each row index in $\intrange{0}{255}$ is the corresponding message byte. The $256$ similarity scores with $\mathcal{C}_2$ are therefore the entries of $\mat{M}\vec{\eta}^{(i)}$. By symmetry, we compute only the top half $\mat{H}_{128}\vec{\eta}^{(i)}$ in $O(N \log N)$ operations for $N = 128$ using the recursive structure of $\mat{H}_{128}$ (the fast Walsh--Hadamard transform), pick an entry of maximum absolute value (breaking ties deterministically~\cite{HQC26}), and recover the decoded byte from its index in $\intrange{0}{127}$ and sign (top versus bottom half).
  \item \emph{Outer bounded-distance decoding.} The $n_1$ recovered bytes are passed to a bounded-distance decoder for $\mathcal{C}_1 = \RS[n_1, k, d_1]$, which corrects any pattern of at most $t$ symbol errors and returns a $k$-byte message $\widehat{\vec{m}} \in \FF_2^{8k}$.
\end{enumerate}

\paragraph{Decryption failure rate and parameters.}
Draw $(\vec{x}, \vec{y}, \vec{r}_1, \vec{r}_2, \vec{e}, \vec{m})$ independently and uniformly from
\begin{equation}
  \mathcal{R}_\omega^2 \times \mathcal{R}_{\omega_r}^2 \times \mathcal{R}_{\omega_e} \times \FF_2^{8k}.
\end{equation}
Because $\vec{h}$ cancels in~\eqref{eq:dec-input}, the \emph{decryption failure rate} of $\text{HQC-PKE}$ is
\begin{equation}\label{eq:dfr-def}
  \DFR := \Pr\bigl[\mathcal{D}\bigl(\vec{m}\mat{G} + \Trunc_\ell(\vec{z})\bigr) \neq \vec{m}\bigr],
  \qquad \vec{z} = \vec{x} \cdot \vec{r}_2 + \vec{y} \cdot \vec{r}_1 + \vec{e}.
\end{equation}
Since the outer Reed--Solomon decoder corrects every pattern of at most $t$ wrong symbols, decryption can fail only if at least $t + 1$ inner blocks decode to a wrong byte:
\begin{equation}\label{eq:dfr-block-bound}
  \DFR \le \Pr[\text{at least } t + 1 \text{ blocks decode wrongly}].
\end{equation}

\begin{remark}[Outer decoding beyond radius $t$]
\label{rem:rs-parity}
The inequality in~\eqref{eq:dfr-block-bound} is strict. In the specification's systematic encoding~\cite{HQC26}, the $k$ message bytes occupy the last $k$ positions, and the Reed--Solomon decoder applies corrections only at those $k$ message positions. Consequently, when more than $t$ inner blocks decode wrongly but every wrong block lies among the first $n_1 - k$ parity positions, the decoder leaves the message positions unchanged---and thus returns $\vec{m}$ intact---whenever it does not apply a spurious correction at a message position.
\end{remark}

Table~\ref{tab:hqc-params} lists the three parameter sets of HQC specification version~5.1~\cite{HQC26} together with their stated $\DFR$ targets.

\begin{table}[t]
\centering
\small
\setlength{\tabcolsep}{3.8pt}
\caption{Parameters of HQC specification version~5.1~\cite{HQC26}. Here $\lambda = 8k$ is the message bit-length (security parameter), and $\ell = n_1 n_2$ leaves $n - \ell \in \{5, 11, 37\}$ truncated bits.}
\label{tab:hqc-params}
\begin{tabular}{lrrrrrrrrrc}
\toprule
Parameter set & $\lambda$ & $n$ & $n_1$ & $k$ & $t$ & $\nu$ & $n_2$ & $\omega$ & $\omega_r = \omega_e$ & Target $\DFR$ \\
\midrule
HQC-1 & $128$ & $17\,669$ & $46$ & $16$ & $15$ & $3$ & $384$ & $67$ & $76$ & $< 2^{-128}$ \\
HQC-3 & $192$ & $35\,851$ & $56$ & $24$ & $16$ & $5$ & $640$ & $101$ & $114$ & $< 2^{-192}$ \\
HQC-5 & $256$ & $57\,637$ & $90$ & $32$ & $29$ & $5$ & $640$ & $132$ & $150$ & $< 2^{-256}$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Error models}
\label{sec:error-models}

Evaluating the decryption failure rate~\eqref{eq:dfr-def} directly on the HQC noise $\vec{z} = \vec{x} \cdot \vec{r}_2 + \vec{y} \cdot \vec{r}_1 + \vec{e}$ is intractable at probabilities around $2^{-128}$ to $2^{-256}$. To obtain analytic upper bounds, the HQC specification replaces $\vec{z}$ by two surrogate models~\cite{HQC26}.

\paragraph{Model 1 (independent coordinates).}
Model~1 approximates the HQC noise $\vec{z}$ by a binary symmetric channel $\operatorname{BSC}(p^*)$: it computes the exact single-coordinate marginal $p^* := \Pr[z_c = 1]$ and then treats all $n$ coordinates as mutually independent~\cite{HQC26}.

To compute $p^*$, fix any coordinate $c \in \ZZ_n$. The entry $(\vec{x} \cdot \vec{r}_2)_c$ is the parity of the intersection size $|\supp(\vec{x}) \cap (c - \supp(\vec{r}_2))|$, which follows the hypergeometric distribution
\begin{equation}\label{eq:hyp-marginal}
  p_j := \frac{\binom{\omega}{j}\binom{n - \omega}{\omega_r - j}}{\binom{n}{\omega_r}}
  \qquad \bigl(j \in \intrange{0}{\min(\omega, \omega_r)}\bigr).
\end{equation}
Thus $\tilde{p} := \Pr[(\vec{x} \cdot \vec{r}_2)_c = 1] = \sum_{j \text{ odd}} p_j$. Since the three summands $\vec{x} \cdot \vec{r}_2$, $\vec{y} \cdot \vec{r}_1$, and $\vec{e}$ are mutually independent with $\Pr[e_c = 1] = \omega_e / n$, multiplying their parity expectations $\EE[(-1)^{(\cdot)_c}] = 1 - 2\Pr[(\cdot)_c = 1]$ gives the exact marginal bit-error probability
\begin{equation}\label{eq:pstar}
  p^* := \Pr[z_c = 1] = \frac{1 - (1 - 2\tilde{p})^2 \bigl(1 - 2\omega_e / n\bigr)}{2}.
\end{equation}

Model~1 replaces $\vec{z}$ by a vector $\vec{z}_{\mathrm{M1}} \in \mathcal{R}$ whose $n$ coordinates are i.i.d.\ $\operatorname{Bernoulli}(p^*)$ random variables, and we write $\DFR_{\mathrm{M1}}$ for the decryption failure rate~\eqref{eq:dfr-def} with $\vec{z}_{\mathrm{M1}}$ in place of $\vec{z}$. Because the $n_1$ blocks $B_0, \dots, B_{n_1 - 1}$ are disjoint and decoded separately, their inner block-decoding failures are independent Bernoulli trials with the same probability $q_{\mathrm{M1}}$. Applying the outer bound~\eqref{eq:dfr-block-bound} together with an analytic upper bound $p_{\mathrm{blk}} \ge q_{\mathrm{M1}}$ (obtained in~\cite{HQC26} via a union bound over the codewords of $\mathcal{C}_2$) yields
\begin{equation}\label{eq:dfr-m1}
  \DFR_{\mathrm{M1}}
  \le \sum_{j = t + 1}^{n_1} \binom{n_1}{j} q_{\mathrm{M1}}^j (1 - q_{\mathrm{M1}})^{n_1 - j}
  \le \sum_{j = t + 1}^{n_1} \binom{n_1}{j} p_{\mathrm{blk}}^j (1 - p_{\mathrm{blk}})^{n_1 - j}.
\end{equation}
However, treating the coordinates as independent ignores the fixed Hamming weights of $\vec{x}, \vec{y}, \vec{r}_1, \vec{r}_2, \vec{e}$. Consequently, $\wt(\vec{z}_{\mathrm{M1}}) \sim \operatorname{Bin}(n, p^*)$ has variance $n p^*(1 - p^*)$, which substantially overestimates $\Var(\wt(\vec{z}))$ for the actual HQC noise~\cite{BRW25,ElA25,MTV25,BDMPRW26}. Our evaluation of the Model~1 bound~\eqref{eq:dfr-m1} exceeds the version~5.1 target for each parameter set (Table~\ref{tab:spec-models}).

\paragraph{Model 2 (fixed integer totals).}
To capture the weight concentration that Model~1 misses, Bitzer et al.~\cite{BDMPRW26} introduced Model~2, which specification version~5.1 uses for its DFR bounds~\cite[Section~6.1.4]{HQC26}. Instead of treating noise bits as independent, Model~2 models the integer polynomial products before reduction modulo~$2$ and enforces their exact coordinate sums.

Specifically, lift the coefficients of $\vec{x}, \vec{y}, \vec{r}_1, \vec{r}_2$ from $\FF_2$ to $\{0, 1\} \subset \ZZ$, and let $\vec{N}_1, \vec{N}_2 \in \ZZ_{\ge 0}^n$ be the coordinate vectors of the products $\vec{x} \cdot \vec{r}_2$ and $\vec{y} \cdot \vec{r}_1$ evaluated in $\ZZ[X]/(X^n - 1)$. Reducing modulo~$2$ recovers the HQC noise $\vec{z} \equiv \vec{N}_1 + \vec{N}_2 + \vec{e} \pmod 2$. Each coordinate $(\vec{N}_1)_c = |\supp(\vec{x}) \cap (c - \supp(\vec{r}_2))|$ (and likewise $(\vec{N}_2)_c$) has the hypergeometric marginal~\eqref{eq:hyp-marginal}. Evaluating each product polynomial at $X = 1$ shows that its $n$ integer coordinates always sum to a fixed constant:
\begin{equation}\label{eq:fixed-totals}
  \sum_{c \in \ZZ_n} (\vec{N}_1)_c = \sum_{c \in \ZZ_n} (\vec{N}_2)_c = \omega \omega_r.
\end{equation}

Model~2 preserves this fixed-sum constraint while discarding all further structure of cyclic convolution. Let $(H_c)_{c \in \ZZ_n}$ be $n$ i.i.d.\ random variables with the hypergeometric distribution~\eqref{eq:hyp-marginal} ($\Pr[H_c = j] = p_j$, with $p_j := 0$ for $j > \min(\omega, \omega_r)$). Model~2 replaces $\vec{N}_1$ and $\vec{N}_2$ by independent integer vectors $\widetilde{\vec{N}}_1, \widetilde{\vec{N}}_2 \in \ZZ_{\ge 0}^n$, each distributed as $(H_c)_{c \in \ZZ_n}$ conditioned on having coordinate sum $\omega \omega_r$: for each $i \in \{1, 2\}$ and every $\vec{a} = (a_0, \dots, a_{n-1}) \in \ZZ_{\ge 0}^n$ with $\sum_{c \in \ZZ_n} a_c = \omega \omega_r$,
\begin{equation}\label{eq:model2-def}
  \Pr[\widetilde{\vec{N}}_i = \vec{a}]
  := \Pr\Bigl[(H_c)_{c \in \ZZ_n} = \vec{a} \;\Big|\; \sum_{c \in \ZZ_n} H_c = \omega \omega_r\Bigr]
  = \frac{\prod_{c \in \ZZ_n} p_{a_c}}{\Pr\bigl[\sum_{c \in \ZZ_n} H_c = \omega \omega_r\bigr]},
\end{equation}
and $\Pr[\widetilde{\vec{N}}_i = \vec{a}] = 0$ otherwise. Drawing $\vec{e} \in \mathcal{R}_{\omega_e}$ uniformly and independently of $\widetilde{\vec{N}}_1$ and $\widetilde{\vec{N}}_2$, Model~2 defines
\begin{equation}\label{eq:model2-z}
  \vec{z}_{\mathrm{M2}} \equiv \widetilde{\vec{N}}_1 + \widetilde{\vec{N}}_2 + \vec{e} \pmod 2,
\end{equation}
and we write $\DFR_{\mathrm{M2}}$ for the decryption failure rate~\eqref{eq:dfr-def} with $\vec{z}_{\mathrm{M2}}$ in place of $\vec{z}$. Because the fixed totals $\omega \omega_r$ and $\omega_e$ induce negative correlation among coordinates, the standard deviation of $\wt(\vec{z}_{\mathrm{M2}})$ drops sharply relative to Model~1 (Table~\ref{tab:spec-models}).

Because both the product $\prod_{c \in \ZZ_n} p_{a_c}$ and the sum constraint $\sum_{c \in \ZZ_n} a_c = \omega \omega_r$ in~\eqref{eq:model2-def} are symmetric in all $n$ coordinates (and $\vec{e}$ is uniform on $\mathcal{R}_{\omega_e}$), the distribution of $\vec{z}_{\mathrm{M2}}$ is invariant under every permutation of $\ZZ_n$. The same holds after truncation to the first $\ell$ coordinates: conditionally on $\wt(\Trunc_\ell(\vec{z}_{\mathrm{M2}})) = u$, the truncated error is uniform over all binary vectors of length $\ell$ and weight~$u$. Writing $\DFR(u) := \Pr[\mathcal{D}(\vec{m}\mat{G} + \vec{\epsilon}) \neq \vec{m}]$ for a uniform message $\vec{m} \in \FF_2^{8k}$ and a uniform error $\vec{\epsilon} \in \FF_2^\ell$ of weight~$u$, the law of total probability yields
\begin{equation}\label{eq:dfr-m2}
  \DFR_{\mathrm{M2}}
  = \sum_{u = 0}^{\ell} \Pr\bigl[\wt(\Trunc_\ell(\vec{z}_{\mathrm{M2}})) = u\bigr] \, \DFR(u).
\end{equation}

Model~1 is also invariant under coordinate permutations. Given the truncated weight~$u$, both models yield the same uniform distribution of errors and hence the same $\DFR(u)$. Only the probability assigned to each weight~$u$ changes in~\eqref{eq:dfr-m2}.

For Model~2, the procedure in specification version~5.1~\cite{HQC26,BDMPRW26} gives the exact distribution of~$u$. Starting from~\eqref{eq:model2-def}--\eqref{eq:model2-z}, we use generating functions to find the distribution of $\wt(\widetilde{\vec{N}}_i \bmod 2)$ for $i = 1, 2$. We then use hypergeometric distributions to account for the changes in weight under addition modulo~$2$ and truncation.

For a fixed $u$, condition on the block weights $w_0, \dots, w_{n_1-1}$ with $\sum_i w_i = u$. The errors in distinct blocks are then independent, and the error on $B_i$ is uniform over vectors of weight~$w_i$. To bound the probability of decoding $B_i$ incorrectly at weight~$w_i$, the specification uses a conservative analytic union bound over the competing codewords of $\mathcal{C}_2$~\cite[Proposition~6.1.4]{HQC26}. We then apply~\eqref{eq:dfr-block-bound} and average over the block weights. Substituting the resulting upper bounds on $\DFR(u)$ into~\eqref{eq:dfr-m2} gives the Model~2 bounds in Table~\ref{tab:spec-models}, which meet the targets for HQC-3 and HQC-5 and reach $2^{-127.9}$ for HQC-1.

\begin{table}[!htbp]
\centering
\small
\caption{Marginal bit-error probability $p^*$, standard deviations of the full-ring Hamming weight and $\log_2$ DFR bounds. We computed the Model~1 column using~\eqref{eq:dfr-m1}. The Model~2 column reproduces Table~16 of the HQC specification~\cite{HQC26}, which uses a conservative analytic union bound for inner-block decoding.}
\label{tab:spec-models}
\begin{tabular}{lccccc}
\toprule
Parameter set & $p^*$ & $\sigma_{\wt(\vec{z}_{\mathrm{M1}})}$ & $\sigma_{\wt(\vec{z}_{\mathrm{M2}})}$ & Model 1 (ours) & Model 2 (specification) \\
\midrule
HQC-1 & $0.3449$ & $63.19$ & $54.60$ & $-117.4$ & $-127.9$ \\
HQC-3 & $0.3636$ & $91.08$ & $80.88$ & $-185.6$ & $-196.4$ \\
HQC-5 & $0.3750$ & $116.23$ & $104.81$ & $-242.4$ & $-257.0$ \\
\bottomrule
\end{tabular}
\end{table}

\FloatBarrier

\section{Spectral structure of cyclic noise on blocks}
\label{sec:spectral}

Model~2 captures the concentration of the full-ring Hamming weight $\wt(\vec{z})$ by enforcing the exact coordinate sums $\omega\omega_r$ of the two integer products~\eqref{eq:fixed-totals}, matching $\Var(\wt(\vec{z}))$ closely across the HQC parameter sets~\cite{BDMPRW26}. Yet Model~2 is invariant under the full symmetric group $S_n$ on $\ZZ_n$, whereas the distribution of the actual HQC noise $\vec{z} = \vec{x} \cdot \vec{r}_2 + \vec{y} \cdot \vec{r}_1 + \vec{e}$ is invariant under the affine group $\AGL(1, \FF_n)$ of coordinate maps $c \mapsto \alpha c + \beta \pmod n$ ($\alpha \in \FF_n^\times$, $\beta \in \ZZ_n$), rather than under arbitrary coordinate permutations. Because HQC places its $n_1$ inner blocks $B_i = \intrange{i n_2}{(i + 1)n_2 - 1}$ on contiguous intervals of $\ZZ_n$, the distribution of errors across blocks can differ substantially from Model~2 even when the total weight distribution agrees.

To analyze how the integer contributions distribute across blocks, lift the coefficients of $\vec{x}, \vec{y}, \vec{r}_1, \vec{r}_2$ to $\{0, 1\} \subset \ZZ$ as in Section~\ref{sec:error-models} and form the total integer noise polynomial
\begin{equation}\label{eq:int-noise}
  \vec{N} := \vec{N}_1 + \vec{N}_2 = \vec{x} \cdot \vec{r}_2 + \vec{y} \cdot \vec{r}_1 \in \ZZ[X]/(X^n - 1),
\end{equation}
so that $\vec{z} \equiv \vec{N} + \vec{e} \pmod 2$ and $\sum_{c \in \ZZ_n} N_c = 2\omega\omega_r$. For each $i \in \intrange{0}{n_1 - 1}$, define the \emph{load} of block $B_i$ by
\begin{equation}\label{eq:block-load}
  K_i := \sum_{c \in B_i} N_c.
\end{equation}
In this section we show that multiplication in $\ZZ[X]/(X^n - 1)$ produces rare low-frequency waves in $\vec{N}$ whose tail probability decays exponentially in the wave amplitude, rather than in its square as under Model~2. Because the blocks $B_i$ are contiguous intervals, these waves raise the loads $K_i$ on roughly half of all blocks simultaneously while leaving the total Hamming weight $\wt(\vec{z})$ nearly unchanged.

\subsection{The even--odd imbalance}
\label{sec:toy-even}

Before moving to complex roots of unity on prime~$n$, we isolate the mechanism behind the linear exponent on a simpler ring of even length~$2m$, where evaluation at $X = -1$ is a real-valued ring homomorphism. Although index parity cannot shift load between contiguous HQC blocks, this toy setting shows cleanly how the imbalance can have nearly the same variance for a product and for Model~2 even when the tail probabilities differ by more than a hundred bits.

Consider the integer quotient ring $\ZZ[X]/(X^{2m} - 1)$ for a positive integer~$m$. Since $(-1)^{2m} = 1$, evaluation at $X = -1$ is a well-defined ring homomorphism $\ZZ[X]/(X^{2m} - 1) \to \ZZ$,
\begin{equation}\label{eq:eval-minus-one}
  f(-1) = \sum_{c \text{ even}} f_c - \sum_{c \text{ odd}} f_c,
\end{equation}
which measures the imbalance between the even-degree and odd-degree coefficients of~$f$.

Let $u, v \in \ZZ[X]/(X^{2m} - 1)$ be independent uniform $\{0, 1\}$-polynomials of weights $u(1) = \omega$ and $v(1) = \omega_r$, modeling a single product $\vec{x} \cdot \vec{r}_2$ before reduction modulo~$2$. Write $u_0, u_1$ for the numbers of ones in~$u$ at even and odd positions (so $u_0 + u_1 = \omega$ and $u(-1) = u_0 - u_1$), and define $v_0, v_1$ analogously for~$v$. Let $M_0 := \sum_{c \text{ even}} (uv)_c$ and $M_1 := \sum_{c \text{ odd}} (uv)_c$ be the sums of the even-position and odd-position coefficients of $uv$. Evaluating $uv$ at $X = 1$ and $X = -1$ gives
\begin{equation}\label{eq:toy-factor}
  M_0 + M_1 = (uv)(1) = \omega\omega_r, \qquad
  M_0 - M_1 = (uv)(-1) = u(-1)\,v(-1) = (u_0 - u_1)(v_0 - v_1),
\end{equation}
from which adding and subtracting recovers $M_0 = u_0 v_0 + u_1 v_1$ and $M_1 = u_0 v_1 + u_1 v_0$.

To compute the variance of $M_0 - M_1$, recall that we draw the $\omega$ positions of the ones in~$u$ uniformly without replacement. Exactly $m$ of the $2m$ positions are even, so $u_0$ is hypergeometric with mean $\omega/2$ and variance $\frac{\omega}{4}\frac{2m - \omega}{2m - 1}$. Since $u(-1) = 2u_0 - \omega$ and $u, v$ are independent, $\EE[(uv)(-1)] = 0$ and
\begin{equation}\label{eq:toy-var}
  \EE\bigl[u(-1)^2\bigr] = \omega\,\frac{2m - \omega}{2m - 1}, \qquad
  \EE\bigl[(uv)(-1)^2\bigr] = \omega\omega_r\,\frac{(2m - \omega)(2m - \omega_r)}{(2m - 1)^2}.
\end{equation}
Before comparing the product with Model~2, consider a simpler case. Assign each of the $\omega\omega_r$ contributions independently to an even or an odd position with equal probability. Each contribution to the imbalance is $+1$ at an even position and $-1$ at an odd position. The variance of the sum is $\omega\omega_r$, close to the variance in~\eqref{eq:toy-var} when $\omega, \omega_r \ll m$.

The difference appears in the exponents of the tail bounds. To make the comparison completely explicit, let $S_d$ denote the sum of $d \ge 1$ independent uniform signs in $\{-1, +1\}$. Assigning positions independently gives the sum $S_{\omega\omega_r}$. Now suppose for the moment that we draw positions with replacement in each factor. The two factors then have independent imbalances $S_\omega$ and $S_{\omega_r}$, so the imbalance of their product is $S_\omega S_{\omega_r}$.

Both imbalances have variance $\omega\omega_r$, yet the product is governed by only $\omega + \omega_r$ independent signs rather than $\omega\omega_r$. To see the effect at the extreme, take $\omega = \omega_r = 4$, so $uv$ has $16$ contributions. For $S_{16}$, all $16$ contributions land on even positions for only $1$ of the $2^{16}$ sign patterns, with probability $2^{-16}$. For the product of two independent sums of $4$ signs, this happens whenever all $8$ signs in the two factors agree---either all $+1$ or all $-1$---which has probability $2 / 2^8 = 2^{-7}$. The variances are identical, yet the maximum imbalance is $512$ times as likely for the product.

By the standard Chernoff bound, for every real $a \ge 0$,
\begin{equation}\label{eq:toy-chernoff}
  \Pr[S_d \ge a] \le \exp\!\left(-\frac{a^2}{2d}\right),
\end{equation}
since $\EE[e^{\kappa S_d}] = (\cosh\kappa)^d \le e^{d\kappa^2 / 2}$ gives $e^{-\kappa a}\EE[e^{\kappa S_d}] \le e^{-a^2/(2d)}$ at $\kappa = a/d$.

The same gap persists well below the maximum, and~\eqref{eq:toy-chernoff} already shows why the exponent drops from quadratic to linear. To reach a target imbalance~$D$, the single sum $S_{\omega\omega_r}$ must reach~$D$ on its own, giving the quadratic exponent $D^2/(2\omega\omega_r)$. For the product $S_\omega S_{\omega_r}$, it suffices that each factor reach about~$\sqrt{D}$. For instance, when $\omega = \omega_r$ and $D \le \omega^2$, requiring both factors to be at least~$\sqrt{D}$ gives $S_\omega S_{\omega_r} \ge D$. Since the two factors are independent, their probabilities multiply and their Chernoff exponents from~\eqref{eq:toy-chernoff} add:
\[
  \frac{(\sqrt{D})^2}{2\omega} + \frac{(\sqrt{D})^2}{2\omega} = \frac{D}{\omega},
\]
which is linear in~$D$. The proposition below makes this contrast precise for general weights $\omega, \omega_r$ by bounding the sum over all pairs $(a, b)$ with $ab \ge D$.

\begin{proposition}[Linear and quadratic exponents in the tail bounds]
\label{prop:toy-tail}
Let $S_\omega$, $S_{\omega_r}$, and $S_{\omega\omega_r}$ be independent sums of $\omega$, $\omega_r$, and $\omega\omega_r$ uniform signs in $\{-1, +1\}$, respectively. For every real $D > 0$:
\begin{enumerate}
  \item $\Pr\bigl[S_{\omega\omega_r} \ge D\bigr] \le \exp\!\bigl(-D^2 / (2\omega\omega_r)\bigr)$.
  \item $\Pr\bigl[S_\omega S_{\omega_r} \ge D\bigr] \le \dfrac{(\omega + 1)(\omega_r + 1)}{2}\,\exp\!\bigl(-D / \sqrt{\omega\omega_r}\bigr)$.
  \item For every $a, b > 0$ with $ab \ge D$,
  \begin{equation}\label{eq:toy-lower}
    \Pr\bigl[S_\omega S_{\omega_r} \ge D\bigr] \ge 2\,\Pr[S_\omega \ge a]\,\Pr[S_{\omega_r} \ge b],
  \end{equation}
  and the same inequality holds for $(uv)(-1) = u(-1)\,v(-1)$ on $\ZZ[X]/(X^{2m} - 1)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Part~(1) is~\eqref{eq:toy-chernoff} with $d = \omega\omega_r$. For~(2), since $S_\omega$ and $S_{\omega_r}$ are symmetric around~$0$, the regions $a, b > 0$ and $a, b < 0$ contribute equally to $\Pr[S_\omega S_{\omega_r} \ge D]$. For every positive pair $(a, b)$ with $ab \ge D$, independence,~\eqref{eq:toy-chernoff}, and the AM--GM inequality yield
\begin{align}
  \Pr[S_\omega = a,\, S_{\omega_r} = b]
  &\le \Pr[S_\omega \ge a]\,\Pr[S_{\omega_r} \ge b]
   \le \exp\!\left(-\frac{a^2}{2\omega} - \frac{b^2}{2\omega_r}\right) \nonumber \\
  &\le \exp\!\left(-\frac{ab}{\sqrt{\omega\omega_r}}\right)
   \le \exp\!\left(-\frac{D}{\sqrt{\omega\omega_r}}\right). \label{eq:toy-amgm}
\end{align}
Since $S_\omega$ takes at most $(\omega + 1)/2$ strictly positive values and $S_{\omega_r}$ takes at most $(\omega_r + 1)/2$, summing~\eqref{eq:toy-amgm} over all pairs in both quadrants multiplies the bound by at most $2 \cdot \frac{\omega + 1}{2} \cdot \frac{\omega_r + 1}{2} = \frac{(\omega + 1)(\omega_r + 1)}{2}$.

For~(3), the disjoint events $\{S_\omega \ge a,\, S_{\omega_r} \ge b\}$ and $\{S_\omega \le -a,\, S_{\omega_r} \le -b\}$ both imply $S_\omega S_{\omega_r} \ge D$ and have equal probability by symmetry. On $\ZZ[X]/(X^{2m} - 1)$, swapping even and odd positions reverses the signs of $u(-1)$ and $v(-1)$ while preserving their uniform distributions, so the same argument applies to $u(-1)\,v(-1)$.
\end{proof}

Writing $E(d, a) := a^2/(2d)$ for the exponent in~\eqref{eq:toy-chernoff}, Proposition~\ref{prop:toy-tail} exposes the algebraic contrast. For $a,b > 0$ with $ab \ge D$, we multiply the two Chernoff bounds in~\eqref{eq:toy-amgm}, so their exponents \emph{add}. We have $E(\omega, a) + E(\omega_r, b) \ge D/\sqrt{\omega\omega_r}$, with equality precisely when $ab = D$ and $a^2/\omega = b^2/\omega_r$. For the sum $S_{\omega\omega_r}$, the exponent at $D = ab$ is twice their \emph{product},
\begin{equation}\label{eq:toy-exp-compare}
  E(\omega\omega_r, ab) = \frac{(ab)^2}{2\omega\omega_r} = 2\,E(\omega, a)\,E(\omega_r, b).
\end{equation}
In the coordinates $x = a/\sqrt{\omega}$ and $y = b/\sqrt{\omega_r}$, the constraint $ab \ge D$ becomes $xy \ge c$, where $c := D/\sqrt{\omega\omega_r}$. The sum of the exponents, $(x^2 + y^2)/2$, is half the squared distance to the origin. In the first quadrant, the smallest circle centered at the origin that meets $xy \ge c$ is tangent to the hyperbola $xy = c$ at $x = y = \sqrt{c}$ (Figure~\ref{fig:toy-tail}(a)). The minimum is therefore $c$. For $D \le \min(\omega, \omega_r)\sqrt{\omega\omega_r}$, the corresponding thresholds satisfy $a \le \omega$ and $b \le \omega_r$.

The point of tangency suggests which thresholds to use in Proposition~\ref{prop:toy-tail}(3). In the example below we choose attainable values nearby. Since we sample positions without replacement, we compute both tail probabilities from the hypergeometric distributions of $u_0$ and $v_0$.

\begin{example}
\label{ex:toy-even}
Take $2m = 17\,670$ ($m = 8\,835$), $\omega = 67$, and $\omega_r = 76$ (matching the HQC-1 weights, with $\omega\omega_r = 5\,092$), and set the target imbalance to $D = 1\,054$. Near the AM--GM optimum, the integer split $(u_0, u_1) = (49, 18)$ ($u(-1) = 31$) and $(v_0, v_1) = (55, 21)$ ($v(-1) = 34$) puts $M_0 = 49 \cdot 55 + 18 \cdot 21 = 3\,073$ contributions at even positions and $M_1 = 2\,019$ at odd positions, so $M_0 - M_1 = 31 \cdot 34 = 1\,054$.

Evaluating the hypergeometric tails on $\ZZ_{17\,670}$ gives $\Pr[u(-1) \ge 31] \approx 2^{-13.37}$ and $\Pr[v(-1) \ge 34] \approx 2^{-14.06}$. With $a = 31$ and $b = 34$, Proposition~\ref{prop:toy-tail}(3) yields
\[
  \Pr\bigl[(uv)(-1) \ge 1\,054\bigr]
  \ge 2 \cdot 2^{-13.37} \cdot 2^{-14.06}
  \approx 2^{-26.43},
\]
and summing over all pairs $(u_0, v_0)$ with $(uv)(-1) \ge 1\,054$ gives the exact product tail $2^{-25.29}$. Comparing directly with the single-product Model~2 distribution~\eqref{eq:model2-def} on $\ZZ_{17\,670}$ (taking $2m$ i.i.d.\ hypergeometric coordinates of parameters $(2m, \omega, \omega_r)$ conditioned on summing to $\omega\omega_r$):
\begin{center}
\small
\begin{tabular}{lcc}
\toprule
Model on $\ZZ_{17\,670}$ ($\omega = 67$, $\omega_r = 76$) & $\Var(M_0 - M_1)$ & $\Pr[M_0 - M_1 \ge 1\,054]$ \\
\midrule
Product $uv$ & $5\,051.45$ & $2^{-25.29}$ \\
Single-product Model~2~\eqref{eq:model2-def} & $5\,051.17$ & $2^{-164.71}$ \\
\bottomrule
\end{tabular}
\end{center}
The variances agree to four significant digits, yet the tail probabilities differ by $139.4$~bits (Figure~\ref{fig:toy-tail}(b)). For reference, the sum $S_{5092}$ of independent signs has variance $5\,092$ and tail probability $2^{-163.43}$.
\end{example}

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[font=\footnotesize]
\def\ctoy{14.7706}
\begin{axis}[
  name=A,
  scale only axis, width=49mm, height=49mm,
  xmin=0, xmax=6.5, ymin=0, ymax=6.5,
  xtick={0,2,4,6}, ytick={0,2,4,6},
  tick label style={font=\scriptsize},
  axis on top,
  xlabel={$x = a/\sqrt{\omega}$},
  ylabel={$y = b/\sqrt{\omega_r}$}
]
  \addplot[fill=figTertiary!18, draw=none, domain=0:6.5] {6.5} \closedcycle;
  \addplot[fill=white, draw=none, domain=0.01:6.5, samples=220] {min(6.5, \ctoy/x)} \closedcycle;
  \pgfplotsinvokeforeach{5,10,20}{
    \addplot[black!55, dashed, thin, domain=0:90, samples=70]
      ({sqrt(2*#1)*cos(x)}, {sqrt(2*#1)*sin(x)});
    \node[font=\scriptsize, fill=white, inner sep=1pt, text=black!65]
      at ({sqrt(2*#1)*cos(13)}, {sqrt(2*#1)*sin(13)}) {$#1$};
  }
  \addplot[figPrimary, thick, domain=0:90, samples=90]
    ({sqrt(2*\ctoy)*cos(x)}, {sqrt(2*\ctoy)*sin(x)});
  \node[font=\scriptsize, fill=white, inner sep=1pt, text=figPrimary]
    at ({sqrt(2*\ctoy)*cos(13)}, {sqrt(2*\ctoy)*sin(13)}) {$c$};
  \addplot[black!55, densely dotted, domain=0:6.5] {x};
  \addplot[figTertiary, very thick, domain=2.2724:6.5, samples=120] {\ctoy/x};
  \addplot[only marks, mark=*, mark size=1.4pt, figPrimary] coordinates {(3.787, 3.900)};
  \node[font=\scriptsize, text=figPrimary, anchor=north east, inner sep=2pt] at (3.68, 3.82) {$(31, 34)$};
  \node[font=\scriptsize, text=figTertiary] at (5.15, 5.75) {$xy \ge c$};
  \node[anchor=north west, font=\footnotesize] at (rel axis cs:0.02, 0.98) {(a)};
\end{axis}
\begin{axis}[
  name=B,
  at={($(A.east)+(16mm,0)$)}, anchor=west,
  scale only axis, width=57mm, height=49mm,
  xmin=0, xmax=1120, ymin=-185, ymax=6,
  xtick={0,250,500,750,1000}, ytick={0,-50,-100,-150},
  tick label style={font=\scriptsize},
  xlabel={$D$},
  ylabel={$\log_2 \Pr[M_0 - M_1 \ge D]$},
  ylabel style={yshift=-2pt}
]
  \addplot[black!55, densely dotted, domain=0:1100] {-x/(71.3583*ln(2))};
  \addplot[figPrimary, thick] coordinates {
    (0,-0.87) (50,-2.63) (100,-3.95) (150,-5.08) (200,-6.35) (250,-7.51)
    (300,-8.49) (350,-9.83) (400,-10.81) (450,-11.82) (500,-12.95) (550,-14.14)
    (600,-15.38) (650,-16.52) (700,-17.41) (750,-18.41) (800,-19.50) (850,-20.63)
    (900,-21.83) (950,-23.11) (1000,-24.45) (1054,-25.29) (1100,-26.17)
  };
  \addplot[figSecondary, thick, dashed] coordinates {
    (0,-0.98) (50,-2.03) (100,-3.61) (150,-5.79) (200,-8.61) (250,-12.09)
    (300,-16.25) (350,-21.08) (400,-26.62) (450,-32.85) (500,-39.78) (550,-47.42)
    (600,-55.78) (650,-64.85) (700,-74.63) (750,-85.14) (800,-96.37) (850,-108.33)
    (900,-121.02) (950,-134.44) (1000,-148.59) (1054,-164.71) (1100,-179.12)
  };
  \draw[{Stealth[length=2mm]}-{Stealth[length=2mm]}, black!60]
    (1054,-27.5) -- (1054,-162.5)
    node[pos=0.35, left=2pt, font=\scriptsize] {$139.4$ bits};
  \fill[figPrimary]   (1054,-25.29)  circle[radius=1.3pt];
  \fill[figSecondary] (1054,-164.71) circle[radius=1.3pt];
  \node[font=\scriptsize, text=figPrimary, anchor=north east, inner sep=1.5pt]
    at (1040,-27) {$-25.3$};
  \node[font=\scriptsize, text=figSecondary, anchor=north east, inner sep=1.5pt]
    at (1040,-165) {$-164.7$};
  \node[font=\scriptsize, text=figPrimary, anchor=north] at (560,-20) {product};
  \node[font=\scriptsize, text=figSecondary, anchor=south west] at (660,-72) {Model~2};
  \node[anchor=south west, font=\footnotesize] at (rel axis cs:0.03, 0.03) {(b)};
\end{axis}
\end{tikzpicture}
\caption{The tail of the even--odd imbalance in $\ZZ[X]/(X^{17\,670} - 1)$ ($\omega = 67$, $\omega_r = 76$). \textbf{(a)}~In standardized coordinates $x = a/\sqrt{\omega}$ and $y = b/\sqrt{\omega_r}$, the pairs satisfying $ab \ge D$ lie on or above the hyperbola $xy = c$ ($c = D/\sqrt{\omega\omega_r} \approx 14.77$ at $D = 1\,054$). The exponent $(x^2 + y^2)/2$ is constant on each dashed circle and reaches its minimum over the shaded region at the point of tangency $x = y = \sqrt{c}$. The minimum is $c$ (linear in~$D$). For $S_{\omega\omega_r}$, the exponent is $c^2/2 \approx 109.1$. The dot marks the integer pair $(31, 34)$ of Example~\ref{ex:toy-even}. \textbf{(b)}~Exact tail probabilities $\log_2 \Pr[M_0 - M_1 \ge D]$ for the product (solid) and for single-product Model~2 (dashed): both have nearly identical variance ($5\,051.45$ vs.\ $5\,051.17$), yet at $D = 1\,054$ their tails differ by $139.4$~bits; the dotted line is the AM--GM slope $-D/(\sqrt{\omega\omega_r}\ln 2)$.}
\label{fig:toy-tail}
\end{figure}
\filbreak
Two obstructions prevent applying evaluation at $X = -1$ directly to HQC. First, HQC uses a prime ring length~$n$, so $(-1)^n = -1 \neq 1$ and $X \mapsto -1$ is not a homomorphism on $\ZZ[X]/(X^n - 1)$. Second, the weights $(-1)^c$ alternate sign at every step and therefore cancel inside each contiguous block $B_i$ of length~$n_2$. To study how multiplication affects the distribution of block loads, we need ring homomorphisms on $\ZZ[X]/(X^n - 1)$ whose weights vary slowly around the ring.

\clearpage
\subsection{Discrete Fourier transform and block loads}
\label{sec:dft-blocks}

Let $\zeta := e^{2\pi \mathrm{i}/n} \in \CC$. The weights $\zeta^c$ turn through an angle of $2\pi/n$ at each step and make one full turn as $c$ runs around $\ZZ_n$. For each frequency $f \in \ZZ_n$, we have $(\zeta^f)^n=1$. Hence evaluation at $\zeta^f$ defines a ring homomorphism $\ZZ[X]/(X^n-1)\to\CC$. We denote the image of $u$ by $\widehat{u}(f)$.
\begin{equation}\label{eq:dft-def}
  \widehat{u}(f) := u(\zeta^f) = \sum_{c \in \ZZ_n} u_c\,\zeta^{fc}.
\end{equation}
This is the complex discrete Fourier transform of the \emph{integer} coefficients, before reduction modulo~$2$. Figure~\ref{fig:dft-demo} compares the alternating weights $(-1)^c$ with the real and imaginary parts of $\zeta^c$.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\footnotesize]
  \def\cellw{0.53}
  \def\barw{6.36}   
  \def\barh{0.46}
  \def\yidx{0.62}
  \def\ya{-0.79}
  \def\yb{-2.15}
  \def\yc{-3.51}
  \def\boxh{0.57}   
  \def\amp{0.43}
  \def\xright{6.64}
  \def\xbrace{9.55}

  \foreach \c in {1, 2, 5, 10} {
    \fill[figTertiary!28] ({\c*\cellw}, 0) rectangle ({(\c+1)*\cellw}, \barh);
  }
  \draw[black!85, line width=0.5pt] (0, 0) rectangle (\barw, \barh);
  \foreach \c in {1,...,11} {
    \draw[black!55, line width=0.4pt] ({\c*\cellw}, 0) -- ({\c*\cellw}, \barh);
  }
  \node[anchor=east] at (-0.16, \yidx) {$c$};
  \node[anchor=east] at (-0.16, {0.5*\barh}) {$g_c$};
  \foreach \c in {0,...,11} {
    \node[font=\scriptsize] at ({(\c+0.5)*\cellw}, \yidx) {$\c$};
    \ifnum\c=1 \def\act{1}\else
    \ifnum\c=2 \def\act{1}\else
    \ifnum\c=5 \def\act{1}\else
    \ifnum\c=10 \def\act{1}\else
      \def\act{0}%
    \fi\fi\fi\fi
    \ifnum\act=1
      \node[font=\scriptsize] at ({(\c+0.5)*\cellw}, {0.5*\barh}) {$1$};
    \else
      \node[font=\scriptsize, text=black!45] at ({(\c+0.5)*\cellw}, {0.5*\barh}) {$0$};
    \fi
  }

  \node[anchor=west] at (\xright, 0.44) {$g(X) = X + X^2 + X^5 + X^{10}$};
  \node[anchor=west] at (\xright, 0.04) {$\zeta = e^{2\pi \mathrm{i} / 12}$};

  \foreach \c in {1, 2, 5, 10} {
    \fill[figTertiary!12] ({\c*\cellw}, {\ya-\boxh}) rectangle ({(\c+1)*\cellw}, {\ya+\boxh});
  }
  \draw[black!25, line width=0.4pt] (0, \ya) -- (\barw, \ya);
  \draw[black!65, thick, domain=0:11, samples=160, smooth]
    plot ({(\x+0.5)*\cellw}, {\ya + \amp*cos(180*\x)});
  \foreach \c in {0,...,11} {
    \pgfmathsetmacro{\val}{cos(180*\c)}
    \ifnum\c=1 \def\act{1}\else
    \ifnum\c=2 \def\act{1}\else
    \ifnum\c=5 \def\act{1}\else
    \ifnum\c=10 \def\act{1}\else
      \def\act{0}%
    \fi\fi\fi\fi
    \ifnum\act=1
      \draw[black!80, thick] ({(\c+0.5)*\cellw}, \ya) -- ({(\c+0.5)*\cellw}, {\ya + \amp*\val});
      \fill[black!80] ({(\c+0.5)*\cellw}, {\ya + \amp*\val}) circle[radius=1.7pt];
    \else
      \filldraw[fill=white, draw=black!55, line width=0.55pt]
        ({(\c+0.5)*\cellw}, {\ya + \amp*\val}) circle[radius=1.3pt];
    \fi
  }
  \draw[black!85, line width=0.5pt] (0, {\ya-\boxh}) rectangle (\barw, {\ya+\boxh});
  \foreach \dy in {-\amp, 0, \amp} {
    \draw[black!85, line width=0.4pt] (0, {\ya+\dy}) -- (0.06, {\ya+\dy});
    \draw[black!85, line width=0.4pt] (\barw, {\ya+\dy}) -- ({\barw-0.06}, {\ya+\dy});
  }
  \foreach \c in {0,...,11} {
    \draw[black!85, line width=0.4pt]
      ({(\c+0.5)*\cellw}, {\ya-\boxh}) -- ({(\c+0.5)*\cellw}, {\ya-\boxh+0.05});
  }
  \node[anchor=east, font=\scriptsize] at (-0.07, {\ya+\amp}) {$1$};
  \node[anchor=east, font=\scriptsize] at (-0.07, \ya) {$0$};
  \node[anchor=east, font=\scriptsize] at (-0.07, {\ya-\amp}) {$-1$};
  \node[anchor=east, text=black!75] at (-0.48, \ya) {$(-1)^c$};
  \node[anchor=west, text=black!75] at (\xright, {\ya + 0.21}) {$g(-1)$};
  \node[anchor=west] at (\xright, {\ya - 0.19}) {$-1 + 1 - 1 + 1 = 0$};

  \foreach \c in {1, 2, 5, 10} {
    \fill[figTertiary!12] ({\c*\cellw}, {\yb-\boxh}) rectangle ({(\c+1)*\cellw}, {\yb+\boxh});
  }
  \draw[black!25, line width=0.4pt] (0, \yb) -- (\barw, \yb);
  \draw[figPrimary, thick, domain=0:11, samples=120, smooth]
    plot ({(\x+0.5)*\cellw}, {\yb + \amp*cos(30*\x)});
  \foreach \c in {0,...,11} {
    \pgfmathsetmacro{\val}{cos(30*\c)}
    \ifnum\c=1 \def\act{1}\else
    \ifnum\c=2 \def\act{1}\else
    \ifnum\c=5 \def\act{1}\else
    \ifnum\c=10 \def\act{1}\else
      \def\act{0}%
    \fi\fi\fi\fi
    \ifnum\act=1
      \draw[figPrimary, thick] ({(\c+0.5)*\cellw}, \yb) -- ({(\c+0.5)*\cellw}, {\yb + \amp*\val});
      \fill[figPrimary] ({(\c+0.5)*\cellw}, {\yb + \amp*\val}) circle[radius=1.7pt];
    \else
      \filldraw[fill=white, draw=figPrimary, line width=0.55pt]
        ({(\c+0.5)*\cellw}, {\yb + \amp*\val}) circle[radius=1.3pt];
    \fi
  }
  \draw[black!85, line width=0.5pt] (0, {\yb-\boxh}) rectangle (\barw, {\yb+\boxh});
  \foreach \dy in {-\amp, 0, \amp} {
    \draw[black!85, line width=0.4pt] (0, {\yb+\dy}) -- (0.06, {\yb+\dy});
    \draw[black!85, line width=0.4pt] (\barw, {\yb+\dy}) -- ({\barw-0.06}, {\yb+\dy});
  }
  \foreach \c in {0,...,11} {
    \draw[black!85, line width=0.4pt]
      ({(\c+0.5)*\cellw}, {\yb-\boxh}) -- ({(\c+0.5)*\cellw}, {\yb-\boxh+0.05});
  }
  \node[anchor=east, font=\scriptsize] at (-0.07, {\yb+\amp}) {$1$};
  \node[anchor=east, font=\scriptsize] at (-0.07, \yb) {$0$};
  \node[anchor=east, font=\scriptsize] at (-0.07, {\yb-\amp}) {$-1$};
  \node[anchor=east, text=figPrimary] at (-0.48, \yb) {$\cos(2\pi c / 12)$};
  \node[anchor=west, text=figPrimary] at (\xright, {\yb + 0.24}) {$\operatorname{Re} g(\zeta)$};
  \node[anchor=west] at (\xright, {\yb - 0.18})
    {$\tfrac{\sqrt{3}}{2} + \tfrac{1}{2} - \tfrac{\sqrt{3}}{2} + \tfrac{1}{2} = 1$};

  \foreach \c in {1, 2, 5, 10} {
    \fill[figTertiary!12] ({\c*\cellw}, {\yc-\boxh}) rectangle ({(\c+1)*\cellw}, {\yc+\boxh});
  }
  \draw[black!25, line width=0.4pt] (0, \yc) -- (\barw, \yc);
  \draw[figSecondary, thick, domain=0:11, samples=120, smooth]
    plot ({(\x+0.5)*\cellw}, {\yc + \amp*sin(30*\x)});
  \foreach \c in {0,...,11} {
    \pgfmathsetmacro{\val}{sin(30*\c)}
    \ifnum\c=1 \def\act{1}\else
    \ifnum\c=2 \def\act{1}\else
    \ifnum\c=5 \def\act{1}\else
    \ifnum\c=10 \def\act{1}\else
      \def\act{0}%
    \fi\fi\fi\fi
    \ifnum\act=1
      \draw[figSecondary, thick] ({(\c+0.5)*\cellw}, \yc) -- ({(\c+0.5)*\cellw}, {\yc + \amp*\val});
      \fill[figSecondary] ({(\c+0.5)*\cellw}, {\yc + \amp*\val}) circle[radius=1.7pt];
    \else
      \filldraw[fill=white, draw=figSecondary, line width=0.55pt]
        ({(\c+0.5)*\cellw}, {\yc + \amp*\val}) circle[radius=1.3pt];
    \fi
  }
  \draw[black!85, line width=0.5pt] (0, {\yc-\boxh}) rectangle (\barw, {\yc+\boxh});
  \foreach \dy in {-\amp, 0, \amp} {
    \draw[black!85, line width=0.4pt] (0, {\yc+\dy}) -- (0.06, {\yc+\dy});
    \draw[black!85, line width=0.4pt] (\barw, {\yc+\dy}) -- ({\barw-0.06}, {\yc+\dy});
  }
  \foreach \c in {0,...,11} {
    \draw[black!85, line width=0.4pt]
      ({(\c+0.5)*\cellw}, {\yc-\boxh}) -- ({(\c+0.5)*\cellw}, {\yc-\boxh+0.05});
  }
  \node[anchor=east, font=\scriptsize] at (-0.07, {\yc+\amp}) {$1$};
  \node[anchor=east, font=\scriptsize] at (-0.07, \yc) {$0$};
  \node[anchor=east, font=\scriptsize] at (-0.07, {\yc-\amp}) {$-1$};
  \node[anchor=east, text=figSecondary] at (-0.48, \yc) {$\sin(2\pi c / 12)$};
  \node[anchor=west, text=figSecondary] at (\xright, {\yc + 0.24}) {$\operatorname{Im} g(\zeta)$};
  \node[anchor=west] at (\xright, {\yc - 0.18})
    {$\tfrac{1}{2} + \tfrac{\sqrt{3}}{2} + \tfrac{1}{2} - \tfrac{\sqrt{3}}{2} = 1$};

  \draw[decorate, decoration={brace, amplitude=4pt}, black!75]
    (\xbrace, {\yb + 0.42}) -- (\xbrace, {\yc - 0.42})
    node[midway, right=5pt, align=left] {$g(\zeta)$\\$= 1 + \mathrm{i}$};
\end{tikzpicture}
\caption{Evaluating $g(X) = X + X^2 + X^5 + X^{10}$ at $X = -1$ and at $\zeta = e^{2\pi \mathrm{i} / 12}$ on $\ZZ[X]/(X^{12} - 1)$ (even length $12$ is chosen solely so that both homomorphisms are defined on the same ring). The alternating weights $(-1)^c$ cancel to $g(-1) = 0$, whereas the slowly varying real and imaginary parts of $\zeta^c$ yield $g(\zeta) = 1 + \mathrm{i}$.}
\label{fig:dft-demo}
\end{figure}

Evaluation at $\zeta^f$ preserves multiplication just as evaluation at $-1$ did for even length. For the integer noise $\vec{N} = \vec{x} \cdot \vec{r}_2 + \vec{y} \cdot \vec{r}_1$ from~\eqref{eq:int-noise}, we obtain
\begin{equation}\label{eq:dft-noise}
  \widehat{N}(f) = \widehat{x}(f)\,\widehat{r}_2(f) + \widehat{y}(f)\,\widehat{r}_1(f),
  \qquad
  \widehat{N}(0) = N(1) = 2\omega\omega_r.
\end{equation}
For a polynomial $u$ with real coefficients, the Fourier coefficients at $f$ and $-f$ are complex conjugates, $\widehat{u}(-f) = \overline{\widehat{u}(f)}$. Since $n$ is odd, the $n-1$ nonzero frequencies form $(n-1)/2$ pairs ($8\,834$ pairs for HQC-1).

Root-of-unity orthogonality, $\sum_{c \in \ZZ_n} \zeta^{(f - f')c} = n\,\delta_{f, f'}$, yields the standard inversion and Plancherel identities for all $u, v \in \CC[X]/(X^n - 1)$:
\begin{equation}\label{eq:dft-inv-plancherel}
  u_c = \frac{1}{n} \sum_{f \in \ZZ_n} \widehat{u}(f)\,\zeta^{-fc},
  \qquad
  \sum_{c \in \ZZ_n} u_c\,\overline{v_c}
  = \frac{1}{n} \sum_{f \in \ZZ_n} \widehat{u}(f)\,\overline{\widehat{v}(f)}.
\end{equation}

\begin{samepage}
Since $n$ is prime, multiplication by any $f\ne 0$ permutes $\ZZ_n$. The ring automorphism $\sigma_f\colon X\mapsto X^f$ therefore permutes the positions in each of $\vec{x},\vec{y},\vec{r}_1,\vec{r}_2$. These four polynomials are independent and uniform at their prescribed weights, so $\sigma_f(\vec{N})$ has the same distribution as $\vec{N}$. The two evaluations
\[
  \widehat{N}(f) = N(\zeta^f) = (\sigma_f(\vec{N}))(\zeta),
  \qquad
  \widehat{N}(1) = N(\zeta)
\]
therefore have the same distribution for every $f\ne 0$.
\end{samepage}

\emph{Why, then, do we single out the low frequencies?}
To find the contribution of frequency $f$ to the load $K_i=\sum_{c\in B_i}N_c$, we sum the corresponding term of the inversion formula~\eqref{eq:dft-inv-plancherel} over $B_i$.
\[
  \sum_{c\in B_i} \frac{\widehat{N}(f)}{n}\,\zeta^{-fc}
  = \frac{\widehat{N}(f)}{n}\,
    \underbrace{\sum_{c\in B_i}\zeta^{-fc}}_{G_i(f)}.
\]
The $n_2$ positions in $B_i$ are consecutive. At each step the weight $\zeta^{-fc}$ rotates by $-2\pi f/n$. For $1\le f\ll n/n_2$, the weights point in nearly the same direction, so $|G_i(f)|$ is close to $n_2$. For $f$ close to $n/n_2$, they make almost a full turn and nearly cancel. Figure~\ref{fig:lowpass} illustrates both cases for the real parts of the weights.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}
\begin{axis}[
  width=124mm, height=46mm,
  xmin=0, xmax=2304, ymin=-1.18, ymax=1.18,
  xtick={0,384,768,1152,1536,1920,2304},
  ytick={-1,0,1},
  tick label style={font=\scriptsize},
  label style={font=\footnotesize},
  xlabel={position $c$ (first six blocks $B_0, \dots, B_5$ of HQC-1)},
  ylabel={$\cos(2\pi f c / n)$},
  legend style={
    font=\scriptsize, at={(0.5, 1.04)}, anchor=south,
    legend columns=3, draw=none, column sep=8pt
  }
]
  \addplot[black!35, thin, domain=0:2304, samples=420]
    {cos(deg(2*pi*46*x/17669))};
  \addlegendentry{$f = 46$}
  \addplot[figPrimary, thick, domain=0:2304, samples=200]
    {cos(deg(2*pi*3*x/17669))};
  \addlegendentry{$f = 3$}
  \addplot[figSecondary, very thick, const plot] coordinates {
    (0,0.9724) (384,0.8117) (768,0.5167) (1152,0.1361) (1536,-0.2669) (1920,-0.6258) (2304,-0.6258)
  };
  \addlegendentry{block averages ($f = 3$)}
  \pgfplotsinvokeforeach{384, 768, 1152, 1536, 1920}{
    \draw[black!45, dashed, thin] (axis cs:#1, -1.18) -- (axis cs:#1, 1.18);
  }
  \node[font=\scriptsize, text=black!65, fill=white, inner sep=1pt] at (axis cs:192, -1.03) {$B_0$};
  \node[font=\scriptsize, text=black!65, fill=white, inner sep=1pt] at (axis cs:576, -1.03) {$B_1$};
  \node[font=\scriptsize, text=black!65, fill=white, inner sep=1pt] at (axis cs:960, -1.03) {$B_2$};
  \node[font=\scriptsize, text=black!65, fill=white, inner sep=1pt] at (axis cs:1344, -1.03) {$B_3$};
  \node[font=\scriptsize, text=black!65, fill=white, inner sep=1pt] at (axis cs:1728, -1.03) {$B_4$};
  \node[font=\scriptsize, text=black!65, fill=white, inner sep=1pt] at (axis cs:2112, -1.03) {$B_5$};
\end{axis}
\end{tikzpicture}
\caption{Averaging $\cos(2\pi f c/n)$ over the first six blocks of HQC-1 ($n=17\,669$, $n_2=384$). For $f=3$ the block averages $0.97, 0.81, 0.52, 0.14, -0.27, -0.63$ (red) follow the wave (blue) closely. For $f=46$ each block covers almost a full period of the wave (gray), so the average is close to zero.}
\label{fig:lowpass}
\end{figure}
\FloatBarrier

To compare the contributions of a fixed frequency at different blocks, write each block as a translate of $B_0$. Then
\[
  B_i = i n_2 + B_0,\qquad
  G_i(f) = \zeta^{-f i n_2} G_0(f).
\]
Thus translating the block changes only the phase. Adding the contributions at $f$ and $-f$ gives a real cosine whose amplitude is the same for all blocks.

\filbreak
\begin{proposition}[Spectral decomposition of block loads]
\label{prop:block-loads}
Let $\bar{K} := \frac{n_2}{n}\cdot 2\omega\omega_r$ be the mean load of a block. For every $i \in \intrange{0}{n_1 - 1}$, the load $K_i = \sum_{c \in B_i} N_c$ from~\eqref{eq:block-load} satisfies
\begin{equation}\label{eq:load-spectral}
  K_i = \bar{K} + \frac{1}{n} \sum_{f \neq 0} \widehat{N}(f)\,G_i(f),
  \qquad
  G_i(f) := \sum_{c \in B_i} \zeta^{-fc}.
\end{equation}
For every $f \in \intrange{1}{n - 1}$, the block sum evaluates to
\begin{equation}\label{eq:Gi-closed}
  G_i(f)
  = \exp\!\left(-\frac{2\pi \mathrm{i} f}{n}\Bigl(i n_2 + \frac{n_2 - 1}{2}\Bigr)\right)
    \cdot \frac{\sin(\pi f n_2 / n)}{\sin(\pi f / n)},
\end{equation}
whose normalized magnitude
\begin{equation}\label{eq:gamma-def}
  \gamma_f := \frac{|G_i(f)|}{n_2}
  = \left|\frac{\sin(\pi f n_2 / n)}{n_2\,\sin(\pi f / n)}\right| \in [0, 1]
\end{equation}
is independent of the block index~$i$. In particular, for any $f \in \intrange{1}{n_1}$ with $\widehat{N}(f) = A e^{\mathrm{i}\psi}$ ($A \ge 0$), isolating the conjugate pair $\pm f$ gives
\begin{equation}\label{eq:load-single-harmonic}
  K_i
  = \bar{K}
    + \frac{2 n_2}{n}\,\gamma_f\,A
      \cos\!\left(\frac{2\pi f}{n}\Bigl(i n_2 + \frac{n_2 - 1}{2}\Bigr) - \psi\right)
    + R_i,
\end{equation}
where $R_i := \frac{1}{n}\sum_{f' \notin \{0, \pm f\}} \widehat{N}(f')\,G_i(f')$ collects all remaining nonzero frequencies.
\end{proposition}

\begin{proof}
Substituting the inversion formula~\eqref{eq:dft-inv-plancherel} for $N_c$ into $K_i = \sum_{c \in B_i} N_c$ and interchanging the sums gives $K_i = \frac{1}{n}\sum_{f \in \ZZ_n} \widehat{N}(f)\,G_i(f)$. Separating the $f = 0$ term, where $\widehat{N}(0) = 2\omega\omega_r$ and $G_i(0) = n_2$, yields~\eqref{eq:load-spectral}.

For the integer $f \in \intrange{1}{n - 1}$, writing $c = i n_2 + j$ ($j \in \intrange{0}{n_2 - 1}$) turns $G_i(f)$ into a geometric series:
\begin{align*}
  G_i(f)
  = \sum_{j = 0}^{n_2 - 1} \zeta^{-f(i n_2 + j)}
  &= e^{-2\pi \mathrm{i} f i n_2 / n}\,\frac{1 - e^{-2\pi \mathrm{i} f n_2 / n}}{1 - e^{-2\pi \mathrm{i} f / n}} \\
  &= \exp\!\left(-\frac{2\pi \mathrm{i} f}{n}\Bigl(i n_2 + \frac{n_2 - 1}{2}\Bigr)\right)
    \frac{e^{\pi \mathrm{i} f n_2 / n} - e^{-\pi \mathrm{i} f n_2 / n}}{e^{\pi \mathrm{i} f / n} - e^{-\pi \mathrm{i} f / n}}.
\end{align*}
Using $e^{\mathrm{i}\theta} - e^{-\mathrm{i}\theta} = 2\mathrm{i}\sin\theta$ gives~\eqref{eq:Gi-closed}, and dividing its modulus by $n_2$ gives~\eqref{eq:gamma-def}. Finally, since $n_1 n_2 = \ell < n$, every $f \in \intrange{1}{n_1}$ satisfies $0 < \pi f n_2 / n < \pi$, so $\sin(\pi f n_2 / n)/\sin(\pi f / n) = n_2\gamma_f > 0$. Because $\vec{N}$ has real coefficients, $\widehat{N}(-f)\,G_i(-f) = \overline{\widehat{N}(f)\,G_i(f)}$, and therefore the $+f$ and $-f$ terms sum to $\frac{2}{n}\operatorname{Re}(\widehat{N}(f)\,G_i(f))$, yielding~\eqref{eq:load-single-harmonic}.
\end{proof}

Averaging a cosine of frequency $f$ over each block multiplies its amplitude by $\gamma_f$ from~\eqref{eq:gamma-def}. For HQC-1, the values at $f=3$ and $f=46$ explain the two cases in Figure~\ref{fig:lowpass}.
\begin{center}
\small
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
$f$ & $1$ & $3$ & $5$ & $10$ & $13$ & $23$ & $46$ \\
$\gamma_f$ & $0.9992$ & $0.9930$ & $0.9807$ & $0.9241$ & $0.8738$ & $0.6368$ & $0.0003$ \\
\bottomrule
\end{tabular}
\end{center}
A wave of frequency $n/n_2$ would have period $n_2$. This frequency is close to $n_1$ in all three cases ($46.01$, $56.02$ and $90.06$ for HQC-1, HQC-3 and HQC-5, respectively). Since $n$ is prime, $n\nmid fn_2$ for $1\le f<n$, so $\gamma_f$ never vanishes at these integer frequencies.

More generally, $\sin(\pi x)\ge 2x$ for $0\le x\le 1/2$, so
\[
  \gamma_f \le \frac{n}{2n_2 f}
  \qquad \bigl(1 \le f \le (n-1)/2\bigr).
\]
In particular, for $f=\Omega(n)$ in this range, we have $\gamma_f=O(1/n_2)$.

\begin{samepage}
\begin{example}[Contribution of one conjugate pair]
For HQC-1, the mean load is $\bar{K}\approx 221.33$. To illustrate~\eqref{eq:load-single-harmonic}, take $f=1$ and $A=1\,421$. The pair $\pm 1$ contributes a cosine of amplitude
\[
  \frac{2\cdot384}{17\,669}\,\gamma_1\cdot1\,421 \approx 61.7.
\]
This cosine is positive on one arc covering roughly $23$ of the $46$ blocks. The mean plus this cosine, $K_i-R_i$, lies between about $160$ and $283$. In the full load $K_i$, the other frequencies contribute $R_i$ and can reinforce or offset the cosine.
\end{example}
\end{samepage}

The load $K_i$ counts contributions before reduction modulo~$2$. Two contributions at the same position cancel modulo~$2$, while two at distinct positions flip two bits. Both cases add $2$ to $K_i$. Thus $K_i$ alone does not determine the error pattern $\bigl((N_c+e_c)\bmod 2\bigr)_{c\in B_i}$ seen by the inner decoder.

\begin{remark}[Contiguous blocks and coordinate interleaving]
\label{rem:interleaving}
Let $B'_i$ be disjoint sets of $n_2$ positions and put $K'_i=\sum_{c\in B'_i}N_c$. The variance of each load and the covariance of any two distinct loads are independent of the choice of these sets.

Indeed, for any $c\ne d$ the affine permutation $j\mapsto c+(d-c)j$ sends $(0,1)$ to $(c,d)$ and preserves the distribution of $\vec{N}$. To obtain this permutation, apply $X\mapsto X^{d-c}$ to all four factors and then multiply $\vec{x}$ and $\vec{y}$ by $X^c$. Both operations preserve the joint distribution of the factors. Thus all $N_c$ have the same variance $\sigma^2$, and all distinct pairs have the same covariance $\tau$. Counting the diagonal and off-diagonal terms gives
\[
  \Var(K'_i) = n_2\sigma^2 + n_2(n_2-1)\tau,\qquad
  \operatorname{Cov}(K'_i,K'_j) = n_2^2\tau \quad (i\ne j).
\]

The shape of a block can change the contribution of an individual frequency. By Plancherel's identity~\eqref{eq:dft-inv-plancherel} applied to the indicator of $B'_i$,
\[
  G'_i(f):=\sum_{c\in B'_i}\zeta^{-fc},
  \qquad
  \sum_{f\ne 0}|G'_i(f)|^2 = n n_2 - n_2^2.
\]
For a common stride $s\in\FF_n^\times$, we have $B'_i=s B_i$ and $G'_i(f)=G_i(sf)$. This simply permutes the frequencies. For a general interleaving, equality of the covariances alone does not determine how often several block loads are large at once.
\end{remark}

\subsection{Heavy tails of Fourier coefficients}
\label{sec:fourier-tails}

In Section~\ref{sec:dft-blocks} we took $A=1\,421$ for the pair of frequencies $\pm 1$. How often does a given Fourier coefficient have modulus at least~$A$?

Fix a nonzero frequency $f$. In Model~2 the integer noise is $\vec{N}_{\mathrm{M2}}:=\widetilde{\vec{N}}_1+\widetilde{\vec{N}}_2$, where the two summands have the fixed totals prescribed in~\eqref{eq:model2-def}. Compare its Fourier coefficient with that of the cyclic noise in~\eqref{eq:dft-noise}.
\[
  \begin{aligned}
    \widehat{N}_{\mathrm{M2}}(f)
      &= \widehat{\widetilde{N}}_1(f)+\widehat{\widetilde{N}}_2(f),\\
    \widehat{N}(f)
      &= \widehat{x}(f)\,\widehat{r}_2(f)+\widehat{y}(f)\,\widehat{r}_1(f).
  \end{aligned}
\]
In Model~2 we approximate the \emph{whole sum} by one complex Gaussian variable. For the cyclic noise we approximate the \emph{four factors} separately and keep the two products.

The second moments set the scale in both approximations. We can compute them exactly in the original discrete models.

\begin{proposition}[Second moments of Fourier coefficients]
\label{prop:second-moments}
Let $u \in \ZZ[X]/(X^n - 1)$ be a uniform $\{0, 1\}$-polynomial of weight~$w$. For every nonzero frequency $f \in \ZZ_n \setminus \{0\}$,
\begin{equation}\label{eq:single-factor-var}
  \EE[\widehat{u}(f)] = 0,
  \qquad
  v_w := \EE\bigl[|\widehat{u}(f)|^2\bigr] = w\,\frac{n - w}{n - 1}.
\end{equation}
Consequently, for the cyclic integer noise $\vec{N} = \vec{x}\cdot\vec{r}_2 + \vec{y}\cdot\vec{r}_1$ from~\eqref{eq:int-noise}, every $f \neq 0$ satisfies
\begin{equation}\label{eq:cyclic-var}
  \EE[\widehat{N}(f)] = 0,
  \qquad
  \EE\bigl[|\widehat{N}(f)|^2\bigr] = 2 v_\omega v_{\omega_r}.
\end{equation}
Under Model~2, every $f \neq 0$ satisfies
\begin{equation}\label{eq:m2-var}
  \EE[\widehat{N}_{\mathrm{M2}}(f)] = 0,
  \qquad
  \EE\bigl[|\widehat{N}_{\mathrm{M2}}(f)|^2\bigr]
  = \frac{2 n^2}{n - 1}\,\Var\bigl((\widetilde{\vec{N}}_1)_0\bigr).
\end{equation}
\end{proposition}

\begin{proof}
Because $u$ is uniform of weight~$w$, each coordinate satisfies $\EE[u_c] = w/n$, so $\EE[\widehat{u}(f)] = \frac{w}{n}\sum_{c \in \ZZ_n} \zeta^{fc} = 0$ for every $f \neq 0$. We separate the diagonal and off-diagonal terms in the expansion of $|\widehat{u}(f)|^2$.
\[
  |\widehat{u}(f)|^2
  = \sum_{c \in \ZZ_n} u_c^2
    + \sum_{\substack{c, d \in \ZZ_n \\ c \neq d}} u_c u_d\,\zeta^{f(c - d)}.
\]
Since $u_c \in \{0, 1\}$, the diagonal sum equals~$w$. For every pair $c \neq d$, we have $\EE[u_c u_d] = \frac{w(w - 1)}{n(n - 1)}$, while $\sum_{c \neq d} \zeta^{f(c - d)} = \bigl|\sum_{c \in \ZZ_n} \zeta^{fc}\bigr|^2 - n = -n$. Taking expectations gives
\[
  \EE\bigl[|\widehat{u}(f)|^2\bigr]
  = w - n\,\frac{w(w - 1)}{n(n - 1)}
  = w\,\frac{n - w}{n - 1},
\]
which proves~\eqref{eq:single-factor-var}.

\filbreak
The four factors in $\widehat{N}(f)$ are independent and centered. Thus both products have mean zero, and the cross term vanishes. We obtain
\[
  \EE\bigl[|\widehat{N}(f)|^2\bigr]
  = \EE\bigl[|\widehat{x}(f)|^2\bigr]\,\EE\bigl[|\widehat{r}_2(f)|^2\bigr]
    + \EE\bigl[|\widehat{y}(f)|^2\bigr]\,\EE\bigl[|\widehat{r}_1(f)|^2\bigr]
  = 2 v_\omega v_{\omega_r}.
\]

In Model~2 the coordinates of $\widetilde{\vec{N}}_1$ have a common mean $\mu=\omega\omega_r/n$ and variance $\sigma_1^2$. By permutation invariance their pairwise covariances are equal, say to $\tau_1$. Since their sum is fixed,
\[
  0=\Var\!\left(\sum_{c\in\ZZ_n}(\widetilde{\vec{N}}_1)_c\right)
   =n\sigma_1^2+n(n-1)\tau_1,
  \qquad
  \tau_1=-\frac{\sigma_1^2}{n-1}.
\]
Since $\sum_c\zeta^{fc}=0$, subtracting the mean from each coordinate leaves the Fourier coefficient unchanged. Thus
\[
  \widehat{\widetilde{N}}_1(f)
  =\sum_{c\in\ZZ_n} (\widetilde{\vec{N}}_1)_c\,\zeta^{fc}
  =\sum_{c\in\ZZ_n}\bigl((\widetilde{\vec{N}}_1)_c-\mu\bigr)\zeta^{fc}.
\]
This coefficient has mean zero. Separating the diagonal terms again gives
\[
  \EE\bigl[|\widehat{\widetilde{N}}_1(f)|^2\bigr]
  = n\sigma_1^2 + \tau_1 \sum_{\substack{c, d \in \ZZ_n \\ c \neq d}} \zeta^{f(c - d)}
  = n\sigma_1^2 + (-n)\left(-\frac{\sigma_1^2}{n - 1}\right)
  = \frac{n^2}{n - 1}\,\sigma_1^2.
\]
The two summands in $\widehat{N}_{\mathrm{M2}}(f)$ are independent, identically distributed and centered, so their second moments add. This proves~\eqref{eq:m2-var}.
\end{proof}

For HQC-1 ($n=17\,669$, $\omega=67$, $\omega_r=76$), Proposition~\ref{prop:second-moments} gives $v_\omega\approx 66.75$ and $v_{\omega_r}\approx 75.68$. For Model~2, numerical evaluation of the conditioned distribution~\eqref{eq:model2-def} by generating functions gives $\Var((\widetilde{\vec{N}}_1)_0)\approx 0.28586$. The second moments differ by about $0.0055\%$.
\[
  \EE\bigl[|\widehat{N}(f)|^2\bigr]\approx 10\,102.9,
  \qquad
  \EE\bigl[|\widehat{N}_{\mathrm{M2}}(f)|^2\bigr]\approx 10\,102.3.
\]
We measure $A^2$ in units of the cyclic second moment. For $A>0$, put
\begin{equation}\label{eq:eta-def}
  \eta := \frac{A^2}{2 v_\omega v_{\omega_r}},
  \qquad
  A = \sqrt{2 v_\omega v_{\omega_r}\,\eta}.
\end{equation}

For HQC-1, the amplitude $1\,421$ in Section~\ref{sec:dft-blocks} is about $14$ times the root-mean-square amplitude $\sqrt{2v_\omega v_{\omega_r}}\approx100.5$. Thus $\eta\approx200$.

\begin{samepage}
For a circular complex Gaussian $Z\sim\mathcal{CN}(0,V)$, the real and imaginary parts are independent centered Gaussians of variance $V/2$, so $\EE[|Z|^2]=V$. Integrating the density $\frac{1}{\pi V}e^{-|z|^2/V}$ in polar coordinates gives
\begin{equation}\label{eq:rayleigh-tail}
  \Pr\bigl[|Z| \ge r\bigr] = \exp\!\left(-\frac{r^2}{V}\right)
  \qquad (r \ge 0).
\end{equation}
\end{samepage}

\paragraph{The two Gaussian approximations.}
We can write the cyclic Fourier coefficient as a Hermitian inner product. Group its four factors into two vectors
\[
  \vec{a}_f :=
  \begin{pmatrix}
    \widehat{x}(f)\\ \widehat{y}(f)
  \end{pmatrix},
  \qquad
  \vec{b}_f :=
  \begin{pmatrix}
    \overline{\widehat{r}_2(f)}\\ \overline{\widehat{r}_1(f)}
  \end{pmatrix}
  \quad\text{in }\CC^2.
\]
With the convention $\langle\vec{a},\vec{b}\rangle=a_1\overline{b_1}+a_2\overline{b_2}$, we have the exact identity
\[
  \langle\vec{a}_f,\vec{b}_f\rangle
   = \widehat{x}(f)\,\widehat{r}_2(f)+\widehat{y}(f)\,\widehat{r}_1(f)
   = \widehat{N}(f).
\]

\begin{heuristic}[Complex Gaussian approximation at one frequency]
\label{heur:gauss-surrogate}
Fix $f\ne 0$.
\begin{itemize}
  \item In Model~2, replace $\widehat{N}_{\mathrm{M2}}(f)$ by a single $\mathcal{CN}(0,2v_\omega v_{\omega_r})$ variable. By~\eqref{eq:rayleigh-tail},
  \begin{equation}\label{eq:m2-gauss-tail}
    \Pr\bigl[|\widehat{N}_{\mathrm{M2}}(f)| \ge A\bigr]
    \approx \exp\!\left(-\frac{A^2}{2 v_\omega v_{\omega_r}}\right)
    = e^{-\eta}.
  \end{equation}
  \item For the cyclic noise, replace $\vec{a}_f,\vec{b}_f$ by vectors $\vec{a},\vec{b}\in\CC^2$ with four independent coordinates
  \[
    a_1,a_2\sim\mathcal{CN}(0,v_\omega),
    \qquad
    b_1,b_2\sim\mathcal{CN}(0,v_{\omega_r}).
  \]
  Use $\langle\vec{a},\vec{b}\rangle$ as the approximation to $\widehat{N}(f)$.
\end{itemize}
\emph{Status.} Each Gaussian factor has the exact second moment of the corresponding cyclic factor. For Model~2 we use $2v_\omega v_{\omega_r}$ in place of the second moment in~\eqref{eq:m2-var}. The Gaussian approximation itself yields no error bound. In Appendix~\ref{app:fourier-bounds}, we instead prove non-asymptotic bounds on both single-frequency tails directly; those bounds certify that the cyclic tail is far heavier than the Model~2 tail and quantify the error of the cyclic Gaussian estimate at our benchmark thresholds.
\end{heuristic}

\paragraph{Which pairs have the highest density?}
In Section~\ref{sec:toy-even}, two moderate imbalances could give a large product. For an inner product, the relative directions of the vectors also matter. The joint Gaussian density of $\vec{a},\vec{b}$ is proportional to
\[
  \exp\!\left(-\frac{\|\vec{a}\|^2}{v_\omega}
              -\frac{\|\vec{b}\|^2}{v_{\omega_r}}\right).
\]
We seek the smallest sum of normalized squared lengths subject to $|\langle\vec{a},\vec{b}\rangle|\ge A$. By the arithmetic--geometric mean inequality and Cauchy--Schwarz,
\begin{equation}\label{eq:cs-amgm}
  \frac{\|\vec{a}\|^2}{v_\omega} + \frac{\|\vec{b}\|^2}{v_{\omega_r}}
  \;\ge\; 2\,\frac{\|\vec{a}\|\,\|\vec{b}\|}{\sqrt{v_\omega v_{\omega_r}}}
  \;\ge\; \frac{2\,|\langle \vec{a}, \vec{b} \rangle|}{\sqrt{v_\omega v_{\omega_r}}}
  \;\ge\; \frac{2 A}{\sqrt{v_\omega v_{\omega_r}}}
  = 2\sqrt{2\eta}.
\end{equation}
Equality holds precisely when the vectors are proportional and both normalized squared lengths equal $\sqrt{2\eta}$. The minimum is linear in~$A$. For a single Gaussian in~\eqref{eq:m2-gauss-tail}, the exponent $\eta$ is quadratic in~$A$.

\filbreak
\paragraph{The tail probability in the Gaussian model.}
To compute the probability, we must include \emph{all} pairs with $|\langle\vec{a},\vec{b}\rangle|\ge A$. We first fix $\vec{a}$. The distribution of the inner product then depends on $\vec{a}$ only through its length.

\begin{proposition}[Tail of a complex Gaussian inner product]
\label{prop:gauss-inner-tail}
Let $\vec{a},\vec{b}\in\CC^2$ have independent coordinates $a_1,a_2\sim\mathcal{CN}(0,v_\omega)$ and $b_1,b_2\sim\mathcal{CN}(0,v_{\omega_r})$. Put $U:=\|\vec{a}\|^2/v_\omega$ and $\eta:=A^2/(2v_\omega v_{\omega_r})$ for $A>0$. For fixed $\vec{a}$ with $U=u>0$,
\begin{equation}\label{eq:cond-key-tail}
  \Pr\bigl[|\langle \vec{a}, \vec{b} \rangle| \ge A \mid \vec{a}\bigr]
  = \exp\!\left(-\frac{A^2}{\|\vec{a}\|^2 v_{\omega_r}}\right)
  = \exp\!\left(-\frac{2\eta}{u}\right).
\end{equation}
Averaging over $\vec{a}$ gives
\begin{equation}\label{eq:gauss-bessel}
  P_{\mathrm{G}}(\eta)
  :=\Pr\bigl[|\langle \vec{a}, \vec{b} \rangle| \ge A\bigr]
  = \int_0^\infty u\,e^{-u - 2\eta/u}\,du.
\end{equation}
\end{proposition}

\begin{proof}
For fixed $\vec{a}$ the variables $\overline{b_1},\overline{b_2}$ are independent with distribution $\mathcal{CN}(0,v_{\omega_r})$. Hence
\[
  \langle\vec{a},\vec{b}\rangle
  =a_1\overline{b_1}+a_2\overline{b_2}
  \sim\mathcal{CN}\bigl(0,(|a_1|^2+|a_2|^2)v_{\omega_r}\bigr).
\]
The second moment is $u v_\omega v_{\omega_r}$. Substituting it for $V$ in~\eqref{eq:rayleigh-tail} gives~\eqref{eq:cond-key-tail}.

It remains to average over $U$. By~\eqref{eq:rayleigh-tail}, the two summands in
\[
  U=\frac{|a_1|^2}{v_\omega}+\frac{|a_2|^2}{v_\omega}
\]
are independent exponential variables of mean~$1$. To obtain the density of their sum at $u$, we integrate over the possible splits $u=t+(u-t)$. This gives
\[
  \int_0^u e^{-t}e^{-(u-t)}\,dt=u e^{-u}\qquad (u>0).
\]
Multiplying the conditional probability $e^{-2\eta/u}$ by this density and integrating over $u>0$ gives~\eqref{eq:gauss-bessel}.
\end{proof}

The quantity $u+2\eta/u$ in the exponent is smallest at $u=\sqrt{2\eta}$, the normalized squared length of $\vec{a}$ at equality in~\eqref{eq:cs-amgm}. Appendix~\ref{app:gauss-integral} gives a closed form for the integral and proves that, as $\eta\to\infty$,
\begin{equation}\label{eq:gauss-asymp}
  P_{\mathrm{G}}(\eta)
  \sim \sqrt{\pi}\,(2\eta)^{3/4}\,e^{-2\sqrt{2\eta}}.
\end{equation}
At $\eta=200$, the exponential factor alone is about $2^{-57.7}$. The integral gives $P_{\mathrm{G}}(200)\approx 2^{-50.3}$. Proposition~\ref{prop:gauss-inner-tail} is exact for Gaussian vectors. Its application to the cyclic noise rests on Heuristic~\ref{heur:gauss-surrogate}.

Table~\ref{tab:fourier-tails} compares this cyclic Gaussian estimate $P_{\mathrm{G}}(\eta)$ with the Model~2 estimate $e^{-\eta}$ from~\eqref{eq:m2-gauss-tail} on HQC-1 across three thresholds. At $\eta = 200$ ($A \approx 1\,421$), a single conjugate pair $\pm f$ (which gives one event because $\widehat{N}(-f) = \overline{\widehat{N}(f)}$) reaches modulus at least~$A$ with estimated probability $2^{-50.3}$ on the cyclic channel versus $2^{-288.5}$ under Model~2---a heuristic gap of roughly $238$~bits despite matching second moments.

\begin{table}[!htbp]
\centering
\small
\caption{HQC-1 Gaussian tail estimates for a single nonzero frequency~$f$ at threshold $A = \sqrt{2 v_\omega v_{\omega_r}\,\eta}$ (rounded). The swing is the contribution of the pair $\pm 1$ in~\eqref{eq:load-single-harmonic}. The last two columns estimate the probability of modulus at least~$A$.}
\label{tab:fourier-tails}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$\eta$ & $A$ & Swing ($f = 1$) & Cyclic (Gaussian~\eqref{eq:gauss-bessel}) & Model~2~\eqref{eq:m2-gauss-tail} \\
\midrule
$40$  & $636$    & $\pm 27.6$ & $2^{-20.1}$ & $2^{-57.7}$  \\
$100$ & $1\,005$ & $\pm 43.7$ & $2^{-34.2}$ & $2^{-144.3}$ \\
$200$ & $1\,421$ & $\pm 61.7$ & $2^{-50.3}$ & $2^{-288.5}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Finite Hamming weights]
\label{rem:finite-weights}
Each Fourier coefficient of a binary polynomial of weight $w$ is a sum of $w$ unit vectors. In particular,
\[
  |\widehat{x}(f)|,\,|\widehat{y}(f)|\le\omega,
  \qquad
  |\widehat{r}_1(f)|,\,|\widehat{r}_2(f)|\le\omega_r.
\]
Equality in~\eqref{eq:cs-amgm} fixes the lengths of the two Gaussian vectors. It leaves open how the squared length of each vector is divided between its coordinates. For example, an equal division for HQC-1 at $\eta=200$ gives coordinate moduli
\[
  \sqrt{\frac{v_\omega\sqrt{2\eta}}{2}}\approx25.8\approx0.39\,\omega,
  \qquad
  \sqrt{\frac{v_{\omega_r}\sqrt{2\eta}}{2}}\approx27.5\approx0.36\,\omega_r.
\]
These values lie below the respective upper bounds. This comparison alone gives no estimate of the error in the Gaussian tail probability. Appendix~\ref{app:fourier-bounds} bounds this finite-weight effect directly at individual thresholds: for HQC-1 at $\eta=200$, $P_{\mathrm{G}}(200)$ overestimates the true cyclic tail by $1.55$ to $3.30$ bits (Table~\ref{tab:certified-fourier-bounds}).
\end{remark}

\section{Block errors at the outer decoding threshold}
\label{sec:block-failures}

We estimate the probability that more than $t$ blocks decode incorrectly, where $t$ is the correction radius of the outer code. The threshold $t+1$ is $16$ out of $46$ blocks for HQC-1, $17$ out of $56$ for HQC-3 and $30$ out of $90$ for HQC-5 (Table~\ref{tab:hqc-params}).

For HQC-1, our running example, the Fourier heuristic gives $2^{-120.4}$. This is about $2^{7.5}$ times the specification's Model~2 bound of $2^{-127.9}$ (Table~\ref{tab:spec-models}), and about $2^{10.3}$ times a calibrated Model~2 baseline using our simulated single-block error rates (Model~2$^*$, $2^{-130.7}$). We work through HQC-1 in detail in Sections~\ref{sec:expected-weight}--\ref{sec:model2-comparison} and apply the same calculation to HQC-3 and HQC-5 in Section~\ref{sec:higher-levels}.

Why can the estimates differ so much when Model~2 closely matches the variance of the total Hamming weight? The Hamming weight counts erroneous bits across the ring. The outer Reed--Solomon decoder receives one symbol per block, so the distribution of the errors among the blocks matters. Figure~\ref{fig:equal-weight-blocks} gives a simple example.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1mm,y=1mm,font=\footnotesize,
  bit/.style={inner sep=0pt,font=\footnotesize},
  heading/.style={inner sep=0pt,font=\footnotesize}]
  \node[heading] at (0,6.1) {Weight};
  \node[heading] at (40.9,6.1) {Received blocks};
  \node[heading] at (95.2,6.1) {Majority votes};
  \node[heading] at (119,6.1) {Block errors};
  \foreach \y/\na/\nb/\nc/\nd/\wrong in {0/1/1/1/1/0,-6.8/2/2/0/0/2}{
    \node[bit] at (0,\y) {$4$};
    \foreach \j/\ones in {0/\na,1/\nb,2/\nc,3/\nd}{
      \begin{scope}[shift={({10+16*\j},\y)}]
        \foreach \k in {0,1,2}{
          \ifnum\k<\ones\relax
            \fill[figTertiary!26] ({4.6*\k},-2.3) rectangle ({4.6*(\k+1)},2.3);
            \node[bit] at ({4.6*\k+2.3},0) {$\mathbf{1}$};
          \else
            \node[bit,text=black!60] at ({4.6*\k+2.3},0) {$0$};
          \fi
        }
        \draw[black!45,line width=0.35pt] (4.6,-2.3) -- (4.6,2.3)
          (9.2,-2.3) -- (9.2,2.3);
        \draw[black!80,line width=0.45pt] (0,-2.3) rectangle (13.8,2.3);
      \end{scope}
      \begin{scope}[shift={({84.5+5.6*\j},\y)}]
        \ifnum\ones>1\relax
          \fill[figSecondary!30] (0,-2.3) rectangle (4.6,2.3);
          \node[bit] at (2.3,0) {$\mathbf{1}$};
        \else
          \node[bit,text=black!60] at (2.3,0) {$0$};
        \fi
        \draw[black!80,line width=0.45pt] (0,-2.3) rectangle (4.6,2.3);
      \end{scope}
    }
    \draw[-{Stealth[length=2mm]},black!70,semithick] (75,\y) -- (81.5,\y);
    \node[bit] at (119,\y) {$\wrong$};
  }
\end{tikzpicture}
\caption{Four blocks of the length-$3$ repetition code. We transmit $000$ in each block. Both rows contain four flipped bits (green). Majority decoding corrects all four blocks in the first row and gives two wrong bits (red) in the second.}
\label{fig:equal-weight-blocks}
\end{figure}
\FloatBarrier

\filbreak
\subsection{Expected Hamming weight under a single harmonic}
\label{sec:expected-weight}

At position $c$, the integer count $N_c$ contributes a bit error before the addition of $\vec{e}$ precisely when $N_c$ is odd. If we model $N_c$ by a Poisson variable of mean $\lambda\ge 0$, the probability of an odd count is
\begin{equation}\label{eq:pois-parity}
  p(\lambda)
  := \sum_{j = 0}^\infty e^{-\lambda}\frac{\lambda^j}{j!}\cdot\frac{1 - (-1)^j}{2}
  = \frac{1 - e^{-2\lambda}}{2}.
\end{equation}
For HQC-1 the mean count per coordinate is $\bar\lambda:=2\omega\omega_r/n=10\,184/17\,669\approx0.5764$, so $p(\bar\lambda)\approx0.3421$. At a given position the additive error $\vec{e}$ flips the bit independently of $N_c$ with probability $p_e:=\omega_e/n\approx0.0043$. The resulting bit-error probability in this model is
\begin{equation}\label{eq:pois-with-e}
  p_{\mathrm{tot}}(\lambda) := (1 - 2 p_e)\,p(\lambda) + p_e.
\end{equation}
At the mean intensity this gives $p_{\mathrm{tot}}(\bar\lambda)\approx0.3435$. For comparison, the exact marginal in Table~\ref{tab:spec-models} is $p^*\approx0.3449$.

Suppose that we increase the mean count at one position and decrease it by the same amount at another, starting from $\bar\lambda$ at both positions. Since $p'(\lambda)=e^{-2\lambda}$ decreases with $\lambda$, the increase in the first probability is smaller than the decrease in the second. More generally, starting from equal means at all positions, any nontrivial redistribution of the same total intensity lowers the expected weight. Figure~\ref{fig:parity-concavity} shows the tangent at $\bar\lambda$.

\begin{proposition}[Expected weight at fixed total intensity in the Poisson model]
\label{prop:concavity}
Let $p(\lambda) = (1 - e^{-2\lambda})/2$ and $\bar\lambda > 0$. For any real perturbations $\delta_0, \dots, \delta_{n - 1}$ with $\sum_{c \in \ZZ_n} \delta_c = 0$ and $\bar\lambda + \delta_c \ge 0$ for all~$c$,
\begin{equation}\label{eq:concavity-exact}
  \sum_{c \in \ZZ_n} \bigl(p(\bar\lambda + \delta_c) - p(\bar\lambda)\bigr)
  = -\frac{1}{2}\,e^{-2\bar\lambda} \sum_{c \in \ZZ_n} \bigl(e^{-2\delta_c} - 1 + 2\delta_c\bigr)
  \le 0,
\end{equation}
with equality if and only if $\delta_c = 0$ for all~$c$. Expanding in small $\delta_c$ gives $-e^{-2\bar\lambda}\sum_{c \in \ZZ_n}\delta_c^2 + O\bigl(\sum_{c} |\delta_c|^3\bigr)$. In particular, for a single cosine perturbation $\delta_c = \frac{2A}{n}\cos(\frac{2\pi f c}{n} - \psi)$ with $f \in \ZZ_n \setminus \{0\}$ ($n > 3$ prime) and $A/n$ small,
\begin{equation}\label{eq:concavity-cosine}
  \sum_{c \in \ZZ_n} \bigl(p(\bar\lambda + \delta_c) - p(\bar\lambda)\bigr)
  = -e^{-2\bar\lambda}\,\frac{2 A^2}{n} + O\!\left(\frac{A^4}{n^3}\right).
\end{equation}
\end{proposition}

\begin{proof}
Since $\sum_{c \in \ZZ_n} \delta_c = 0$, we may add $-e^{-2\bar\lambda}\sum_{c} \delta_c = 0$ to obtain
\[
  \sum_{c \in \ZZ_n} \bigl(p(\bar\lambda + \delta_c) - p(\bar\lambda)\bigr)
  = \frac{1}{2}\,e^{-2\bar\lambda} \sum_{c \in \ZZ_n} \bigl(1 - e^{-2\delta_c}\bigr)
  = -\frac{1}{2}\,e^{-2\bar\lambda} \sum_{c \in \ZZ_n} \bigl(e^{-2\delta_c} - 1 + 2\delta_c\bigr).
\]
Because $e^x - 1 - x \ge 0$ for every real~$x$, with equality only at $x = 0$, every summand is nonnegative and~\eqref{eq:concavity-exact} follows. Expanding $e^{-2\delta_c} - 1 + 2\delta_c = 2\delta_c^2 - \frac{4}{3}\delta_c^3 + O(\delta_c^4)$ gives the small-$\delta_c$ estimate.

\filbreak
For $\delta_c = \frac{2A}{n}\cos(\frac{2\pi f c}{n} - \psi)$, we have $|\delta_c| \le 2A/n$ uniformly. Using $\cos^2\theta = \frac{1 + \cos(2\theta)}{2}$ and $\cos^3\theta = \frac{3}{4}\cos\theta + \frac{1}{4}\cos(3\theta)$, and noting that $f, 2f, 3f$ are all nonzero modulo the prime $n > 3$, we obtain $\sum_{c \in \ZZ_n} \delta_c^2 = \frac{4A^2}{n^2}\cdot\frac{n}{2} = \frac{2A^2}{n}$ and $\sum_{c \in \ZZ_n} \delta_c^3 = 0$, leaving an error of order $n\cdot (A/n)^4 = A^4/n^3$.
\end{proof}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\footnotesize]
\begin{axis}[
  scale only axis, width=74mm, height=37mm,
  xmin=0, xmax=1.35, ymin=0, ymax=0.56,
  xtick={0,0.4167,0.5764,0.7370,1.2},
  xticklabels={$0$,$0.42$,$\bar\lambda$,$0.74$,$1.2$},
  ytick={0,0.2,0.4,0.5},
  tick label style={font=\scriptsize},
  axis on top,
  xlabel={mean count $\lambda$},
  ylabel={probability of an odd count\ $p(\lambda)$},
  ylabel style={yshift=-2pt}
]
  \addplot[black!45, densely dotted, domain=0:1.35] {0.5};
  \addplot[figSecondary, thick, dashed, domain=0.05:1.22] {0.3421 + 0.3158*(x - 0.5764)};
  \addplot[figPrimary, thick, domain=0:1.35, samples=120] {0.5*(1 - exp(-2*x))};
  \draw[black!40, densely dotted] (0.4167,0) -- (0.4167,0.2827);
  \draw[black!40, densely dotted] (0.5764,0) -- (0.5764,0.3421);
  \draw[black!40, densely dotted] (0.7370,0) -- (0.7370,0.3855);
  \fill[figPrimary] (0.4167,0.2827) circle[radius=1.3pt];
  \fill[figSecondary] (0.5764,0.3421) circle[radius=1.4pt];
  \fill[figPrimary] (0.7370,0.3855) circle[radius=1.3pt];
  \node[font=\scriptsize, text=figSecondary, anchor=south east, inner sep=1.5pt] at (0.64,0.41) {tangent at $\bar\lambda$};
  \node[font=\scriptsize, text=figPrimary, anchor=north west, inner sep=1.5pt] at (0.76,0.37) {$p(\lambda)$};
\end{axis}
\end{tikzpicture}
\caption{The probability of an odd count in the Poisson model lies below its tangent except at $\bar\lambda$. For the HQC-1 example with $A=1\,421$, the three dots mark the trough, mean and peak intensities ($0.42$, $0.58$ and $0.74$).}
\label{fig:parity-concavity}
\end{figure}
\FloatBarrier

For the HQC-1 example with $A=1\,421$, the leading term in~\eqref{eq:concavity-cosine} gives a change of $-72.2$ in the expected weight. Evaluating the full sum in~\eqref{eq:concavity-exact} gives $-72.6$. Adding $\vec{e}$ multiplies this difference by $1-2p_e\approx0.9914$, giving $-72.0$. Thus the Poisson model predicts a small \emph{decrease} in the expected number of erroneous bits across the ring.

\subsection{Decoding a single block}
\label{sec:single-block}

Return to the HQC-1 example with frequencies $\pm1$ in Section~\ref{sec:dft-blocks}. Write $\mu_i:=K_i-R_i$ for the mean plus the cosine in~\eqref{eq:load-single-harmonic}. For $A=1\,421$ the cosine has amplitude $61.7$, and the profile $\mu_i$ ranges from about $160$ to $283$. The full load $K_i$ also includes the other frequencies through $R_i$.

At the peak of this profile the mean count per position is about $283/384\approx0.7370$. In the Poisson model the bit-error probability rises from $0.3435$ to $0.3865$, a difference of $0.0430$. How much does a change of this size matter to a decoder that must recover an entire byte?

\paragraph{A comparison with one competing codeword.}
For HQC-1 the inner code $\mathcal{C}_2=\RM(1,7)^3$ has length $384$ and $254$ nonzero codewords of minimum weight $192$. Consider a competitor at distance $192$ from the transmitted word. It is at least as close to the received word as the transmitted word if at least $96$ of the $192$ differing positions are flipped. Exactly $96$ flips among these positions give a tie.

Under independent bit flips of probability $p$, the probability of this pairwise event is
\[
  \sum_{j=96}^{192}\binom{192}{j}p^j(1-p)^{192-j}.
\]
It rises from $5.85\cdot10^{-6}$ at $p=0.3435$ to $9.06\cdot10^{-4}$ at $p=0.3865$, a factor of about $155$ ($127$ if we start at $p^*=0.3449$). This comparison includes ties and considers only one competitor. To account for all competitors and the decoder's tie rule, we measure the fraction of incorrectly decoded blocks directly.

\filbreak
\paragraph{Single-block experiment.}
We run the unmodified $\RM(1,7)^3$ decoder on one $384$-bit block with simulated noise. At each position we sum two independent draws from the hypergeometric distribution~\eqref{eq:hyp-marginal}, one for each product. In this experiment we draw the counts independently across positions. We reduce them modulo~$2$ and apply independent bit flips of probability $\omega_e/n$ to model the additive error.

We group the trials by the sum $K$ of the integer counts before reduction. Write $q_{\mathrm{blk}}(K)$ for the fraction of trials in each group in which the decoder returned the wrong byte. The table shows selected loads, with about $4\cdot10^6$ trials per load.
\begin{center}
\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Block load $K$ & $200$ & $221$ & $240$ & $260$ & $283$ & $300$ \\
$q_{\mathrm{blk}}(K)$ & $8.0\cdot 10^{-6}$ & $2.32\cdot 10^{-4}$ & $2.39\cdot 10^{-3}$ & $1.36\cdot 10^{-2}$ & $5.57\cdot 10^{-2}$ & $1.16\cdot 10^{-1}$ \\
\bottomrule
\end{tabular}
\end{center}
At $K=200$ we observed $33$ errors in $4.14\cdot10^6$ trials, with a relative standard error of about $17\%$. For the tabulated loads $K\ge221$ the relative standard error was below $3\%$. At $K=160$ we observed no errors in $3.88\cdot10^6$ trials.

The loads $160$ and $283$ are about equally far from the mean load $221$ (Figure~\ref{fig:block-wave-and-q}). At $K=221$ the observed error fraction was already small, $2.32\cdot10^{-4}$, so there was little room for it to decrease. At $K=283$ it rose to $5.57\cdot10^{-2}$, about $240$ times as large.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\footnotesize]
\begin{axis}[
  name=A,
  scale only axis, width=51mm, height=46mm,
  xmin=0, xmax=45, ymin=148, ymax=302,
  xtick={0,15,30,45}, ytick={160,200,240,280},
  tick label style={font=\scriptsize},
  axis on top,
  xlabel={block index $i$},
  ylabel={load $\mu_i = K_i - R_i$},
  ylabel style={yshift=-2pt}
]
  \addplot[fill=figTertiary!18, draw=none] coordinates {
    (11,221.33) (12,229.69) (13,237.94) (14,245.88) (15,253.35) (16,260.24)
    (17,266.40) (18,271.72) (19,276.10) (20,279.46) (21,281.74) (22,282.90)
    (23,282.91) (24,281.77) (25,279.51) (26,276.16) (27,271.79) (28,266.49)
    (29,260.34) (30,253.47) (31,246.00) (32,238.06) (33,229.82) (34,221.42)
    (34,221.33)
  } \closedcycle;
  \addplot[black!55, dashed, thin, domain=0:45] {221.33};
  \addplot[figPrimary, thick] coordinates {
    (0,159.75) (1,160.90) (2,163.17) (3,166.52) (4,170.90) (5,176.21)
    (6,182.36) (7,189.24) (8,196.71) (9,204.65) (10,212.89) (11,221.29)
    (12,229.69) (13,237.94) (14,245.88) (15,253.35) (16,260.24) (17,266.40)
    (18,271.72) (19,276.10) (20,279.46) (21,281.74) (22,282.90) (23,282.91)
    (24,281.77) (25,279.51) (26,276.16) (27,271.79) (28,266.49) (29,260.34)
    (30,253.47) (31,246.00) (32,238.06) (33,229.82) (34,221.42) (35,213.02)
    (36,204.77) (37,196.83) (38,189.35) (39,182.46) (40,176.30) (41,170.97)
    (42,166.58) (43,163.21) (44,160.93) (45,159.76)
  };
  \fill[figPrimary] (23,282.91) circle[radius=1.3pt];
  \node[font=\scriptsize, text=figPrimary, anchor=south] at (23,285) {peak $283$};
  \node[font=\scriptsize, text=figTertiary, align=center] at (22.5,244) {$23$ boosted\\[-1pt]blocks};
  \node[font=\scriptsize, text=black!65, anchor=south west, inner sep=1.5pt] at (0.6,222.5) {$\bar K \approx 221$};
  \node[font=\scriptsize, text=black!65, anchor=south west, inner sep=1.5pt] at (4.5,153) {$160$};
  \node[anchor=north west, font=\footnotesize] at (rel axis cs:0.02, 0.98) {(a)};
\end{axis}
\begin{axis}[
  name=B,
  at={($(A.east)+(17mm,0)$)}, anchor=west,
  scale only axis, width=52mm, height=46mm,
  ymode=log,
  xmin=193, xmax=317, ymin=1.5e-6, ymax=4e-1,
  xtick={200,240,280}, ytick={1e-5,1e-4,1e-3,1e-2,1e-1},
  tick label style={font=\scriptsize},
  axis on top,
  xlabel={block load $K$},
  ylabel={$q_{\mathrm{blk}}(K)$},
  ylabel style={yshift=-2pt}
]
  \addplot[fill=figTertiary!18, draw=none] coordinates {
    (221,1.5e-6) (283,1.5e-6) (283,4e-1) (221,4e-1)
  } \closedcycle;
  \addplot[figPrimary, thick] coordinates {
    (195,2.4509e-06) (200,7.9745e-06) (205,1.4776e-05) (210,3.8826e-05)
    (215,1.0445e-04) (221,2.3188e-04) (225,4.0208e-04) (230,7.7495e-04)
    (235,1.3570e-03) (240,2.3892e-03) (245,3.8925e-03) (250,6.0938e-03)
    (255,9.3060e-03) (260,1.3615e-02) (265,1.9461e-02) (270,2.7025e-02)
    (275,3.6260e-02) (280,4.7649e-02) (283,5.5690e-02) (290,7.7343e-02)
    (295,9.5856e-02) (300,1.1597e-01) (305,1.3900e-01) (310,1.6365e-01)
    (315,1.9040e-01)
  };
  \draw[black!50, densely dotted] (221,2.3188e-4) -- (283,2.3188e-4);
  \draw[{Stealth[length=2mm]}-{Stealth[length=2mm]}, figSecondary, thick]
    (283,2.6e-4) -- (283,5.0e-2)
    node[midway, right=2pt, font=\scriptsize, text=figSecondary] {$240\times$};
  \fill[figPrimary] (221,2.3188e-4) circle[radius=1.3pt];
  \fill[figPrimary] (283,5.5690e-2) circle[radius=1.3pt];
  \node[font=\scriptsize, text=black!70, anchor=north west, inner sep=1.5pt] at (221,1.6e-4) {$221$};
  \node[font=\scriptsize, text=figPrimary, anchor=south east, inner sep=1.5pt] at (282,6.2e-2) {$283$};
  \node[anchor=north west, font=\footnotesize] at (rel axis cs:0.02, 0.98) {(b)};
\end{axis}
\end{tikzpicture}
\caption{Block loads and inner decoding on HQC-1. \textbf{(a)}~The mean plus one cosine, $\mu_i=K_i-R_i$, for $f=1$, $A=1\,421$ and $\psi=\pi$. The shaded region contains the $23$ blocks for which $\mu_i>\bar K$. \textbf{(b)}~Error fractions in the single-block experiment, on a logarithmic scale. The shaded interval runs from the rounded mean load $221$ to the peak of the profile at $283$.}
\label{fig:block-wave-and-q}
\end{figure}
\FloatBarrier

\filbreak
\subsection{Probability of multiple block errors}
\label{sec:multiple-block-errors}

We now estimate the probability that at least $m$ of the $n_1$ blocks decode incorrectly. For $m=t+1$, this event is necessary for decryption failure by~\eqref{eq:dfr-block-bound}. The converse need not hold (Remark~\ref{rem:rs-parity}).

\begin{heuristic}[Block errors under a single harmonic]
\label{heur:wave-dfr}
Fix a frequency $f$ and an amplitude $A=\sqrt{2v_\omega v_{\omega_r}\,\eta}$. To pass from one block to $n_1$ blocks, we make three assumptions.
\begin{enumerate}
  \item \emph{Loads.} We replace the full load $K_i$ by $\mu_i(\eta)=K_i-R_i$, the mean plus one cosine in~\eqref{eq:load-single-harmonic}. We use phase $\psi=0$ here. Figure~\ref{fig:block-wave-and-q}(a) uses $\psi=\pi$ to center the peak.
  \item \emph{Error probabilities.} We estimate the error probability of block $i$ by $q_{\mathrm{blk}}(\mu_i(\eta))$, interpolating linearly between adjacent integer loads. Below $K=180$ (for HQC-1) we observed no errors and set the rate to zero by convention.
  \item \emph{Independence.} Given the profile, we treat the block errors as independent.
\end{enumerate}
The probability of at least $m$ wrong blocks in this model is
\begin{equation}\label{eq:pois-bin}
  Q_f(m \mid \eta)
  := [T^{\ge m}] \prod_{i = 0}^{n_1 - 1} \bigl(1 - q_{\mathrm{blk}}(\mu_i(\eta)) + q_{\mathrm{blk}}(\mu_i(\eta))\,T\bigr),
\end{equation}
where the coefficient of $T^j$ is the probability of exactly $j$ wrong blocks and $[T^{\ge m}]$ sums these coefficients for $j\ge m$.

\emph{Status.} These assumptions about the full set of blocks do not follow from the single-block experiment or from Proposition~\ref{prop:concavity}.
\end{heuristic}

\subsection{Comparison with Model~2}
\label{sec:model2-comparison}

For HQC-1 take $m=16$. At $f=1$ and $\eta=200$ ($A\approx1\,421$), Heuristic~\ref{heur:wave-dfr} gives $Q_1(16\mid200)\approx 2^{-77.24}$. For a flat profile $\mu_i\equiv221$ the estimate is $2^{-153.4}$. Both numbers refer to prescribed profiles.

To compare Heuristic~\ref{heur:wave-dfr} fairly against permutation-invariant Model~2 noise, we must separate cyclic block correlations from the conservatism of the specification's inner-block bound. The specification's Model~2 bound in Table~\ref{tab:spec-models} ($2^{-127.9}$ for HQC-1) upper-bounds each block's decoding failure probability via an analytic union bound over competing codewords of $\mathcal{C}_2$~\cite[Proposition~6.1.4]{HQC26}, whereas Heuristic~\ref{heur:wave-dfr} uses the empirically measured single-block curve $q_{\mathrm{blk}}(K)$ of the actual $\RM(1,7)^\nu$ decoder.

We therefore define a calibrated baseline, denoted \emph{Model~2$^*$}, that pairs the Model~2 block loads with the same simulated single-block error rates $q_{\mathrm{blk}}(K)$. Under Model~2, the total integer load $2\omega\omega_r$ is fixed, while the block loads fluctuate as sums of $2n_2$ hypergeometric coordinates~\eqref{eq:hyp-marginal} conditioned on that total. Pairing these block loads with $q_{\mathrm{blk}}(K)$ via exponential tilting and saddle-point conditioning yields the Model~2$^*$ estimate for at least $m$ wrong blocks. For HQC-1 at $m=16$, Model~2$^*$ gives $2^{-130.7}$, which is $2.8$~bits below the specification's conservative Model~2 bound of $2^{-127.9}$.

\paragraph{Averaging over amplitudes.}
How often does each profile occur? Here we make a further approximation. We use the Gaussian model of Heuristic~\ref{heur:gauss-surrogate} to weight each range of amplitudes by its probability. For instance, multiplying $Q_1(16\mid200)$ by the tail probability $P_{\mathrm{G}}(200)\approx2^{-50.33}$ gives $2^{-127.6}$. This rough comparison uses one profile for the whole tail.

To allow the profile to vary with $\eta$, we use the density $-P'_{\mathrm{G}}(\eta)$ of the normalized squared amplitude in Proposition~\ref{prop:gauss-inner-tail}. For one frequency, the estimated contribution from $\eta\ge\eta_0$ is
\[
  \int_{\eta_0}^\infty \bigl(-P'_{\mathrm{G}}(\eta)\bigr)\,Q_f(m\mid\eta)\,d\eta,
  \qquad \eta_0=40.
\]
In Figure~\ref{fig:integrand-and-crossover}(a), the dashed line marks the location $\eta^*$ of the maximum of the integrand. The shaded area represents the integral. For $m=16$ and $f=1$ we have $\eta^*\approx275$, and the integral is approximately $2^{-122.5}$.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\footnotesize]
\begin{axis}[
  name=A,
  scale only axis, width=51mm, height=46mm,
  xmin=0, xmax=1, ymin=0, ymax=1.26,
  xtick={0.14,0.42}, xticklabels={$\eta_0$,$\eta^*$},
  ytick=\empty,
  tick label style={font=\footnotesize},
  xlabel={normalized squared amplitude $\eta$},
  ylabel={$(-P'_{\mathrm{G}}(\eta))\,Q_f(m\mid\eta)$},
  ylabel style={yshift=-2pt}
]
  \def\integrandSketch{%
    (axis cs:0.14,0.10)
    .. controls (axis cs:0.25,0.23) and (axis cs:0.28,1.00) .. (axis cs:0.42,1.00)
    .. controls (axis cs:0.59,1.00) and (axis cs:0.59,0.37) .. (axis cs:0.72,0.16)
    .. controls (axis cs:0.80,0.03) and (axis cs:0.90,0.015) .. (axis cs:1.00,0.012)}
  \fill[figTertiary!20] \integrandSketch -- (axis cs:1,0) -- (axis cs:0.14,0) -- cycle;
  \draw[black!45,thin] (axis cs:0,0.023)
    .. controls (axis cs:0.05,0.029) and (axis cs:0.10,0.053) .. (axis cs:0.14,0.10);
  \draw[figTertiary,thin] (axis cs:0.14,0) -- (axis cs:0.14,0.10);
  \draw[figPrimary,thick] \integrandSketch;
  \draw[figSecondary,thick,dashed] (axis cs:0.42,0) -- (axis cs:0.42,1);
  \fill[figSecondary] (axis cs:0.42,1) circle[radius=1.6pt];
  \node[text=figSecondary,anchor=west,inner sep=0pt,font=\scriptsize] (top)
    at (axis cs:0.60,1.01) {maximum};
  \draw[-{Stealth[length=1.35mm]},figSecondary,thin]
    ([xshift=-1mm]top.west) -- (axis cs:0.445,1);
  \node[text=figTertiary,font=\scriptsize,inner sep=0pt] at (axis cs:0.55,0.27) {integral};
  \node[anchor=north west] at (rel axis cs:0.02,0.98) {(a)};
  \node[anchor=north east,font=\scriptsize\itshape,text=black!65]
    at (rel axis cs:0.98,0.98) {schematic};
\end{axis}
\begin{axis}[
  name=B,
  at={($(A.east)+(17mm,0)$)}, anchor=west,
  scale only axis, width=52mm, height=46mm,
  xmin=1, xmax=18, ymin=-158, ymax=4,
  xtick={1,4,8,12,16}, ytick={0,-40,-80,-120,-160},
  tick label style={font=\scriptsize},
  axis on top,
  xlabel={wrong blocks $m$},
  ylabel={$\log_2 \Pr[\ge m \text{ fail}]$},
  ylabel style={yshift=-2pt}
]
  \addplot[fill=figTertiary!14, draw=none] coordinates {
    (1,-158) (4,-158) (4,4) (1,4)
  } \closedcycle;
  \draw[black!50, densely dotted] (16,-158) -- (16,4);
  \addplot[figSecondary, thick, dashed] coordinates {
    (1,-4.56) (2,-10.21) (3,-16.55) (4,-23.40) (5,-30.69) (6,-38.36)
    (7,-46.36) (8,-54.68) (9,-63.29) (10,-72.17) (11,-81.31) (12,-90.71)
    (13,-100.35) (14,-110.24) (15,-120.36) (16,-130.71) (17,-141.29) (18,-152.11)
  };
  \addplot[figPrimary, thick] coordinates {
    (1,-23.90) (2,-28.74) (3,-34.22) (4,-40.17) (5,-46.49) (6,-53.10)
    (7,-59.92) (8,-66.90) (9,-73.92) (10,-80.92) (11,-87.84) (12,-94.68)
    (13,-101.50) (14,-108.36) (15,-115.34) (16,-122.51) (17,-129.96) (18,-137.79)
  };
  \fill[figPrimary] (16,-122.51) circle[radius=1.3pt];
  \fill[figSecondary] (16,-130.71) circle[radius=1.3pt];
  \node[font=\scriptsize, text=figTertiary, align=center] at (2.5,-128) {direct\\[-1pt]MC};
  \node[font=\scriptsize, text=figSecondary, anchor=south west, inner sep=1.5pt] at (5.0,-32) {Model~2$^*$};
  \node[font=\scriptsize, text=figPrimary, anchor=north east, inner sep=1.5pt] at (11.5,-89) {wave ($f=1$)};
  \node[font=\scriptsize, text=black!65, anchor=south east, inner sep=1.5pt] at (15.8,-156) {$m = 16$};
  \node[anchor=north east, font=\footnotesize] at (rel axis cs:0.97, 0.97) {(b)};
\end{axis}
\end{tikzpicture}
\caption{Averaging over amplitudes. \textbf{(a)}~Schematic of the integrand for fixed $m$ and $f$ on a linear scale. The shading starts at $\eta_0$. \textbf{(b)}~For each $m$, the solid curve shows the base-$2$ logarithm of this integral for HQC-1 with $f=1$ and $\eta_0=40$. The dashed curve shows the calibrated Model~2$^*$ estimate for at least $m$ wrong blocks. The shaded range is $m\le4$.}
\label{fig:integrand-and-crossover}
\end{figure}
\FloatBarrier

\filbreak
Summing the contributions for $f=1,\ldots,20$ gives the Fourier estimate $2^{-120.4}$. The sum is $4.3$ times the contribution from $f=1$ alone, a difference of $2.1$ bits. Unlike the single-frequency tail bounds proved in Appendix~\ref{app:fourier-bounds}, this multi-block estimate remains heuristic: we do not bound the effects of overlapping events across frequencies, omitted frequencies, the residual loads $R_i$, or dependence between block errors. We examine how the finite-weight bounds of Appendix~\ref{app:fourier-bounds} (Remark~\ref{rem:finite-weights}) affect these estimates in Section~\ref{sec:higher-levels}.

\paragraph{What can direct simulation tell us?}
In Figure~\ref{fig:integrand-and-crossover}(b) the single-frequency contribution lies well below the Model~2$^*$ curve for $m\le4$. The curves cross near $m=14$. A direct simulation of $10^8\approx2^{26.6}$ decryptions can probe the shaded region, where the Model~2$^*$ estimate for at least four wrong blocks is $2^{-23.4}$. Agreement there tells us little about $m=16$.

\subsection{Extension to HQC-3 and HQC-5}
\label{sec:higher-levels}

We now apply the same single-block measurement, Heuristic~\ref{heur:wave-dfr} and calibrated Model~2$^*$ calculation to HQC-3 and HQC-5. Their outer Reed--Solomon thresholds $t+1$ are $17$ out of $56$ blocks and $30$ out of $90$ blocks (Table~\ref{tab:hqc-params}).

\paragraph{Single-block experiment for HQC-3 and HQC-5.}
Both parameter sets use the inner code $\RM(1,7)^5$ of length $n_2=640$ (five $128$-bit copies instead of three); they differ in the hypergeometric coordinate distribution~\eqref{eq:hyp-marginal} and the additive bit-flip probability $\omega_e/n$. We ran the unmodified $\RM(1,7)^5$ decoder with roughly $1.3\cdot10^6$ trials per integer load $K$ for each parameter set. For both sets we observed no errors below $K=364$ and set $q_{\mathrm{blk}}(K)=0$ there.
\begin{center}
\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Block load $K$ & $411$ & $440$ & $480$ & $500$ & $546$ & $582$ \\
\midrule
$q_{\mathrm{blk}}(K)$, HQC-3 & $9.6\cdot 10^{-6}$ & $2.26\cdot 10^{-4}$ & $3.19\cdot 10^{-3}$ & $8.67\cdot 10^{-3}$ & $4.90\cdot 10^{-2}$ & $1.20\cdot 10^{-1}$ \\
$q_{\mathrm{blk}}(K)$, HQC-5 & $1.8\cdot 10^{-5}$ & $1.90\cdot 10^{-4}$ & $2.92\cdot 10^{-3}$ & $8.13\cdot 10^{-3}$ & $4.67\cdot 10^{-2}$ & $1.17\cdot 10^{-1}$ \\
\bottomrule
\end{tabular}
\end{center}
The loads $411$ and $440$ are the rounded mean block loads $\bar{K}$ for HQC-3 and HQC-5, while $546$ and $582$ are the peak loads reached by the dominant single-frequency waves below. At $K=411$ we observed $14$ errors in $1.45\cdot10^6$ trials for HQC-3 (relative standard error $27\%$) and $22$ errors in $1.22\cdot10^6$ trials for HQC-5 ($21\%$). At $K=440$ the relative standard error is about $6\%$, and for $K\ge480$ it is below $2\%$. Because both parameter sets share $\RM(1,7)^5$, their measured curves $q_{\mathrm{blk}}(K)$ track each other closely across the tested loads.

\paragraph{Dominant waves and multiple block errors.}
Using these measured curves $q_{\mathrm{blk}}(K)$, we evaluate Heuristic~\ref{heur:wave-dfr} at $m=17$ (HQC-3) and $m=30$ (HQC-5). For the calibrated Model~2$^*$ baseline on each parameter set, we pair the same measured error rates with the hypergeometric law of block loads conditioned on a fixed total~\eqref{eq:hyp-marginal}, evaluated by exponential tilting and saddle-point conditioning exactly as for HQC-1. Table~\ref{tab:dominant-wave} compares the dominant $f=1$ wave across all three parameter sets, including HQC-1 at its integrand peak $\eta^*=275$ for reference.

\begin{table}[!htbp]
\centering
\small
\setlength{\tabcolsep}{4.5pt}
\caption{Dominant single-frequency wave ($f=1$) in Heuristic~\ref{heur:wave-dfr} at the outer threshold $m=t+1$. Here $\eta^*$ is the peak of the amplitude integrand $(-P'_{\mathrm{G}}(\eta))\,Q_1(m\mid\eta)$, $\bar{K}$ is the rounded mean block load, and $\mu_{\max}$ is the rounded peak block load at $\eta^*$. The final column gives $q_{\mathrm{blk}}(\mu_{\max})/q_{\mathrm{blk}}(\bar{K})$, rounded to two significant digits.}
\label{tab:dominant-wave}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Parameter set & Peak $\eta^*$ & $\bar{K} \to \mu_{\max}$ & $q_{\mathrm{blk}}(\bar{K})$ & $q_{\mathrm{blk}}(\mu_{\max})$ & Increase \\
\midrule
HQC-1 & $275$    & $221 \to 294$ & $2.32\cdot 10^{-4}$ & $9.18\cdot 10^{-2}$ & $400\times$ \\
HQC-3 & $623$    & $411 \to 546$ & $9.6\cdot 10^{-6}$  & $4.90\cdot 10^{-2}$ & $5\,100\times$ \\
HQC-5 & $1\,038$ & $440 \to 582$ & $1.90\cdot 10^{-4}$ & $1.17\cdot 10^{-1}$ & $610\times$ \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:dominant-wave} shows why the dominant amplitude $\eta^*$ grows sharply across the three parameter sets. On HQC-3, the baseline block error rate at $\bar{K}\approx411$ is roughly twenty times smaller than on HQC-1, so the dominant contribution to $17$ wrong blocks comes from a stronger wave ($\eta^*=623$) that raises the peak block error rate by about $5\,100\times$. On HQC-5, the baseline rate at $\bar{K}\approx440$ is close to that of HQC-1, but the higher threshold of $30$ wrong blocks out of $90$ shifts the peak to $\eta^*=1\,038$, where the peak block error rate exceeds $10^{-1}$.

Table~\ref{tab:hqc-fourier-comparison} reports the resulting multi-block estimates. Summing Heuristic~\ref{heur:wave-dfr} over $f=1,\ldots,20$ multiplies the $f=1$ integral by $4.3$ for HQC-1 ($+2.1$ bits), $4.1$ for HQC-3 ($+2.0$ bits) and $7.4$ for HQC-5 ($+2.9$ bits). On HQC-5, the larger multiplier reflects both slower decay of $\gamma_f$ across $n_1 = 90$ blocks and a discrete sampling resonance at $f = 18$, which divides $n_1 = 90$ (analyzed in Section~\ref{sec:passband-weak-keys}; at fixed phase $\psi = 0$, $f = 18$ contributes about $13\%$ of the HQC-5 sum and drops by $2.2$ bits when averaged over~$\psi$). Frequencies $f>20$ add less than $0.01$ bits even for $n_1=90$, because the factor $\gamma_f$ in~\eqref{eq:gamma-def} attenuates higher frequencies.

\begin{table}[!htbp]
\centering
\footnotesize
\setlength{\tabcolsep}{3pt}
\caption{Heuristic estimates for the probability of at least $t+1$ wrong inner blocks out of $n_1$ across HQC-1, HQC-3, and HQC-5. The Model~2 column reproduces the specification's analytic upper bounds from Table~\ref{tab:spec-models}, which use a conservative union bound for inner-block decoding. The Model~2$^*$ column pairs the fixed-total hypergeometric block-load law of Model~2 with the same simulated single-block error rates $q_{\mathrm{blk}}(K)$ used in the Fourier columns. The final two columns give the base-$2$ logarithm of the ratio of the summed Fourier estimate ($f=1,\ldots,20$) to Model~2 and to Model~2$^*$, computed before rounding.}
\label{tab:hqc-fourier-comparison}
\begin{tabular}{@{}lccccccc@{}}
\toprule
& & & & \multicolumn{2}{c}{Fourier} & \multicolumn{2}{c}{\textbf{Gap (bits)}} \\
\cmidrule(lr){5-6}\cmidrule(l){7-8}
Parameter set & $(t+1)/n_1$ & Model~2 & Model~2$^*$ & $f=1$ & \textbf{$f=1,\ldots,20$} & \textbf{vs.\ Model~2} & \textbf{vs.\ Model~2$^*$} \\
\midrule
HQC-1 & $16 / 46$ & $2^{-127.9}$ & $2^{-130.7}$ & $2^{-122.5}$ & $\symbf{2}^{-\symbf{120.4}}$ & $\symbf{7.5}$  & $\symbf{10.3}$ \\
HQC-3 & $17 / 56$ & $2^{-196.4}$ & $2^{-198.1}$ & $2^{-174.6}$ & $\symbf{2}^{-\symbf{172.5}}$ & $\symbf{23.9}$ & $\symbf{25.6}$ \\
HQC-5 & $30 / 90$ & $2^{-257.0}$ & $2^{-261.7}$ & $2^{-228.4}$ & $\symbf{2}^{-\symbf{225.5}}$ & $\symbf{31.5}$ & $\symbf{36.2}$ \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\paragraph{Implication for the decryption failure rate.}
Table~\ref{tab:hqc-fourier-comparison} shows that replacing the specification's conservative inner-block union bound with the simulated error rates $q_{\mathrm{blk}}(K)$ lowers Model~2 to Model~2$^*$ by $2.8$, $1.7$, and $4.7$~bits across HQC-1, HQC-3, and HQC-5. Against both baselines, the heuristic gap widens sharply with the security level: from $7.5$ bits on HQC-1 to $23.9$ bits on HQC-3 and $31.5$ bits on HQC-5 relative to the specification's Model~2 bounds, and from $10.3$ to $25.6$ and $36.2$ bits relative to Model~2$^*$. At higher security levels, forcing $t+1$ blocks to fail under the nearly uniform block loads of Model~2 is much less probable, whereas a single low-frequency wave still increases the load on roughly half of all blocks at once.

\filbreak
As the peak amplitude $\eta^*$ grows from $275$ (HQC-1) to $623$ (HQC-3) and $1\,038$ (HQC-5), the finite-weight cyclic tail at a single frequency falls further below the Gaussian surrogate $P_{\mathrm{G}}(\eta)$. The non-asymptotic bounds proved in Appendix~\ref{app:fourier-bounds} (Tables~\ref{tab:certified-fourier-bounds}, \ref{tab:certified-fourier-bounds-hqc3} and~\ref{tab:certified-fourier-bounds-hqc5}) show that $P_{\mathrm{G}}(\eta^*)$ overestimates $\Pr[|\widehat{N}(f)|\ge A]$ (where $A=\sqrt{2v_\omega v_{\omega_r}\eta^*}$) by $2.48$ to $4.36$ bits for HQC-1 at $\eta^*=275$, by $4.01$ to $6.45$ bits for HQC-3 at $\eta^*=623$, and by $5.23$ to $8.05$ bits for HQC-5 at $\eta^*=1\,038$. Replacing $P_{\mathrm{G}}(\eta)$ by the true cyclic tail near these dominant amplitudes therefore shifts the amplitude integral by only a few bits, far less than the heuristic gaps in Table~\ref{tab:hqc-fourier-comparison} ($7.5$, $23.9$, and $31.5$ bits against Model~2; $10.3$, $25.6$, and $36.2$ bits against Model~2$^*$).

Thus Appendix~\ref{app:fourier-bounds} certifies that the gap in the single-frequency Fourier tail is genuine across all three parameter sets, while the multi-block probabilities in Table~\ref{tab:hqc-fourier-comparison} remain heuristic, without error bounds for overlaps across frequencies, residual loads $R_i$, or dependence between block errors. Taken together, these results suggest that Model~2 may increasingly underestimate the DFR at higher security levels; determining the exact size of any gap in the DFR requires removing the unproved assumptions of Heuristic~\ref{heur:wave-dfr} and accounting for outer recovery beyond radius~$t$ (Remark~\ref{rem:rs-parity}).

\begin{remark}[Parity-only errors under low-frequency waves]
\label{rem:wave-parity}
Under uniform block errors, the case in Remark~\ref{rem:rs-parity} where every wrong block lies in a parity position is negligible: if $t+1$ wrong blocks are chosen uniformly among $n_1$ positions, the probability that all of them fall in the $n_1-k$ parity blocks is $\binom{n_1-k}{t+1}/\binom{n_1}{t+1}$, which equals $2^{-12.7}$ for HQC-1 ($30$ parity blocks out of $46$), $2^{-17.4}$ for HQC-3 ($32$ out of $56$), and $2^{-24.5}$ for HQC-5 ($58$ out of $90$). Under an $f=1$ wave, however, the situation changes. Because HQC places its $n_1-k$ parity blocks consecutively on one arc covering more than half of the ring ($65\%$, $57\%$, and $64\%$), for a uniformly random wave phase $\psi\in[0,2\pi)$ the crest of the cosine wave often lies inside the parity arc. The $k$ message blocks then lie in the trough, where block error rates are small.

We can evaluate this probability inside Heuristic~\ref{heur:wave-dfr} by averaging over $\psi\in[0,2\pi)$. At $f=1$, conditional on at least $t+1$ wrong blocks, the probability that no message block is wrong is $27.3\%$ for HQC-1, $23.3\%$ for HQC-3, and $25.6\%$ for HQC-5. For $f\ge 2$, the wave has $f$ equally spaced crests around the ring, so at least one crest overlaps the message arc; the probability that no message block is wrong then drops to at most $0.44\%$ for $f=2$ and below $0.01\%$ for $f\ge 3$. Across the phase-averaged sum over $f=1,\ldots,20$, the share of events with no wrong message block is $6.4\%$ for HQC-1, $5.3\%$ for HQC-3, and $4.0\%$ for HQC-5. Even if the outer decoder recovered the message whenever every wrong block is a parity block, this effect would reduce the $f=1$ integral by at most $0.46$~bits and the $f=1,\ldots,20$ sum by at most $0.10$~bits---far less than the gaps in Table~\ref{tab:hqc-fourier-comparison}.
\end{remark}

\section{Weak keys}
\label{sec:weak-keys}

The estimates in Table~\ref{tab:hqc-fourier-comparison} average over both the secret key $(\vec{x}, \vec{y})$ and the ciphertext randomness $(\vec{r}_1, \vec{r}_2, \vec{e})$. Because a deployed public key is reused across many encryptions, we ask whether the excess block-error probability above Model~2 is spread evenly across keys or carried by rare weak keys. In Section~\ref{sec:per-key-concentration}, we condition the single-frequency integral on the secret key and show that the excess concentrates sharply on keys whose low-frequency Fourier coefficients are unusually large. Section~\ref{sec:passband-weak-keys} evaluates the resulting weak-key trade-off across the low frequencies $f = 1, \dots, 20$, and Section~\ref{sec:weak-key-implications} examines security implications.

\subsection{Per-key failure rates and concentration}
\label{sec:per-key-concentration}

Recall from Section~\ref{sec:fourier-tails} that at any nonzero frequency $f \in \ZZ_n \setminus \{0\}$, the Fourier coefficient of the integer noise $\vec{N} = \vec{x}\cdot\vec{r}_2 + \vec{y}\cdot\vec{r}_1$ is the inner product $\widehat{N}(f) = \langle \vec{a}_f, \vec{b}_f \rangle$, where $\vec{a}_f = (\widehat{x}(f), \widehat{y}(f))^\top$ depends only on the secret key and $\vec{b}_f = (\overline{\widehat{r}_2(f)}, \overline{\widehat{r}_1(f)})^\top$ depends only on the ciphertext randomness. Define the \emph{normalized squared length} of the key vector at frequency~$f$ by
\begin{equation}\label{eq:key-energy}
  U_f(\vec{x}, \vec{y})
  := \frac{\|\vec{a}_f\|^2}{v_\omega}
   = \frac{|\widehat{x}(f)|^2 + |\widehat{y}(f)|^2}{v_\omega},
\end{equation}
where $v_\omega = \omega(n - \omega)/(n - 1)$ is the exact second moment of each key factor from Proposition~\ref{prop:second-moments}. Over uniform secret keys $(\vec{x}, \vec{y}) \in \mathcal{R}_\omega^2$, we have $\EE[U_f(\vec{x}, \vec{y})] = 2$.

What does a key with large $U_f(\vec{x}, \vec{y})$ look like as a pair of sparse binary vectors? By~\eqref{eq:dft-def}, the coefficient $\widehat{x}(1) = \sum_{c \in \supp(\vec{x})} \zeta^c$ sums $\omega$ unit vectors on the complex circle. When the $\omega$ ones of $\vec{x}$ spread fairly evenly around $\ZZ_n$, these unit vectors mostly cancel and $|\widehat{x}(1)|$ stays near its root-mean-square value $\sqrt{v_\omega}$. When the ones cluster on one arc of $\ZZ_n$, they add constructively and $|\widehat{x}(1)|$ becomes large (Figure~\ref{fig:weak-key-support}). At frequency $f > 1$, the points $\zeta^{fc}$ wrap $f$ times around the circle, so $|\widehat{x}(f)|$ is large when the ones of $\vec{x}$ cluster into $f$ equally spaced arcs.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\footnotesize, >=Stealth]
  \def\R{1.78} 
  \def\dx{5.4} 

  \begin{scope}[shift={(0,0)}]
    \draw[black!18, thin] (-\R-0.22, 0) -- (\R+0.22, 0);
    \draw[black!18, thin] (0, -\R-0.22) -- (0, \R+0.22);
    \draw[black!55, semithick] (0,0) circle (\R);
    \draw[black!45, densely dotted] (0,0) circle (0.122*\R);
    \foreach \ang in {
      0.1,0.4,2.1,5.5,15.4,17.0,19.8,20.4,20.9,21.6,22.9,23.4,28.1,29.4,
      44.4,50.2,50.4,56.4,58.7,63.0,74.8,79.7,92.1,95.1,112.5,120.5,125.5,
      130.2,132.2,132.5,135.5,136.3,143.8,149.9,155.8,157.3,170.8,190.7,
      195.5,196.2,200.6,201.9,213.8,220.3,222.6,223.7,223.9,246.1,247.8,
      262.1,262.5,270.6,284.1,284.2,289.1,294.4,296.8,297.0,312.2,321.5,
      327.8,328.4,333.7,335.4,337.1,339.5,345.8
    } {
      \draw[figPrimary, line width=0.55pt] (\ang:\R-0.06) -- (\ang:\R+0.07);
    }
    \fill[black!70] (0,0) circle (1.0pt);
    \draw[figSecondary, very thick, ->] (0,0) -- (0.120*\R, 0.023*\R);
    \node[font=\scriptsize, text=figSecondary, anchor=south west, inner sep=1.5pt]
      at (0.12*\R, 0.05*\R) {$\widehat{x}(1)/\omega$};
    \node[font=\scriptsize, text=black!65, anchor=north] at (0, -\R-0.16)
      {$38$ right, $29$ left ($|\widehat{x}(1)| \approx 8.2$)};
    \node[anchor=north west, font=\footnotesize] at (-\R-0.30, \R+0.26) {(a)};
    \node[font=\footnotesize, anchor=south] at (0, \R+0.14) {Typical $\vec{x}$ ($|\widehat{x}(1)|^2/v_\omega = 1.0$)};
  \end{scope}

  \begin{scope}[shift={(\dx,0)}]
    \fill[figTertiary!14] (0,0) -- (90:\R) arc (90:-90:\R) -- cycle;
    \draw[black!18, thin] (-\R-0.22, 0) -- (\R+0.22, 0);
    \draw[black!18, thin] (0, -\R-0.22) -- (0, \R+0.22);
    \draw[black!55, semithick] (0,0) circle (\R);
    \draw[black!45, densely dotted] (0,0) circle (0.122*\R);
    \foreach \ang in {
      6.3,7.1,9.7,10.1,11.7,13.9,15.1,15.6,20.8,23.9,26.1,26.3,30.0,31.2,
      33.6,35.1,37.7,38.2,38.7,41.9,48.2,58.4,60.3,73.1,73.6,82.7,83.1,85.5,
      89.2,90.7,118.9,128.2,137.8,171.4,173.2,177.2,214.8,224.7,225.6,230.1,
      242.4,255.5,258.0,270.7,271.9,282.9,292.1,293.8,296.8,307.1,307.5,
      310.5,311.3,313.6,317.0,318.4,325.7,325.8,327.1,328.0,338.3,345.5,
      346.7,347.8,350.4,354.2,357.2
    } {
      \draw[figPrimary, line width=0.55pt] (\ang:\R-0.06) -- (\ang:\R+0.07);
    }
    \fill[black!70] (0,0) circle (1.0pt);
    \draw[figSecondary, very thick, ->] (0,0) -- (0.422*\R, -0.003*\R);
    \node[font=\scriptsize, text=figSecondary, anchor=south]
      at (0.42*\R, 0.08) {$\widehat{x}(1)/\omega$};
    \node[font=\scriptsize, text=figTertiary, align=center]
      at (0.40*\R, -0.44*\R) {clustered\\[-1.5pt]arc};
    \node[font=\scriptsize, text=black!65, anchor=north] at (0, -\R-0.16)
      {$53$ right, $14$ left ($|\widehat{x}(1)| \approx 28.3$)};
    \node[anchor=north west, font=\footnotesize] at (-\R-0.30, \R+0.26) {(b)};
    \node[font=\footnotesize, anchor=south] at (0, \R+0.14) {Weak $\vec{x}$ ($|\widehat{x}(1)|^2/v_\omega = 12.0$)};
  \end{scope}
\end{tikzpicture}
\caption{What a weak secret polynomial looks like on $\ZZ_n$ for HQC-1 ($n = 17\,669$, $\omega = 67$). Each tick marks a position $c \in \supp(\vec{x})$ at angle $2\pi c / n$ on the unit circle, the dotted inner circle marks the root-mean-square average $\sqrt{v_\omega}/\omega \approx 0.12$, and the red arrow shows the mean unit vector $\widehat{x}(1)/\omega$. \textbf{(a)}~For a typical uniform draw, the $67$ ones spread evenly around the ring and nearly cancel. \textbf{(b)}~For a weak draw ($53$ ones on the shaded right half, $14$ on the left), the unit vectors reinforce and pull $|\widehat{x}(1)|$ out to $28.3$ (a pair $(\vec{x}, \vec{y})$ of two such draws gives $U_1 \approx 24$).}
\label{fig:weak-key-support}
\end{figure}
\FloatBarrier

Once the secret key $(\vec{x}, \vec{y})$ is fixed, the ciphertext coefficients $\widehat{r}_1(f)$ and $\widehat{r}_2(f)$ remain independent with mean zero and second moment $v_{\omega_r}$. Expanding $|\widehat{N}(f)|^2 = |\widehat{x}(f)\widehat{r}_2(f) + \widehat{y}(f)\widehat{r}_1(f)|^2$ and taking the expectation over $(\vec{r}_1, \vec{r}_2)$ cancels the cross term and yields the exact conditional second moment
\begin{equation}\label{eq:cond-key-var}
  \EE\bigl[|\widehat{N}(f)|^2 \;\big|\; \vec{x}, \vec{y}\bigr]
  = \bigl(|\widehat{x}(f)|^2 + |\widehat{y}(f)|^2\bigr)\,v_{\omega_r}
  = \frac{U_f(\vec{x}, \vec{y})}{2}\,\EE\bigl[|\widehat{N}(f)|^2\bigr].
\end{equation}
Thus a secret key with $U_f(\vec{x}, \vec{y}) = u$ multiplies the variance of the $f$-th Fourier coefficient $\widehat{N}(f)$ by $u/2$ on every encryption.

\paragraph{Conditioning the amplitude integral on the secret key.}
To turn~\eqref{eq:cond-key-var} into a per-key estimate of multiple block errors, we reuse the Gaussian surrogate of Proposition~\ref{prop:gauss-inner-tail} together with the single-harmonic block-error probability $Q_f(m \mid \eta)$ of Heuristic~\ref{heur:wave-dfr}. In Proposition~\ref{prop:gauss-inner-tail}, the normalized squared length $U = \|\vec{a}\|^2/v_\omega$ has density $u e^{-u}$ on $(0, \infty)$. Integrating by parts gives its tail probability:
\begin{equation}\label{eq:key-tail-1f}
  \Pr[U \ge u] = \int_u^\infty s\,e^{-s}\,ds = (1 + u)\,e^{-u} \qquad (u \ge 0).
\end{equation}
Conditioned on $U = u > 0$, equation~\eqref{eq:cond-key-tail} states that the normalized squared wave amplitude $\eta = |\langle \vec{a}, \vec{b} \rangle|^2/(2 v_\omega v_{\omega_r})$ has tail probability $\Pr[\eta \ge x \mid U = u] = \exp(-2x/u)$. Differentiating the cumulative distribution $1 - \exp(-2x/u)$ with respect to~$x$ gives the conditional density $\frac{2}{u}\,e^{-2\eta/u}$. Integrating $Q_f(m \mid \eta)$ against this conditional density defines the single-frequency block-error estimate for a key with $U_f = u$:
\begin{equation}\label{eq:per-key-Qbar}
  \overline{Q}_f(m \mid u)
  := \int_{\eta_0}^{\infty} \frac{2}{u}\,e^{-2\eta/u}\,Q_f(m \mid \eta)\,d\eta,
  \qquad \eta_0 = 40,
\end{equation}
where $\eta_0 = 40$ is the lower integration cutoff from Section~\ref{sec:model2-comparison}.

Recall from Section~\ref{sec:model2-comparison} that $-P'_{\mathrm{G}}(\eta)$ is the unconditional density of $\eta$ in the Gaussian model, since $P_{\mathrm{G}}(\eta) = \Pr[\eta_{\mathrm{G}} \ge \eta]$. Differentiating $P_{\mathrm{G}}(\eta) = \int_0^\infty u e^{-u - 2\eta/u}\,du$ from~\eqref{eq:gauss-bessel} with respect to $\eta$ gives
\[
  -P'_{\mathrm{G}}(\eta)
  = \int_0^\infty u e^{-u}\cdot\frac{2}{u}\,e^{-2\eta/u}\,du
  = \int_0^\infty 2 e^{-u - 2\eta/u}\,du.
\]
Substituting this into the single-frequency integral from Section~\ref{sec:model2-comparison} and swapping the order of integration (all factors are nonnegative) splits the average cleanly by key size~$u$:
\begin{align}
  \int_{\eta_0}^{\infty} \bigl(-P'_{\mathrm{G}}(\eta)\bigr)\,Q_f(m \mid \eta)\,d\eta
  &= \int_{\eta_0}^{\infty} \int_0^\infty 2 e^{-(u + 2\eta/u)}\,Q_f(m \mid \eta)\,du\,d\eta \nonumber \\
  &= \int_0^\infty u e^{-u}\,\overline{Q}_f(m \mid u)\,du. \label{eq:key-disagg}
\end{align}
Because the left-hand side of~\eqref{eq:key-disagg} at $f = 1$ is the single-frequency estimate in Table~\ref{tab:hqc-fourier-comparison}, those entries equal $\EE[\overline{Q}_1(m \mid U)]$, and the outer integrand $u e^{-u}\,\overline{Q}_1(m \mid u)$ measures how strongly keys with $U_1 = u$ contribute to the average.

\paragraph{Concentration on weak keys.}
The middle line of~\eqref{eq:key-disagg} shows directly which keys dominate the average. In the double integrand $2 e^{-(u + 2\eta/u)}\,Q_1(m \mid \eta)$, the $\eta$-integral concentrates around the dominant wave amplitude $\eta^*$ of Table~\ref{tab:dominant-wave}. For $\eta$ near $\eta^*$, the exponent $u + 2\eta^*/u$ reaches its minimum at $u = \sqrt{2\eta^*}$, splitting the exponent equally between the key ($u$) and the ciphertext ($2\eta^*/u$). Consequently, the key-contribution curve $u e^{-u}\,\overline{Q}_1(m \mid u)$ in~\eqref{eq:key-disagg} peaks sharply near $u^* \approx \sqrt{2\eta^*}$ (Figure~\ref{fig:key-concentration}):
\begin{itemize}
  \item For HQC-1 ($\eta^* = 275$, $\sqrt{2\eta^*} \approx 23.5$), the integrand peaks at $u^* \approx 24.0$, where $\overline{Q}_1(16 \mid u^*) \approx 2^{-96.1}$ ($31.8$~bits above the specification's Model~2 bound $2^{-127.9}$ and $34.6$~bits above Model~2$^*$, $2^{-130.7}$). Keys with $U_1 \ge 20$ carry $83.5\%$ of the $f = 1$ integral~\eqref{eq:key-disagg}, and keys with $U_1 \ge 15$ carry $98.5\%$.
  \item For HQC-3 ($\eta^* = 623$, $\sqrt{2\eta^*} \approx 35.3$), the integrand peaks at $u^* \approx 35.2$, where $\overline{Q}_1(17 \mid u^*) \approx 2^{-132.9}$ ($63.5$~bits above the specification's Model~2 bound $2^{-196.4}$ and $65.3$~bits above Model~2$^*$, $2^{-198.1}$). Keys with $U_1 \ge 30$ carry $84.5\%$ of the $f = 1$ integral~\eqref{eq:key-disagg}, and keys with $U_1 \ge 25$ carry $97.7\%$.
  \item For HQC-5 ($\eta^* = 1\,038$, $\sqrt{2\eta^*} \approx 45.6$), the integrand peaks at $u^* \approx 46.1$, where $\overline{Q}_1(30 \mid u^*) \approx 2^{-171.5}$ ($85.5$~bits above the specification's Model~2 bound $2^{-257.0}$ and $90.3$~bits above Model~2$^*$, $2^{-261.7}$). Keys with $U_1 \ge 40$ carry $85.2\%$ of the $f = 1$ integral~\eqref{eq:key-disagg}, and keys with $U_1 \ge 35$ carry $97.1\%$.
\end{itemize}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\footnotesize]
\begin{axis}[
  scale only axis, width=78mm, height=43mm,
  xmin=4, xmax=64, ymin=0, ymax=1.18,
  xtick={10,20,30,40,50,60}, ytick={0,0.5,1},
  tick label style={font=\scriptsize},
  axis on top,
  xlabel={normalized squared length $u$},
  ylabel={normalized $u e^{-u}\,\overline{Q}_1(t+1 \mid u)$},
  ylabel style={yshift=-2pt}
]
  \addplot[figPrimary, thick] coordinates {
    (4,0.0000) (6,0.0000) (8,0.0002) (10,0.0023) (12,0.0156) (14,0.0669)
    (16,0.1960) (18,0.4201) (20,0.6934) (22,0.9162) (24,1.0000) (26,0.9253)
    (28,0.7417) (30,0.5244) (32,0.3320) (34,0.1905) (36,0.1001) (38,0.0486)
    (40,0.0220) (42,0.0093) (44,0.0037) (46,0.0014) (48,0.0005) (50,0.0002)
  };
  \addplot[figTertiary, thick] coordinates {
    (14,0.0000) (16,0.0004) (18,0.0026) (20,0.0117) (22,0.0406) (24,0.1099)
    (26,0.2393) (28,0.4311) (30,0.6558) (32,0.8581) (34,0.9801) (36,0.9901)
    (38,0.8945) (40,0.7301) (42,0.5434) (44,0.3716) (46,0.2352) (48,0.1386)
    (50,0.0765) (52,0.0397) (54,0.0195) (56,0.0091) (58,0.0040) (60,0.0017)
    (62,0.0007) (64,0.0003)
  };
  \addplot[figSecondary, thick] coordinates {
    (22,0.0001) (24,0.0004) (26,0.0021) (28,0.0080) (30,0.0248) (32,0.0641)
    (34,0.1404) (36,0.2645) (38,0.4347) (40,0.6307) (42,0.8158) (44,0.9487)
    (46,0.9998) (48,0.9619) (50,0.8504) (52,0.6954) (54,0.5287) (56,0.3756)
    (58,0.2505) (60,0.1575) (62,0.0936) (64,0.0528)
  };
  \node[font=\scriptsize, text=figPrimary, anchor=south, inner sep=1.5pt] at (24.0,1.02) {HQC-1};
  \node[font=\scriptsize, text=figTertiary, anchor=south, inner sep=1.5pt] at (35.2,1.02) {HQC-3};
  \node[font=\scriptsize, text=figSecondary, anchor=south, inner sep=1.5pt] at (46.1,1.02) {HQC-5};
\end{axis}
\end{tikzpicture}
\caption{Contribution of each key size~$u$ to the single-frequency average~\eqref{eq:key-disagg} at $f = 1$ and $m = t + 1$. Each curve shows $u e^{-u}\,\overline{Q}_1(t+1 \mid u)$ normalized to unit peak; the maxima lie at $u^* \approx 24.0$ (HQC-1), $35.2$ (HQC-3), and $46.1$ (HQC-5).}
\label{fig:key-concentration}
\end{figure}
\FloatBarrier

Across all three parameter sets, the excess block-error probability in Table~\ref{tab:hqc-fourier-comparison} is therefore not spread across typical keys; it is carried almost entirely by rare keys whose low-frequency squared length $U_1$ lies far above the mean of~$2$.

\subsection{Weak keys across low frequencies}
\label{sec:passband-weak-keys}

A secret key does not need a large coefficient at $f = 1$ specifically; a large value of $U_f(\vec{x}, \vec{y})$ at \emph{any} of the low frequencies $f \in \intrange{1}{20}$ summed in Table~\ref{tab:hqc-fourier-comparison} produces a strong wave across blocks. By Proposition~\ref{prop:block-loads}, averaging a frequency-$f$ cosine over each block multiplies its amplitude by $\gamma_f = |\sin(\pi f n_2/n)/(n_2\sin(\pi f/n))|$ from~\eqref{eq:gamma-def}, so the complex block coefficient $\frac{2n_2}{n}\gamma_f \widehat{N}(f)$ has magnitude equal to the block-wave amplitude $\frac{2n_2}{n}\gamma_f |\widehat{N}(f)|$. By~\eqref{eq:cond-key-var}, its conditional second moment given $(\vec{x}, \vec{y})$ is proportional to $\gamma_f^2 U_f(\vec{x}, \vec{y})$. Because a centered complex Gaussian is determined completely by its second moment, matching $\gamma_f^2 U_f(\vec{x}, \vec{y}) = \gamma_1^2 u$ gives the same conditional distribution for the block-wave amplitude at frequency~$f$ as a key with $U_1 = u$ at frequency~$1$.

We therefore summarize a key's low-frequency bias by its \emph{effective low-frequency score}
\begin{equation}\label{eq:u-eff}
  U_{\mathrm{eff}}(\vec{x}, \vec{y})
  := \max_{1 \le f \le 20} \left(\frac{\gamma_f}{\gamma_1}\right)^{\!2} U_f(\vec{x}, \vec{y}).
\end{equation}
The event $U_{\mathrm{eff}}(\vec{x}, \vec{y}) \ge u$ holds if and only if $U_f(\vec{x}, \vec{y}) \ge u_f := (\gamma_1/\gamma_f)^2 u$ for at least one $f \in \intrange{1}{20}$. Because distinct Fourier evaluations $c \mapsto \zeta^{fc}$ ($f = 1, \dots, 20$) are orthogonal on $\ZZ_n$, we model $U_1, \dots, U_{20}$ as independent variables with the Gaussian tail probability~\eqref{eq:key-tail-1f}. Taking the complement of the event that all twenty stay below $u_f$ yields the estimated fraction of weak keys across $f \in \intrange{1}{20}$:
\begin{equation}\label{eq:pkey-passband}
  P_{\mathrm{key}}(u)
  := 1 - \prod_{f = 1}^{20} \Bigl(1 - (1 + u_f)\,e^{-u_f}\Bigr),
  \qquad u_f := \left(\frac{\gamma_1}{\gamma_f}\right)^{\!2} u.
\end{equation}

By the variance matching above, a key reaching $U_{\mathrm{eff}}(\vec{x}, \vec{y}) = u$ at its strongest low frequency behaves like an $f = 1$ key with $U_1 = u$, up to how the discrete block positions sample the cosine wave (examined next). In Table~\ref{tab:weak-keys} and Figure~\ref{fig:weak-key-tradeoff}, we therefore pair $P_{\mathrm{key}}(u)$ with the conditional single-frequency rate $\overline{Q}_1(m \mid u)$ at $m = t + 1$. Even at modest key fractions ($2^{-8}$ to $2^{-22}$), $\overline{Q}_1(m \mid u)$ rises $4$ to $36$~bits above the specification's Model~2 bound ($7$ to $38$~bits above Model~2$^*$), and the gap widens sharply with the security level.

\begin{table}[!htbp]
\centering
\small
\setlength{\tabcolsep}{4pt}
\caption{Heuristic weak-key trade-off across HQC-1, HQC-3, and HQC-5 at $m = t + 1$. Here $(1 + u)e^{-u}$ is the single-frequency tail probability~\eqref{eq:key-tail-1f}, $P_{\mathrm{key}}(u)$ is the key fraction~\eqref{eq:pkey-passband} over $f \in \intrange{1}{20}$, and $\overline{Q}_1(m \mid u)$ is the conditional estimate~\eqref{eq:per-key-Qbar}. The last two columns give $\log_2\bigl(\overline{Q}_1(m \mid u) / \text{Model~2}\bigr)$ and $\log_2\bigl(\overline{Q}_1(m \mid u) / \text{Model~2}^*\bigr)$, computed before rounding against the specification's Model~2 bounds ($2^{-127.9}$, $2^{-196.4}$, $2^{-257.0}$) and the calibrated Model~2$^*$ baselines ($2^{-130.7}$, $2^{-198.1}$, $2^{-261.7}$) of Table~\ref{tab:hqc-fourier-comparison}.}
\label{tab:weak-keys}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
& & & & & \multicolumn{2}{c}{Gap (bits)} \\
\cmidrule(l){6-7}
Parameter set & $u$ & $(1+u)e^{-u}$ & $P_{\mathrm{key}}(u)$ & $\overline{Q}_1(m \mid u)$ & vs.\ Model~2 & vs.\ Model~2$^*$ \\
\midrule
HQC-1 ($m = 16$) & $10$ & $2^{-11.0}$ & $2^{-8.2}$  & $2^{-123.8}$ & $+4.1$  & $+6.9$  \\
                 & $15$ & $2^{-17.6}$ & $2^{-15.2}$ & $2^{-111.5}$ & $+16.4$ & $+19.2$ \\
                 & $20$ & $2^{-24.5}$ & $2^{-22.2}$ & $2^{-102.1}$ & $+25.8$ & $+28.6$ \\
                 & $25$ & $2^{-31.4}$ & $2^{-29.3}$ & $2^{-94.8}$  & $+33.1$ & $+36.0$ \\
                 & $30$ & $2^{-38.3}$ & $2^{-36.4}$ & $2^{-88.7}$  & $+39.2$ & $+42.0$ \\
\midrule
HQC-3 ($m = 17$) & $10$ & $2^{-11.0}$ & $2^{-7.9}$  & $2^{-190.4}$ & $+6.0$  & $+7.7$  \\
                 & $20$ & $2^{-24.5}$ & $2^{-21.9}$ & $2^{-160.3}$ & $+36.1$ & $+37.8$ \\
                 & $30$ & $2^{-38.3}$ & $2^{-36.1}$ & $2^{-140.7}$ & $+55.7$ & $+57.4$ \\
                 & $40$ & $2^{-52.4}$ & $2^{-50.4}$ & $2^{-126.5}$ & $+69.9$ & $+71.6$ \\
\midrule
HQC-5 ($m = 30$) & $15$ & $2^{-17.6}$ & $2^{-14.2}$ & $2^{-241.5}$ & $+15.5$ & $+20.3$ \\
                 & $20$ & $2^{-24.5}$ & $2^{-21.2}$ & $2^{-224.8}$ & $+32.2$ & $+36.9$ \\
                 & $30$ & $2^{-38.3}$ & $2^{-35.4}$ & $2^{-199.4}$ & $+57.6$ & $+62.3$ \\
                 & $45$ & $2^{-59.4}$ & $2^{-56.8}$ & $2^{-173.1}$ & $+83.9$ & $+88.7$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\footnotesize]
\begin{axis}[
  scale only axis, width=78mm, height=46mm,
  xmin=-66, xmax=-4, ymin=-272, ymax=-58,
  x dir=reverse,
  xtick={-10,-20,-30,-40,-50,-60},
  ytick={-80,-120,-160,-200,-240},
  tick label style={font=\scriptsize},
  axis on top,
  xlabel={$\log_2 P_{\mathrm{key}}(u)$},
  ylabel={$\log_2 \overline{Q}_1(t+1 \mid u)$},
  ylabel style={yshift=-2pt}
]
  \addplot[figPrimary, dashed, thin, domain=-66:-4] {-130.71};
  \addplot[figTertiary, dashed, thin, domain=-66:-4] {-198.15};
  \addplot[figSecondary, dashed, thin, domain=-66:-4] {-261.74};
  \addplot[figPrimary, thick] coordinates {
    (-5.47,-130.00) (-6.84,-126.80) (-8.22,-123.82) (-11.00,-118.42)
    (-13.80,-113.66) (-16.60,-109.41) (-19.42,-105.60) (-22.24,-102.14)
    (-25.06,-98.99) (-27.89,-96.11) (-30.73,-93.45) (-33.57,-90.99)
    (-36.41,-88.70) (-40.68,-85.56) (-44.95,-82.70) (-50.65,-79.27)
    (-56.36,-76.20) (-62.07,-73.44)
  };
  \addplot[figTertiary, thick] coordinates {
    (-5.18,-198.43) (-6.55,-194.33) (-7.93,-190.45) (-10.71,-183.19)
    (-13.50,-176.61) (-16.30,-170.68) (-19.12,-165.28) (-21.94,-160.35)
    (-24.77,-155.81) (-29.01,-149.63) (-33.27,-144.09) (-37.53,-139.09)
    (-43.23,-133.10) (-47.50,-129.05) (-53.21,-124.15) (-58.92,-119.72)
    (-64.63,-115.69)
  };
  \addplot[figSecondary, thick] coordinates {
    (-7.30,-261.87) (-10.05,-253.23) (-12.82,-245.23) (-15.61,-237.88)
    (-18.42,-231.10) (-21.23,-224.83) (-25.47,-216.27) (-29.72,-208.57)
    (-33.97,-201.61) (-38.24,-195.27) (-43.93,-187.62) (-49.63,-180.75)
    (-55.34,-174.53) (-61.06,-168.86) (-66.77,-163.68)
  };
  \node[font=\scriptsize, text=figPrimary, anchor=south east, inner sep=1.5pt] at (-46,-80) {HQC-1};
  \node[font=\scriptsize, text=figTertiary, anchor=south east, inner sep=1.5pt] at (-46,-131) {HQC-3};
  \node[font=\scriptsize, text=figSecondary, anchor=south east, inner sep=1.5pt] at (-46,-185) {HQC-5};
\end{axis}
\end{tikzpicture}
\caption{Conditional single-frequency block-error rate $\overline{Q}_1(t+1 \mid u)$ plotted against the weak-key fraction $P_{\mathrm{key}}(u)$ over $f \in \intrange{1}{20}$ (solid), compared with the calibrated Model~2$^*$ baselines from Table~\ref{tab:hqc-fourier-comparison} (dashed). Rarer keys lie to the right.}
\label{fig:weak-key-tradeoff}
\end{figure}
\FloatBarrier

\paragraph{How discrete block positions sample different frequencies.}
Pairing $U_{\mathrm{eff}}(\vec{x}, \vec{y})$ with $\overline{Q}_1(m \mid u)$ assumes that two frequencies with the same block-wave amplitude---meaning $\gamma_f \sqrt{\eta_f} = \gamma_1 \sqrt{\eta}$, or $\eta_f = (\gamma_1/\gamma_f)^2 \eta$---produce the same probability of at least $m$ wrong blocks: $Q_f\bigl(m \mid (\gamma_1/\gamma_f)^2 \eta\bigr) \approx Q_1(m \mid \eta)$. Evaluating this directly across all $f \in \intrange{1}{20}$ at $\eta = \eta^*$ shows that it holds closely unless $f$ divides the number of blocks~$n_1$:
\begin{itemize}
  \item On HQC-1 ($n_1 = 46 = 2 \cdot 23$), no $f \in \intrange{3}{20}$ divides $n_1$; every $f \in \intrange{1}{20}$ agrees with $Q_1(16 \mid \eta^*)$ within $0.18$~bits at $\psi = 0$ and within $0.01$~bits after averaging over the wave shift~$\psi$.
  \item On HQC-3 ($n_1 = 56$), non-divisor frequencies agree within $0.36$~bits at $\psi = 0$ (and $0.14$~bits after averaging over~$\psi$). At divisors of $56$, discrete sampling produces moderate shifts: $f = 7$ and $f = 8$ shift by $-1.86$ and $-1.22$~bits at $\psi = 0$ ($+0.31$ and $-0.14$~bits averaged over~$\psi$), while $f = 14$ shifts by $-1.11$~bits when averaged over~$\psi$.
  \item On HQC-5 ($n_1 = 90$), every frequency except $f = 18$ agrees within $0.27$~bits when averaged over~$\psi$ (and within $0.70$~bits at $\psi = 0$). At $f = 18$, however, the wave repeats every $90/18 = 5$ blocks. Since $n_2/n \approx 1/90$, the cosine $\cos\bigl(\frac{2\pi f}{n}(i n_2 + \frac{n_2 - 1}{2}) - \psi\bigr)$ in~\eqref{eq:load-single-harmonic} at $f = 18$ and $\psi = 0$ is approximately $\cos\bigl(\frac{2\pi}{5}(i + \tfrac{1}{2})\bigr)$, which cycles through only five angles: $\pi/5, 3\pi/5, \pi, 7\pi/5, 9\pi/5$. Both $\pi/5$ and $9\pi/5$ give $\cos(\pi/5) \approx +0.81$, placing $2 \cdot 18 = 36$ blocks near $+0.81$ at once, well past the outer threshold $m = 30$ (whereas for $f = 1$, the $30$-th highest block drops to $+0.53$; Figure~\ref{fig:hqc5-f18-resonance}). This raises $Q_{18}$ above $Q_1$ by $+8.73$~bits at $\psi = 0$ and $+6.47$~bits when averaged over~$\psi$, making a weak key at $f = 18$ on HQC-5 even more sensitive than $\overline{Q}_1(30 \mid u)$ indicates.
\end{itemize}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\footnotesize]
\begin{axis}[
  scale only axis, width=90mm, height=43mm,
  xmin=1, xmax=45, ymin=-0.38, ymax=1.08,
  xtick={1,10,18,30,36,45}, ytick={-0.3,0,0.5,0.81,1},
  yticklabels={$-0.3$,$0$,$0.50$,$0.81$,$1$},
  tick label style={font=\scriptsize},
  axis on top,
  xlabel={block rank (top $45$ of $90$ blocks, sorted by cosine value)},
  ylabel={cosine factor at block $B_i$},
  ylabel style={yshift=-2pt},
  legend style={
    font=\scriptsize, at={(0.03, 0.06)}, anchor=south west,
    draw=black!25, fill=white, inner sep=2.5pt
  }
]
  \addplot[black!25, thin, domain=1:45, forget plot] {0};
  \addplot[fill=figTertiary!18, draw=none, forget plot] coordinates {
    (19,0.7883) (20,0.7858) (21,0.7435) (22,0.7407) (23,0.6951) (24,0.6921)
    (25,0.6433) (26,0.6401) (27,0.5883) (28,0.5850) (29,0.5305) (30,0.5270)
    (30,0.7793) (29,0.7818) (28,0.7843) (27,0.7868) (26,0.7893) (25,0.7917)
    (24,0.7942) (23,0.7967) (22,0.7991) (21,0.8015) (20,0.8039) (19,0.8063)
  } \closedcycle;
  \draw[black!55, dashed, semithick] (axis cs:30, -0.38) -- (axis cs:30, 1.08);
  \addplot[figPrimary, thick] coordinates {
    (1,0.9994) (2,0.9992) (3,0.9945) (4,0.9941) (5,0.9848) (6,0.9841)
    (7,0.9703) (8,0.9693) (9,0.9511) (10,0.9498) (11,0.9273) (12,0.9257)
    (13,0.8989) (14,0.8971) (15,0.8662) (16,0.8641) (17,0.8293) (18,0.8270)
    (19,0.7883) (20,0.7858) (21,0.7435) (22,0.7407) (23,0.6951) (24,0.6921)
    (25,0.6433) (26,0.6401) (27,0.5883) (28,0.5850) (29,0.5305) (30,0.5270)
    (31,0.4701) (32,0.4665) (33,0.4075) (34,0.4037) (35,0.3428) (36,0.3389)
    (37,0.2765) (38,0.2725) (39,0.2088) (40,0.2048) (41,0.1401) (42,0.1360)
    (43,0.0708) (44,0.0666) (45,0.0011)
  };
  \addlegendentry{$f = 1$}
  \addplot[figSecondary, thick] coordinates {
    (1,0.8481) (2,0.8460) (3,0.8438) (4,0.8416) (5,0.8395) (6,0.8373)
    (7,0.8351) (8,0.8328) (9,0.8306) (10,0.8283) (11,0.8261) (12,0.8238)
    (13,0.8215) (14,0.8192) (15,0.8169) (16,0.8145) (17,0.8122) (18,0.8098)
    (19,0.8063) (20,0.8039) (21,0.8015) (22,0.7991) (23,0.7967) (24,0.7942)
    (25,0.7917) (26,0.7893) (27,0.7868) (28,0.7843) (29,0.7818) (30,0.7793)
    (31,0.7767) (32,0.7742) (33,0.7716) (34,0.7691) (35,0.7665) (36,0.7639)
    (37,-0.2410) (38,-0.2449) (39,-0.2488) (40,-0.2527) (41,-0.2566) (42,-0.2605)
    (43,-0.2644) (44,-0.2683) (45,-0.2722)
  };
  \addlegendentry{$f = 18$ ($90/18 = 5$)}
  \node[font=\scriptsize, text=black!70, anchor=north east, inner sep=2pt] at (axis cs:29.5, -0.04) {$m = 30$};
  \node[font=\scriptsize, text=figSecondary, anchor=south west, inner sep=1.5pt] at (axis cs:30.8, 0.81) {$36$ blocks near $+0.81$};
  \fill[figPrimary] (axis cs:30, 0.5270) circle[radius=1.3pt];
  \fill[figSecondary] (axis cs:30, 0.7793) circle[radius=1.3pt];
\end{axis}
\end{tikzpicture}
\caption{Why $f = 18$ is stronger than $f = 1$ at equal block-wave amplitude on HQC-5 ($n = 57\,637$, $n_1 = 90$, $m = 30$, $\psi = 0$). Each curve plots the $45$ largest block cosine factors $\cos\bigl(\frac{2\pi f}{n}(i n_2 + \frac{n_2 - 1}{2})\bigr)$ sorted in decreasing order. For $f = 1$, the $30$-th highest block falls to $+0.53$; for $f = 18$, $36$ blocks sit on a plateau near $\cos(\pi/5) \approx +0.81$ (slight tilt comes from the $37$ truncated bits $n - n_1 n_2$).}
\label{fig:hqc5-f18-resonance}
\end{figure}
\FloatBarrier

\begin{remark}[Scope of the weak-key estimates]
\label{rem:weak-key-scope}
Two model approximations govern Table~\ref{tab:weak-keys} and Figure~\ref{fig:weak-key-tradeoff}.
\begin{enumerate}
  \item \emph{Finite Hamming weights and frequency independence.} Across the rows of Table~\ref{tab:weak-keys} ($u \le 30$ for HQC-1, $u \le 40$ for HQC-3, and $u \le 45$ for HQC-5), an equal split $|\widehat{x}(f)| = |\widehat{y}(f)|$ gives $|\widehat{x}(f)| = \sqrt{u v_\omega / 2} \le 0.47\,\omega$. For the ciphertext at wave amplitude $\eta$, Cauchy--Schwarz gives $\eta = |\langle \vec{a}_f, \vec{b}_f \rangle|^2 / (2 v_\omega v_{\omega_r}) \le u \|\vec{b}_f\|^2 / (2 v_{\omega_r})$, hence $\|\vec{b}_f\| \ge \sqrt{2 v_{\omega_r}\eta / u}$, so an equal split $|\widehat{r}_1(f)| = |\widehat{r}_2(f)|$ gives $|\widehat{r}_1(f)| = \sqrt{v_{\omega_r}\eta / u}$; at the peak $\eta$ of the integrand $\frac{2}{u}e^{-2\eta/u}Q_1(m \mid \eta)$ in~\eqref{eq:per-key-Qbar}, this stays at most $0.39\,\omega_r$ across all tabulated rows. In contrast, near the hard ceiling $U_f \le 2\omega^2/v_\omega \approx 2\omega$, the Gaussian key tail breaks down.

  As certified in Appendix~\ref{app:fourier-bounds} (Tables~\ref{tab:certified-fourier-bounds}--\ref{tab:certified-fourier-bounds-hqc5}), finite weights make the joint tail over $(\vec{x}, \vec{y}, \vec{r}_1, \vec{r}_2)$ lighter than $P_{\mathrm{G}}(\eta^*)$ by $2.5$ to $4.4$~bits on HQC-1 ($\eta^* = 275$), $4.0$ to $6.5$~bits on HQC-3 ($\eta^* = 623$), and $5.2$ to $8.1$~bits on HQC-5 ($\eta^* = 1\,038$); these offsets are far smaller than the $16$--$84$-bit gaps above Model~2 ($19$--$89$~bits above Model~2$^*$) for $u \ge 15$. Separately, to test both Gaussianity and the independence assumption across $f \in \intrange{1}{20}$ in~\eqref{eq:pkey-passband}, a direct Monte Carlo check of $10^4$ uniform keys per parameter set gave empirical frequencies of $\{U_{\mathrm{eff}} \ge u\}$ at $u \in \{8, 10\}$ within $0.1$ to $0.6$~bits of $P_{\mathrm{key}}(u)$.
  \item \emph{Residual loads and outer decoding.} As in Sections~\ref{sec:model2-comparison}--\ref{sec:higher-levels}, Heuristic~\ref{heur:wave-dfr} sets the residual loads $R_i = 0$ (which makes $\overline{Q}_1(m \mid u)$ fall below Model~2$^*$ as $u \to 0$) and counts inner block errors rather than outer Reed--Solomon failures (Remark~\ref{rem:rs-parity}); we do not bound either effect here.
\end{enumerate}
\end{remark}

\subsection{Security implications}
\label{sec:weak-key-implications}

\paragraph{Public-key visibility and honest decryption.}
Because the public key is $\vec{s} = \vec{x} + \vec{h}\cdot\vec{y}$ in $\mathcal{R}$ with a dense uniform polynomial~$\vec{h}$, it does not directly reveal $U_f(\vec{x}, \vec{y})$ or identify which frequency~$f$ is large. Moreover, even for a rare weak key, honest encryptions remain unlikely to fail (for example, $\overline{Q}_1(16 \mid 30) \approx 2^{-88.7}$ at key fraction $2^{-36.4}$ on HQC-1), because a random ciphertext must still have a large Fourier vector $\vec{b}_f$ at that frequency and align with the key vector $\vec{a}_f$ to produce a large wave amplitude.

\paragraph{Conditional offline ciphertext filtering.}
In $\text{HQC-KEM}$ under the Fujisaki--Okamoto transformation~\cite{HHK17}, encapsulation derives $(\vec{r}_1, \vec{r}_2, \vec{e})$ deterministically from the message, salt, and public-key hash~\cite{HQC26}. An adversary targeting a fixed public key can therefore search offline for candidate ciphertexts with large \emph{normalized ciphertext squared length}
\begin{equation}\label{eq:ct-energy}
  V_f(\vec{r}_1, \vec{r}_2)
  := \frac{\|\vec{b}_f\|^2}{v_{\omega_r}}
   = \frac{|\widehat{r}_1(f)|^2 + |\widehat{r}_2(f)|^2}{v_{\omega_r}}
\end{equation}
at a chosen low frequency~$f$. To relate the wave amplitude to $U_f$ and $V_f$, we factor the normalized squared amplitude as
\begin{equation}\label{eq:eta-factor}
  \eta
  = \frac{|\langle \vec{a}_f, \vec{b}_f \rangle|^2}{2 v_\omega v_{\omega_r}}
  = \frac{1}{2}\,U_f\,V_f\,\Theta,
  \qquad
  \Theta := \frac{|\langle \vec{a}_f, \vec{b}_f \rangle|^2}{\|\vec{a}_f\|^2 \|\vec{b}_f\|^2} \in [0, 1],
\end{equation}
which separates the two lengths from their squared alignment~$\Theta$. The next proposition gives the exact joint law of $(U, V, \Theta)$ in the Gaussian surrogate of Heuristic~\ref{heur:gauss-surrogate}.

\begin{proposition}[Alignment of two complex Gaussian vectors]
\label{prop:gauss-alignment}
Let $\vec{a}, \vec{b} \in \CC^2$ have independent coordinates $a_1, a_2 \sim \mathcal{CN}(0, v_\omega)$ and $b_1, b_2 \sim \mathcal{CN}(0, v_{\omega_r})$. Put $U := \|\vec{a}\|^2/v_\omega$, $V := \|\vec{b}\|^2/v_{\omega_r}$, and $\Theta := |\langle \vec{a}, \vec{b} \rangle|^2 / (\|\vec{a}\|^2 \|\vec{b}\|^2)$ (for $\vec{a}, \vec{b} \neq \vec{0}$). Then $U$, $V$, and $\Theta$ are mutually independent: $U$ and $V$ each have density $t e^{-t}$ on $(0, \infty)$ (tail probability $(1 + t)e^{-t}$), and $\Theta$ is uniform on $[0, 1]$.
\end{proposition}

\begin{proof}
Fix any nonzero $\vec{a} = (a_1, a_2)^\top \in \CC^2$ and define the $2 \times 2$ matrix
\[
  \mat{W} := \frac{1}{\|\vec{a}\|}
  \begin{pmatrix}
    \overline{a_1} & \overline{a_2} \\
    -a_2 & a_1
  \end{pmatrix}.
\]
Direct multiplication checks $\mat{W}\mat{W}^\dagger = \mat{I}_2$, so $\mat{W}$ is unitary. Set $\vec{b}' = (b'_1, b'_2)^\top := \mat{W}\vec{b}$. Because $\mat{W}$ is unitary, it preserves both volume and squared length ($\|\vec{b}'\|^2 = \|\vec{b}\|^2$), leaving the Gaussian density of $\vec{b}$ unchanged; thus the rotated coordinates $b'_1, b'_2$ remain independent $\mathcal{CN}(0, v_{\omega_r})$ variables, independent of~$\vec{a}$.

By construction, $b'_1 = (\overline{a_1} b_1 + \overline{a_2} b_2)/\|\vec{a}\| = \overline{\langle \vec{a}, \vec{b} \rangle}/\|\vec{a}\|$, so $|\langle \vec{a}, \vec{b} \rangle| = \|\vec{a}\|\,|b'_1|$ and $\|\vec{b}\|^2 = |b'_1|^2 + |b'_2|^2$. Put $X_1 := |b'_1|^2 / v_{\omega_r}$ and $X_2 := |b'_2|^2 / v_{\omega_r}$. By~\eqref{eq:rayleigh-tail}, $X_1$ and $X_2$ are independent exponential variables of mean~$1$ (joint density $e^{-(x_1 + x_2)}$ on $(0, \infty)^2$), and
\[
  V = X_1 + X_2,
  \qquad
  \Theta = \frac{X_1}{X_1 + X_2}.
\]
Substituting $x_1 = v\theta$ and $x_2 = v(1 - \theta)$ has Jacobian $\bigl|\det\bigl(\begin{smallmatrix}\theta & v \\ 1 - \theta & -v\end{smallmatrix}\bigr)\bigr| = v$, which transforms the joint density of $(X_1, X_2)$ into
\[
  e^{-(x_1 + x_2)}\,dx_1\,dx_2
  = v e^{-v}\,dv\,d\theta
  \qquad \bigl(v > 0,\; \theta \in (0, 1)\bigr).
\]
Because this product does not depend on~$\vec{a}$ and factors cleanly into $(v e^{-v}\,dv)\cdot(1\,d\theta)$, the pair $(V, \Theta)$ is independent of~$\vec{a}$ (and hence of~$U$), $V$ has density $v e^{-v}$, and $\Theta$ is uniform on $[0, 1]$ and independent of~$V$. The density of $U$ was proved in Proposition~\ref{prop:gauss-inner-tail}.
\end{proof}

Offline filtering trades hash evaluations for fewer online decryption queries. On HQC-1, suppose that the target key has $U_1 = 20$ and that the adversary filters candidate ciphertexts offline to $V_1 \ge 36$. By Proposition~\ref{prop:gauss-alignment}, each passing ciphertext requires $1/((1 + 36)e^{-36}) \approx 2^{46.7}$ hash evaluations in the Gaussian model. Evaluating at the threshold $V_1 = 36$ (where $\eta = \frac{1}{2}\cdot 20\cdot 36\,\Theta = 360\,\Theta$) and averaging $Q_1(16 \mid 360\,\Theta)$ over $\Theta \sim \operatorname{Uniform}[0, 1]$ gives an online failure probability of $2^{-62.3}$ per submitted ciphertext. The adversary therefore needs fewer than $2^{64}$ online queries at a conditional offline cost of $2^{62.3}\cdot 2^{46.7} = 2^{109.0}$ hashes. (Because an equal split $|\widehat{r}_1(1)| = |\widehat{r}_2(1)|$ at $V_1 = 36$ gives $|\widehat{r}_1(1)| \approx 0.49\,\omega_r$, finite weights make the tail lighter and increase this offline filtering cost by a few bits, as in Appendix~\ref{app:fourier-bounds}.)

This $2^{109.0}$ cost assumes two favorable events: that the target key satisfies $U_1 \ge 20$ (probability $2^{-24.5}$), and that the adversary filters the matching frequency $f = 1$. Because $\text{HQC-KEM}$ binds $(\vec{r}_1, \vec{r}_2, \vec{e})$ to the public-key hash, filtered ciphertexts cannot be reused across different public keys. Exploiting a key with $U_1 \ge 20$ at $f = 1$ against a random public key therefore requires expected offline work around $2^{109.0} / 2^{-24.5} = 2^{133.5} > 2^{128}$. If the adversary instead spreads queries across all twenty low frequencies $f \in \intrange{1}{20}$ ($P_{\mathrm{key}}(20) = 2^{-22.2}$) without knowing which frequency is weak, the per-ciphertext hit rate on the weak frequency drops by roughly $20\times$, requiring more than $2^{64}$ online queries. Offline filtering thus reduces the security margin of individual unlucky keys rather than breaking random-key security.

\section{Conclusion and open directions}
\label{sec:conclusion}

Our analysis shows that cyclic convolution in $\ZZ[X]/(X^n - 1)$ produces single-frequency Fourier tails that are provably much heavier than those of Model~2 across all three HQC parameter sets (Appendix~\ref{app:fourier-bounds}). Because HQC places its inner blocks on contiguous intervals of $\ZZ_n$, low-frequency waves raise the loads on roughly half of all blocks at once without increasing the expected total Hamming weight (Sections~\ref{sec:spectral}--\ref{sec:block-failures}). Conditioning the single-frequency estimate on the secret key further shows that this excess is carried almost entirely by rare weak keys whose low-frequency Fourier coefficients are unusually large (Section~\ref{sec:weak-keys}).

Determining the exact effect on the decryption failure rate of HQC, and deciding how current or future designs should respond, remains open. Five research directions follow directly from these findings:
\begin{enumerate}
  \item \emph{Other correlation mechanisms.} This paper isolates one concrete failure mechanism, namely single low-frequency complex Fourier waves produced by cyclic multiplication. It remains open whether this spectral mechanism is the only source of correlation that affects HQC's DFR, or whether other mechanisms also contribute. 
  Identifying any further failure modes is necessary before relying on refined DFR models or targeted countermeasures such as weak-key rejection and coordinate interleaving.
  \item \emph{Improved noise models and parameter selection.} Model~2 matches the variance of the total Hamming weight closely, yet it is invariant under arbitrary coordinate permutations and therefore misses the low-frequency block correlations studied here. Stronger DFR models should account for cyclic convolution, contiguous block placement, and per-key variation, and should be validated against direct rare-event estimation of the full decoder (including outer Reed--Solomon decoding beyond radius~$t$, Remark~\ref{rem:rs-parity}). Once such models quantify the true DFR accurately, parameters can be adjusted where needed to restore the target decryption failure margin.
  \item \emph{Weak-key rejection in key generation.} Because the single-frequency excess concentrates in a small tail of keys (Section~\ref{sec:per-key-concentration}), testing low-frequency Fourier coefficients of $(\vec{x}, \vec{y})$ during key generation is a natural candidate for current or future designs. Evaluating such a filter requires analyzing all frequencies $f \in \intrange{1}{n_1 - 1}$ where $\gamma_f$ remains non-negligible (not only $f \in \intrange{1}{20}$) and bounding constructive interference across multiple frequencies. Any deployable check would also require compatibility with security reductions and a constant-time implementation without timing leakage from rejected draws.
  \item \emph{Coordinate interleavers.} The large block factor $\gamma_f$ at low frequencies (Proposition~\ref{prop:block-loads}) arises because each block $B_i$ is a contiguous interval of $\ZZ_n$. As shown in Remark~\ref{rem:interleaving}, a uniform stride merely permutes frequencies and does not remove this effect, whereas a non-stride permutation between $\ZZ_n$ and the concatenated code spreads each block's Fourier coefficients $G'_i(f)$ across frequencies. It remains open whether a public interleaver can eliminate all structured failure modes---including multi-frequency combinations and interactions with the inner $\RM(1,7)^\nu$ code---at acceptable implementation cost; this direction requires substantial further investigation.
  \item \emph{Perfectly correct HQC (zero DFR).} HQC variants with zero decryption failure rate avoid far-tail noise models and eliminate weak-key effects tied to decryption failures, at the cost of larger parameters or stronger codes. Studying these parameter trade-offs offers a complementary path toward provable correctness.
\end{enumerate}

\begingroup
\setlength{\emergencystretch}{1em}
\vspace{0.5cm}
\textbf{Data availability.} The code, the Lean 4 formalization, and other artifacts accompanying this paper are available at \url{https://github.com/kirill-vedenev/hqc-dfr}.

\vspace{0.2cm}

\textbf{AI disclosure.} Large language models (including Kimi K3.1 Pro, NemoChonk Flash, DeepSeek 4.1 Flash 1214) were used during this research and the preparation of the manuscript. They assisted with experiments, proof development, drafting, and proofreading. The arguments in Appendix B and the corresponding Lean 4 formalization were developed with the help of a custom multi-model LLM workflow. The author reviewed the final manuscript and takes full responsibility for its content.

\printbibliography
\endgroup

\clearpage
\appendix
\renewcommand{\sectionformat}{\appendixname~\thesection\enskip}
\section{Evaluation of the Gaussian tail integral}
\label{app:gauss-integral}

For $\eta>0$, Proposition~\ref{prop:gauss-inner-tail} expresses the tail probability of the Gaussian inner product as
\[
  P_{\mathrm{G}}(\eta)=\int_0^\infty u\,e^{-u-2\eta/u}\,du.
\]
We evaluate the integral and derive the asymptotic formula~\eqref{eq:gauss-asymp}.

\paragraph{Closed form.}
Write $K_\nu$ for the modified Bessel function of the second kind. For real $\nu$ and $z>0$ we use its integral representation
\[
  K_\nu(z)=\frac12\int_{-\infty}^{\infty} e^{\nu t-z\cosh t}\,dt.
\]
The substitution $u=\sqrt{2\eta}\,e^t$ gives
\[
  u\,du=2\eta\,e^{2t}\,dt,\qquad
  u+\frac{2\eta}{u}=2\sqrt{2\eta}\cosh t.
\]
Taking $\nu=2$ and $z=2\sqrt{2\eta}$ therefore yields
\[
  P_{\mathrm{G}}(\eta)
  =2\eta\int_{-\infty}^{\infty}e^{2t-2\sqrt{2\eta}\cosh t}\,dt
  =4\eta\,K_2\bigl(2\sqrt{2\eta}\bigr).
\]

\paragraph{Asymptotics.}
The function $\cosh t$ has its unique minimum at $t=0$, which corresponds to $u=\sqrt{2\eta}$. Near this point,
\[
  \cosh t=1+\frac{t^2}{2}+O(t^4),\qquad e^{2t}=1+O(t).
\]
By Laplace's method, as $\eta\to\infty$,
\[
  \begin{aligned}
    P_{\mathrm{G}}(\eta)
    &\sim 2\eta\,e^{-2\sqrt{2\eta}}
            \int_{-\infty}^{\infty} e^{-\sqrt{2\eta}\,t^2}\,dt\\
    &= 2\eta\,e^{-2\sqrt{2\eta}}\,\sqrt{\frac{\pi}{\sqrt{2\eta}}}\\
    &= \sqrt{\pi}\,(2\eta)^{3/4}\,e^{-2\sqrt{2\eta}}.
  \end{aligned}
\]

\clearpage
\section{Certified single-frequency tail bounds}
\label{app:fourier-bounds}

Heuristic~\ref{heur:gauss-surrogate} approximates the single-frequency tail probabilities
\[
  \Pr\bigl[|\widehat{N}(f)| \ge A\bigr]
  \qquad\text{and}\qquad
  \Pr\bigl[|\widehat{N}_{\mathrm{M2}}(f)| \ge A\bigr]
\]
by complex Gaussian models without an error bound. In this appendix we prove non-asymptotic bounds that hold for any prime~$n \ge 3$ and nonzero frequency $f \in \ZZ_n \setminus \{0\}$: two-sided bounds for $\Pr[|\widehat{N}(f)| \ge A]$ and an upper bound for $\Pr[|\widehat{N}_{\mathrm{M2}}(f)| \ge A]$. We then evaluate these bounds on HQC-1, HQC-3 and HQC-5 using certified interval arithmetic.

For the cyclic noise $\widehat{N}(f) = \widehat{x}(f)\,\widehat{r}_2(f) + \widehat{y}(f)\,\widehat{r}_1(f)$, computing the joint distribution of the four complex Fourier coefficients $(\widehat{x}(f), \widehat{r}_2(f), \widehat{y}(f), \widehat{r}_1(f)) \in \CC^4$ directly is intractable. We therefore break the problem into three elementary reductions (and prove them from the inside out in Sections~\ref{app:phase-abel}--\ref{app:four-factor}):
\begin{enumerate}
  \item \emph{Four factors to single-factor moduli.} Multiplying a uniform polynomial by a random cyclic shift rotates its Fourier phase uniformly across $n$ equally spaced angles without changing its modulus. This reduces $\Pr[|\widehat{N}(f)| \ge A]$ to an expectation over the four independent single-factor moduli (Sections~\ref{app:phase-abel} and~\ref{app:four-factor}).
  \item \emph{Two-dimensional modulus to one-dimensional real part.} Using the same phase symmetry together with a bounded smoothing of Abel's inversion kernel, we sandwich each single-factor tail $\Pr[|\widehat{u}(f)| \ge r]$ (for a uniform weight-$w$ polynomial $u \in \mathcal{R}_w$) by expectations of a bounded function of the real part $\operatorname{Re}(\widehat{u}(f))$ (Section~\ref{app:phase-abel}).
  \item \emph{Continuous cosines to a generating function.} Rounding each cosine $\cos(2\pi f j / n)$ to a grid of step $1/L$ replaces $\operatorname{Re}(\widehat{u}(f))$ by an integer sum whose point probabilities are exact coefficients of a finite bivariate Laurent polynomial, which we evaluate without underflow by exponential tilting (Section~\ref{app:quantized-dp}).
\end{enumerate}
For Model~2, we derive a direct analytic upper bound by exponential tilting in both the total sum and the Fourier projection, combined with a short characteristic-function estimate (Section~\ref{app:model2-ub}). Section~\ref{app:hqc1-verified} reports the certified bounds for HQC-1, HQC-3 and HQC-5.

\subsection{Phase symmetry and smoothed Abel inversion}
\label{app:phase-abel}

Our first goal is to eliminate Fourier phases using cyclic-shift symmetry, both for the four-factor sum $\widehat{N}(f)$ and for reducing the two-dimensional modulus $|\widehat{u}(f)|$ of a single factor to its one-dimensional real part $\operatorname{Re}(\widehat{u}(f))$. Fix a prime $n \ge 3$ and a nonzero frequency $f \in \ZZ_n \setminus \{0\}$, and recall $\zeta = e^{2\pi\mathrm{i}/n}$. Multiplying any uniform polynomial $u \in \mathcal{R}_w$ by $X^c$ preserves its distribution and rotates its Fourier coefficient by $\zeta^{fc}$; because $n$ is prime and $f \neq 0$, a uniform shift $c \in \ZZ_n$ makes the rotation angle $2\pi f c / n$ uniform over the $n$ equally spaced angles modulo~$2\pi$.

\begin{lemma}[Phase randomization by cyclic shifts]
\label{lem:phase-shift}
Let $u \in \mathcal{R}_w$ be uniform of weight~$w$, and put $R := |\widehat{u}(f)|$ and $Y := \operatorname{Re}(\widehat{u}(f))$. Write $\widehat{u}(f) = R e^{\mathrm{i}\Theta_0}$ (setting $\Theta_0 := 0$ when $R = 0$). Then for every measurable function $g \colon \RR \to \RR$,
\begin{equation}\label{eq:phase-single}
  \EE\bigl[g(Y)\bigr]
  = \EE\!\left[\frac{1}{n}\sum_{c = 0}^{n - 1} g\!\left(R\cos\!\left(\Theta_0 + \frac{2\pi c}{n}\right)\right)\right].
\end{equation}
Similarly, for the cyclic noise $\widehat{N}(f) = Z_1 + Z_2$ with $Z_1 := \widehat{x}(f)\,\widehat{r}_2(f)$ and $Z_2 := \widehat{y}(f)\,\widehat{r}_1(f)$, put $P_1 := |Z_1|$, $P_2 := |Z_2|$, and $\Delta_0 := \arg(Z_2) - \arg(Z_1)$ (with $\Delta_0 := 0$ if $P_1 P_2 = 0$). Then for every threshold $A > 0$,
\begin{equation}\label{eq:phase-pair}
  \Pr\bigl[|\widehat{N}(f)| \ge A\bigr]
  = \EE\!\left[\frac{1}{n}\sum_{c = 0}^{n - 1}
    \Ind\!\left\{P_1^2 + P_2^2 + 2 P_1 P_2 \cos\!\left(\Delta_0 + \frac{2\pi c}{n}\right) \ge A^2\right\}
  \right].
\end{equation}
\end{lemma}

\begin{proof}
Let $C \in \ZZ_n$ be uniform and independent of~$u$. Multiplying $u$ by $X^C$ shifts its support cyclically modulo~$n$, so $X^C u$ is again uniform on $\mathcal{R}_w$ and satisfies $\widehat{X^C u}(f) = \zeta^{fC}\,\widehat{u}(f)$. Thus $\operatorname{Re}(\widehat{X^C u}(f)) = \operatorname{Re}(\zeta^{fC} R e^{\mathrm{i}\Theta_0}) = R\cos(\Theta_0 + 2\pi fC / n)$. Because $n$ is prime and $f \neq 0$, the residue $fC \bmod n$ is uniform on $\ZZ_n$ and independent of~$u$. Conditioning on~$u$ and averaging $g(\operatorname{Re}(\widehat{X^C u}(f)))$ over $c = fC \bmod n$ yields~\eqref{eq:phase-single}.

For~\eqref{eq:phase-pair}, replace $\vec{y}$ by $X^C \vec{y}$ with $C \in \ZZ_n$ uniform and independent of $(\vec{x}, \vec{y}, \vec{r}_1, \vec{r}_2)$. This shift preserves the joint distribution of the four factors, leaves $Z_1$ and $P_2 = |Z_2|$ unchanged, and multiplies $Z_2$ by $\zeta^{fC}$. Hence
\[
  \bigl|Z_1 + \zeta^{fC} Z_2\bigr|^2
  = P_1^2 + P_2^2 + 2 P_1 P_2 \cos\!\left(\Delta_0 + \frac{2\pi fC}{n}\right),
\]
including the boundary case $P_1 P_2 = 0$. Conditioning on $(\vec{x}, \vec{y}, \vec{r}_1, \vec{r}_2)$ and averaging the indicator of $\{|Z_1 + \zeta^{fC} Z_2|^2 \ge A^2\}$ over $c = fC \bmod n$ proves~\eqref{eq:phase-pair}.
\end{proof}

Equation~\eqref{eq:phase-single} expresses $\EE[g(Y)]$ for the one-dimensional projection $Y = R\cos\Theta_0$ as the expectation of an $n$-point circular average of $g(R\cos\theta)$. If the angle $\theta$ were continuous and uniform on $[-\pi, \pi]$, Abel's classical inversion identity would recover the radial indicator $\Ind\{r_0 > s\}$ (for any $s > 0$ and $r_0 \ge 0$) via the singular kernel $2y/\sqrt{y^2 - s^2}$:
\[
  \frac{1}{2\pi}\int_{-\pi}^{\pi}
    \frac{2 r_0 \cos\theta}{\sqrt{r_0^2\cos^2\theta - s^2}}\,\Ind\{r_0\cos\theta > s\}\,d\theta
  = \Ind\{r_0 > s\}.
\]
Because this kernel blows up at $y = s$, we cannot control its discrete $n$-point average directly. To obtain a bounded function instead, we average the singular kernel over a short radial interval $s \in [r - \delta, r]$ for real parameters $0 < \delta < r$. Using $\frac{d}{ds}\arcsin(s/y) = 1/\sqrt{y^2 - s^2}$ yields the \emph{smoothed Abel kernel} $\Phi_{r,\delta} \colon \RR \to \RR_{\ge 0}$, defined by
\begin{equation}\label{eq:abel-kernel}
\begin{aligned}
  \Phi_{r,\delta}(y)
  &:= \frac{1}{\delta}\int_{r - \delta}^{r} \frac{2y}{\sqrt{y^2 - s^2}}\,\Ind\{y > s\}\,ds \\
  &= \begin{cases}
    0, & y \le r - \delta, \\[4pt]
    \dfrac{2y}{\delta}\!\left(\arcsin\!\left(\dfrac{\min(r, y)}{y}\right) - \arcsin\!\left(\dfrac{r - \delta}{y}\right)\right), & y > r - \delta.
  \end{cases}
\end{aligned}
\end{equation}
The next lemma establishes the shape and peak value $M_{r,\delta}$ of $\Phi_{r,\delta}$, computes its continuous circular average $\Lambda_{r,\delta}$ (Figure~\ref{fig:abel-kernel}), and bounds the error introduced when we pass from that integral to the $n$-point average in~\eqref{eq:phase-single}.

\begin{lemma}[Smoothed Abel inversion]
\label{lem:abel-inversion}
Fix $r > 0$. For $0 < \delta < r$, let $\Phi_{r,\delta}$ be defined by~\eqref{eq:abel-kernel}.
\begin{enumerate}
  \item The function $\Phi_{r,\delta}$ is continuous and nonnegative on~$\RR$. It is strictly increasing on $(r - \delta, r)$ and strictly decreasing on $(r, \infty)$, so its global maximum is attained uniquely at $y = r$:
  \begin{equation}\label{eq:abel-max}
    M_{r,\delta} := \max_{y \in \RR} \Phi_{r,\delta}(y)
    = \Phi_{r,\delta}(r)
    = \frac{2r}{\delta}\arccos\!\left(1 - \frac{\delta}{r}\right).
  \end{equation}
  \item For every $r_0 \ge 0$, its continuous circular average is the piecewise-linear ramp
  \begin{equation}\label{eq:abel-cont-avg}
    \Lambda_{r,\delta}(r_0)
    := \frac{1}{2\pi}\int_{-\pi}^{\pi} \Phi_{r,\delta}(r_0\cos\theta)\,d\theta
    = \frac{\max\bigl(0,\, \min(r, r_0) - (r - \delta)\bigr)}{\delta}.
  \end{equation}
  \item Let $u \in \mathcal{R}_w$ be uniform of weight~$w$, with $R = |\widehat{u}(f)|$ and $Y = \operatorname{Re}(\widehat{u}(f))$. If $2 M_{r,\delta} < n$, then
  \begin{equation}\label{eq:abel-ub}
    \Pr[R \ge r]
    \;\le\; \frac{\EE\bigl[\Phi_{r,\delta}(Y)\bigr]}{1 - 2 M_{r,\delta}/n}.
  \end{equation}
  Moreover, for every $\delta > 0$ (now allowing $\delta \ge r$, since $0 < \delta < r + \delta$, and with no restriction on $2 M_{r+\delta,\delta}/n$),
  \begin{equation}\label{eq:abel-lb}
    \Pr[R \ge r]
    \;\ge\; \frac{\EE\bigl[\Phi_{r+\delta,\delta}(Y)\bigr]}{1 + 2 M_{r+\delta,\delta}/n}.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\footnotesize]
\begin{axis}[
  name=A,
  scale only axis, width=52mm, height=42mm,
  xmin=8.2, xmax=13.5, ymin=-0.5, ymax=10.5,
  xtick={9,10,12}, xticklabels={$r-\delta$,$r$,},
  ytick={0,2,9.02}, yticklabels={$0$,$2$,$M_{r,\delta}$},
  tick label style={font=\scriptsize},
  axis on top,
  xlabel={$y$},
  ylabel={$\Phi_{r,\delta}(y)$},
  ylabel style={yshift=-2pt}
]
  \addplot[black!45, densely dotted, domain=8.2:13.5] {2};
  \draw[black!45, densely dotted] (axis cs:10, 0) -- (axis cs:10, 9.0205);
  \draw[black!45, densely dotted] (axis cs:8.2, 9.0205) -- (axis cs:10, 9.0205);
  \addplot[figPrimary, thick] coordinates {(8.2,0) (9,0)};
  \addplot[figPrimary, thick, domain=9.0001:10, samples=80]
    {2*x*(pi/2 - rad(asin(9/x)))};
  \addplot[figPrimary, thick, domain=10.0001:13.5, samples=120]
    {2*x*(rad(asin(10/x)) - rad(asin(9/x)))};
  \fill[figPrimary] (axis cs:10, 9.0205) circle[radius=1.3pt];
  \node[anchor=north east, font=\footnotesize] at (rel axis cs:0.97, 0.97) {(a)};
\end{axis}
\begin{axis}[
  name=B,
  at={($(A.east)+(17mm,0)$)}, anchor=west,
  scale only axis, width=52mm, height=42mm,
  xmin=8.2, xmax=11.8, ymin=-0.08, ymax=1.18,
  xtick={9,10}, xticklabels={$r-\delta$,$r$},
  ytick={0,1},
  tick label style={font=\scriptsize},
  axis on top,
  xlabel={$r_0$},
  ylabel={$\Lambda_{r,\delta}(r_0)$},
  ylabel style={yshift=-2pt}
]
  \addplot[figSecondary, dashed, thick] coordinates {(8.2,0) (10,0) (10,1) (11.8,1)};
  \addplot[figPrimary, thick] coordinates {(8.2,0) (9,0) (10,1) (11.8,1)};
  \node[font=\scriptsize, text=figPrimary, anchor=south east] at (axis cs:9.6, 0.55) {$\Lambda_{r,\delta}$};
  \node[font=\scriptsize, text=figSecondary, anchor=north west] at (axis cs:10.05, 0.45) {$\Ind\{r_0 \ge r\}$};
  \node[anchor=north west, font=\footnotesize] at (rel axis cs:0.03, 0.97) {(b)};
\end{axis}
\end{tikzpicture}
\caption{Smoothed Abel inversion (Lemma~\ref{lem:abel-inversion}). \textbf{(a)}~The bounded kernel $\Phi_{r,\delta}(y)$ vanishes for $y \le r - \delta$, peaks at $y = r$ with value $M_{r,\delta}$, and decreases toward~$2$ as $y \to \infty$. \textbf{(b)}~Its continuous circular average $\Lambda_{r,\delta}(r_0)$ is a piecewise-linear ramp between $\Ind\{r_0 \ge r\}$ and $\Ind\{r_0 > r - \delta\}$.}
\label{fig:abel-kernel}
\end{figure}
\FloatBarrier

\begin{proof}
\emph{Part (1).} Since $\min(r, y) \ge r - \delta$ for all $y > r - \delta$ and $\arcsin$ is increasing, $\Phi_{r,\delta}$ is nonnegative on~$\RR$. As $y \to (r - \delta)^+$, both $\min(r, y)/y$ and $(r - \delta)/y$ tend to~$1$, so $\Phi_{r,\delta}(y) \to 0$; hence $\Phi_{r,\delta}$ is continuous on~$\RR$. For $y \in (r - \delta, r)$, we have $\min(r, y) = y$ and therefore
\[
  \Phi_{r,\delta}(y)
  = \frac{2y}{\delta}\!\left(\frac{\pi}{2} - \arcsin\frac{r - \delta}{y}\right)
  = \frac{2y}{\delta}\arccos\!\left(\frac{r - \delta}{y}\right),
\]
which is the product of two positive strictly increasing functions of~$y$ and is thus strictly increasing. For every $y > r - \delta$, the integral representation in~\eqref{eq:abel-kernel} reads
\begin{equation}\label{eq:abel-int-rep}
  \Phi_{r,\delta}(y)
  = \frac{2}{\delta}\int_{r - \delta}^{\min(r, y)} \frac{y}{\sqrt{y^2 - s^2}}\,ds.
\end{equation}
When $y > r$, we have $\min(r, y) = r$, so~\eqref{eq:abel-int-rep} simplifies to $\frac{2}{\delta}\int_{r-\delta}^{r} (1 - (s/y)^2)^{-1/2}\,ds$. For each fixed $s \in [r - \delta, r]$, the integrand $(1 - (s/y)^2)^{-1/2}$ is strictly decreasing in~$y$. Thus $\Phi_{r,\delta}$ is strictly decreasing on $(r, \infty)$ and attains its unique maximum at $y = r$, yielding~\eqref{eq:abel-max}.

\emph{Part (2).} If $r_0 \le r - \delta$, then $r_0\cos\theta \le r - \delta$ for all~$\theta$, so $\Phi_{r,\delta}(r_0\cos\theta) \equiv 0$ and $\Lambda_{r,\delta}(r_0) = 0$. Suppose now that $r_0 > r - \delta$, and set $\theta_* := \arccos((r - \delta)/r_0) \in (0, \pi/2)$. By evenness of $\cos\theta$ and the substitution $y = r_0\cos\theta$ ($dy = -\sqrt{r_0^2 - y^2}\,d\theta$),
\[
  \Lambda_{r,\delta}(r_0)
  = \frac{1}{\pi}\int_0^{\theta_*} \Phi_{r,\delta}(r_0\cos\theta)\,d\theta
  = \frac{1}{\pi}\int_{r - \delta}^{r_0} \frac{\Phi_{r,\delta}(y)}{\sqrt{r_0^2 - y^2}}\,dy.
\]
Substituting~\eqref{eq:abel-int-rep} and interchanging the nonnegative integrals over the region $r - \delta \le s \le \min(r, y)$ with $y \le r_0$ by Tonelli's theorem gives
\[
  \Lambda_{r,\delta}(r_0)
  = \frac{1}{\delta}\int_{r - \delta}^{\min(r, r_0)}
    \left(\frac{1}{\pi}\int_s^{r_0} \frac{2y\,dy}{\sqrt{(y^2 - s^2)(r_0^2 - y^2)}}\right) ds.
\]
For every $s \in (0, r_0)$, the substitution $v = y^2$ ($dv = 2y\,dy$) evaluates the inner integral to
\[
  \frac{1}{\pi}\int_{s^2}^{r_0^2} \frac{dv}{\sqrt{(v - s^2)(r_0^2 - v)}}
  = \frac{1}{\pi}\!\left[\arcsin\!\left(\frac{2v - (r_0^2 + s^2)}{r_0^2 - s^2}\right)\right]_{v = s^2}^{v = r_0^2}
  = \frac{1}{\pi}\!\left(\frac{\pi}{2} - \Bigl(-\frac{\pi}{2}\Bigr)\right)
  = 1.
\]
Integrating $1$ over $s \in [r - \delta, \min(r, r_0)]$ yields~\eqref{eq:abel-cont-avg}.

\emph{Part (3).} Fix $r_0 \ge 0$ and $\theta_0 \in \RR$, and define the $2\pi$-periodic continuous function $g(\theta) := \Phi_{r,\delta}(r_0\cos\theta)$ and its discrete average
\[
  D_{r,\delta}(r_0, \theta_0)
  := \frac{1}{n}\sum_{c = 0}^{n - 1} g(\theta_c),
  \qquad \theta_c := \theta_0 + \frac{2\pi c}{n}.
\]
Let $\operatorname{TV}_I(g)$ denote the total variation of~$g$ on an interval~$I$. Partition the circle into $n$ arcs $I_c := [\theta_c - \pi/n,\, \theta_c + \pi/n]$ centered at $\theta_c$, and split each arc into its two halves $I_c^- := [\theta_c - \pi/n,\, \theta_c]$ and $I_c^+ := [\theta_c,\, \theta_c + \pi/n]$. On each half-arc, $|g(\theta_c) - g(\theta)|$ is at most the total variation of~$g$ on that half-arc. Since each half-arc has length $\pi/n$, writing $\frac{1}{n}g(\theta_c) - \frac{1}{2\pi}\int_{I_c} g(\theta)\,d\theta = \frac{1}{2\pi}\int_{I_c}(g(\theta_c) - g(\theta))\,d\theta$ and splitting $I_c = I_c^- \cup I_c^+$ gives
\begin{align*}
  \left|\frac{1}{n}g(\theta_c) - \frac{1}{2\pi}\int_{I_c} g(\theta)\,d\theta\right|
  &\;\le\; \frac{1}{2\pi}\int_{I_c^-} |g(\theta_c) - g(\theta)|\,d\theta
         + \frac{1}{2\pi}\int_{I_c^+} |g(\theta_c) - g(\theta)|\,d\theta \\
  &\;\le\; \frac{1}{2n}\bigl(\operatorname{TV}_{I_c^-}(g) + \operatorname{TV}_{I_c^+}(g)\bigr)
   = \frac{1}{2n}\operatorname{TV}_{I_c}(g).
\end{align*}
Summing over $c = 0, \dots, n - 1$ yields
\begin{equation}\label{eq:midpoint-tv}
  \bigl|D_{r,\delta}(r_0, \theta_0) - \Lambda_{r,\delta}(r_0)\bigr|
  \;\le\; \frac{\operatorname{TV}_{[-\pi,\pi]}(g)}{2n}.
\end{equation}
We now bound $\operatorname{TV}_{[-\pi,\pi]}(g)$ using Part~(1). If $r_0 \le r - \delta$, then $g \equiv 0$ and $D_{r,\delta}(r_0, \theta_0) = 0$. If $r - \delta < r_0 \le r$, then $g$ increases monotonically from $0$ to $\Phi_{r,\delta}(r_0) \le M_{r,\delta}$ on $[-\pi, 0]$ and decreases monotonically back to $0$ on $[0, \pi]$, so $\operatorname{TV}_{[-\pi,\pi]}(g) \le 2 M_{r,\delta}$. If $r_0 > r$, then on $[-\pi, 0]$ the function $g$ rises from $0$ to $M_{r,\delta}$ (at $\theta = -\arccos(r/r_0)$) and falls to $\Phi_{r,\delta}(r_0) \ge 0$, and behaves symmetrically on $[0, \pi]$, giving $\operatorname{TV}_{[-\pi,\pi]}(g) \le 4 M_{r,\delta}$.

Substituting $\operatorname{TV}_{[-\pi,\pi]}(g) \le 4 M_{r,\delta}$ into~\eqref{eq:midpoint-tv} yields $|D_{r,\delta}(r_0, \theta_0) - \Lambda_{r,\delta}(r_0)| \le 2 M_{r,\delta}/n$ for every $r_0 \ge 0$. Combining this error bound with the ramp formula~\eqref{eq:abel-cont-avg}:
\begin{itemize}
  \item Since $D_{r,\delta}(r_0, \theta_0) \ge 0$ everywhere and $\Lambda_{r,\delta}(r_0) = 1$ for $r_0 \ge r$, we have
  \[
    D_{r,\delta}(r_0, \theta_0) \;\ge\; \left(1 - \frac{2 M_{r,\delta}}{n}\right)\Ind\{r_0 \ge r\}
    \qquad \text{for all } r_0 \ge 0.
  \]
  \item Since $D_{r,\delta}(r_0, \theta_0) = 0$ for $r_0 \le r - \delta$ and $\Lambda_{r,\delta}(r_0) \le 1$ for $r_0 > r - \delta$, we have
  \[
    D_{r,\delta}(r_0, \theta_0) \;\le\; \left(1 + \frac{2 M_{r,\delta}}{n}\right)\Ind\{r_0 > r - \delta\}
    \qquad \text{for all } r_0 \ge 0.
  \]
\end{itemize}
Taking expectations over $u \in \mathcal{R}_w$, applying~\eqref{eq:phase-single} ($\EE[\Phi_{r,\delta}(Y)] = \EE[D_{r,\delta}(R, \Theta_0)]$), and dividing by $1 - 2 M_{r,\delta}/n > 0$ yields~\eqref{eq:abel-ub}. Replacing $r$ by $r + \delta$ in the second inequality (which holds for every $\delta > 0$ since $0 < \delta < r + \delta$) and noting that $\{R > r\} \subseteq \{R \ge r\}$ yields~\eqref{eq:abel-lb}.
\end{proof}

Because the error factor $2 M_{r,\delta}/n$ enters multiplicatively rather than additively, the bounds~\eqref{eq:abel-ub}--\eqref{eq:abel-lb} remain tight even at probabilities around $2^{-60}$. For HQC-1 ($n = 17\,669$) at $r = 25.8$ and $\delta = 0.12$, we have $M_{r,\delta} \approx 41.5$ and $2 M_{r,\delta}/n \approx 0.0047$, which shifts the probability by less than $0.007$~bits. Moreover, every $\delta \in (0, r)$ with $2 M_{r,\delta} < n$ produces a valid upper bound~\eqref{eq:abel-ub} (and every $\delta > 0$ produces a valid lower bound~\eqref{eq:abel-lb}), so we may take the largest lower bound and smallest upper bound over any finite list of smoothing widths~$\delta$.

\subsection{Exact tilted distribution of a quantized projection}
\label{app:quantized-dp}

To turn Lemma~\ref{lem:abel-inversion} into numerical bounds, we must evaluate $\EE[\Phi_{r,\delta}(Y)]$ for the real projection $Y = \sum_{j \in \ZZ_n} u_j \cos(2\pi f j / n)$. Two obstructions arise: the cosines are irrational, so $Y$ takes exponentially many distinct real values, and the far-tail probabilities that dominate $\EE[\Phi_{r,\delta}(Y)]$ are too small to survive untargeted truncation. We resolve the first obstruction by rounding the cosines to an integer grid of step~$1/L$, and the second by exponential tilting of the resulting generating function.

Fix an integer $L \ge 1$, integer weights $m_j \in \intrange{-L}{L}$, and an error bound $\delta_c > 0$ satisfying
\begin{equation}\label{eq:cos-quant}
  \frac{m_j}{L} \;\le\; \cos\!\left(\frac{2\pi f j}{n}\right) \;\le\; \frac{m_j}{L} + \delta_c
  \qquad \text{for all } j \in \ZZ_n.
\end{equation}
In exact arithmetic one may take $m_j := \lfloor L\cos(2\pi f j / n) \rfloor$ and $\delta_c := 1/L$. In floating-point verification, we choose $m_j$ from a certified lower bound on $\cos(2\pi f j / n)$ and set $\delta_c$ to a certified upper bound on $\max_{j \in \ZZ_n}(\cos(2\pi f j / n) - m_j/L)$; this bound $\delta_c$ exceeds $1/L$ by at most $3 \times 10^{-12}$.

Define the quantized integer sum~$J$, its rescaled value~$\underline{Y}$, and the total quantization error~$\varepsilon$ by
\[
  J := \sum_{j \in \ZZ_n} u_j m_j \in \intrange{-wL}{wL},
  \qquad
  \underline{Y} := \frac{J}{L},
  \qquad
  \varepsilon := w\,\delta_c.
\]
Since $\sum_{j \in \ZZ_n} u_j = w$, summing~\eqref{eq:cos-quant} over $\supp(u)$ gives the deterministic enclosure $\underline{Y} \le Y \le \underline{Y} + \varepsilon$. For each $m \in \intrange{-L}{L}$, let $N_m := |\{j \in \ZZ_n : m_j = m\}|$ be the multiplicity of weight~$m$.

Direct dynamic programming on the integer generating function of~$J$ would produce raw counts up to $\binom{n}{w}$ (which overflow floating-point arithmetic) or untilted tail probabilities below $10^{-25}$ (which would be lost to pruning). To evaluate $\Pr[J = k]$ cleanly in any tail region, we reweight the generating function by two parameters $T > 0$ and $\kappa \ge 0$: $T$ keeps the tilted weight mean close to~$w$, while $\kappa$ shifts the tilted projection mean into the tail region of interest, so that the probabilities of interest become of order $10^{-3}$ to $10^{-6}$ in the tilted distribution.

\begin{lemma}[Quantized envelopes and tilted generating function]
\label{lem:quantized-tilt}
\leavevmode
\begin{enumerate}
  \item Let $0 < \delta < r$, and define the lower and upper envelopes of the unimodal function $\Phi_{r,\delta}$ over intervals of width $\varepsilon = w\,\delta_c$ by
  \begin{align}
    \Phi_{r,\delta}^-(y) &:= \min\bigl(\Phi_{r,\delta}(y),\, \Phi_{r,\delta}(y + \varepsilon)\bigr), \label{eq:env-lo} \\
    \Phi_{r,\delta}^+(y) &:=
    \begin{cases}
      M_{r,\delta}, & y \le r \le y + \varepsilon, \\
      \max\bigl(\Phi_{r,\delta}(y),\, \Phi_{r,\delta}(y + \varepsilon)\bigr), & \text{otherwise.}
    \end{cases} \label{eq:env-hi}
  \end{align}
  Then $\EE[\Phi_{r,\delta}^-(\underline{Y})] \le \EE[\Phi_{r,\delta}(Y)] \le \EE[\Phi_{r,\delta}^+(\underline{Y})]$.
  \item Fix any real $\kappa \ge 0$ and $T > 0$, and put $q_m := \frac{T e^{\kappa m / L}}{1 + T e^{\kappa m / L}} \in (0, 1)$ for $m \in \intrange{-L}{L}$. Let $\widetilde{D}_m \sim \operatorname{Bin}(N_m, q_m)$ be independent binomial counts, set $\widetilde{W} := \sum_{m = -L}^{L} \widetilde{D}_m$ and $\widetilde{J} := \sum_{m = -L}^{L} m\widetilde{D}_m$, and write
  \[
    p_{\kappa, T}(w, k)
    := \Pr[\widetilde{W} = w,\, \widetilde{J} = k]
    = [z_1^w z_2^k]\prod_{m = -L}^{L} (1 - q_m + q_m z_1 z_2^m)^{N_m}.
  \]
  Then every integer $k \in \intrange{-wL}{wL}$ satisfies the exact identity
  \begin{equation}\label{eq:tilted-dp-id}
    \Pr[J = k]
    = \frac{T^{-w}\,e^{-\kappa k / L}}{\binom{n}{w}}
      \left(\prod_{m = -L}^{L} \bigl(1 + T e^{\kappa m / L}\bigr)^{N_m}\right)
      p_{\kappa, T}(w, k).
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Part (1).} By Lemma~\ref{lem:abel-inversion}(1), $\Phi_{r,\delta}$ increases on $(-\infty, r]$ and decreases on $[r, \infty)$. On any closed interval $[y, y + \varepsilon]$, a unimodal function attains its minimum at one of the two endpoints and its maximum either at its global peak~$r$ (when $r \in [y, y + \varepsilon]$) or at an endpoint. Since $Y \in [\underline{Y}, \underline{Y} + \varepsilon]$ deterministically, we have $\Phi_{r,\delta}^-(\underline{Y}) \le \Phi_{r,\delta}(Y) \le \Phi_{r,\delta}^+(\underline{Y})$ pointwise, and taking expectations proves the first claim.

\emph{Part (2).} Because $u$ is uniform over all $\binom{n}{w}$ subsets of $\ZZ_n$ of size~$w$ and each coordinate $j$ with $m_j = m$ contributes $z_1 z_2^m$ when selected, the exact probability mass of~$J$ is
\[
  \Pr[J = k]
  = \frac{1}{\binom{n}{w}}\,[z_1^w z_2^k]\prod_{j \in \ZZ_n} (1 + z_1 z_2^{m_j})
  = \frac{1}{\binom{n}{w}}\,[z_1^w z_2^k]\prod_{m = -L}^{L} (1 + z_1 z_2^m)^{N_m}.
\]
For any bivariate Laurent polynomial $F(z_1, z_2)$, rescaling the variables gives
\[
  [z_1^w z_2^k]\,F(z_1, z_2)
  = T^{-w} e^{-\kappa k / L}\,[z_1^w z_2^k]\,F(T z_1,\, e^{\kappa / L} z_2).
\]
Applying this identity and factoring out $1 + T e^{\kappa m / L}$ from each factor $(1 + T e^{\kappa m / L} z_1 z_2^m)$ leaves
\[
  \frac{1 + T e^{\kappa m / L} z_1 z_2^m}{1 + T e^{\kappa m / L}}
  = 1 - q_m + q_m z_1 z_2^m.
\]
This is the joint probability generating function of $(B, mB)$ for $B \sim \operatorname{Bernoulli}(q_m)$, so raising it to the power~$N_m$ gives the joint probability generating function of $(\widetilde{D}_m, m\widetilde{D}_m)$ for $\widetilde{D}_m \sim \operatorname{Bin}(N_m, q_m)$. Taking the product over $m \in \intrange{-L}{L}$ yields~\eqref{eq:tilted-dp-id}.
\end{proof}

\paragraph{Certified evaluation of~\eqref{eq:tilted-dp-id}.}
For a fixed tilt $(\kappa, T)$, let $m_1, \dots, m_B$ list the occupied bins (those with $N_m > 0$), and write $b_{t, d} := \Pr[\widetilde{D}_{m_t} = d]$. We compute the exact joint distribution table $P^{(t)}(a, k)$ ($0 \le a \le w$, $k \in \intrange{-wL}{wL}$) after processing the first $t$ bins by the nonnegative convolution
\[
  P^{(t)}(a, k)
  = \sum_{d = 0}^{\min(a, N_{m_t})} P^{(t - 1)}(a - d,\, k - m_t d)\,b_{t, d},
\]
starting from $P^{(0)}(0, 0) = 1$. Inductively, we maintain a floating-point table $\widetilde{P}^{(t)}$ together with scalars $0 < \alpha_t \le 1 \le \beta_t$ and $e_t \ge 0$ satisfying the pointwise enclosure
\begin{equation}\label{eq:dp-invariant}
  \alpha_t\,\widetilde{P}^{(t)}(a, k)
  \;\le\; P^{(t)}(a, k)
  \;\le\; \beta_t\,\widetilde{P}^{(t)}(a, k) + E^{(t)}(a, k),
  \qquad \sum_{a, k} E^{(t)}(a, k) \;\le\; e_t,
\end{equation}
for some nonnegative residual table $E^{(t)} \ge 0$. To keep the table sparse before convolving with bin $m_t$, we split the previous table $\widetilde{P}^{(t - 1)} = \widetilde{P}^{(t - 1)}_{\mathrm{kept}} + \widetilde{P}^{(t - 1)}_{\mathrm{pruned}}$ by discarding entries below $\tau_{\mathrm{dp}} > 0$, and we truncate the upper binomial tail $d > d_{\mathrm{keep}}$ once $b_{t, d} < \tau_d$ (verifying that every retained floating-point weight $\tilde{b}_{t, d}$ with $0 \le d \le d_{\mathrm{keep}}$ satisfies $\tilde{b}_{t, d} \ge \tau_d$ and has a positive certified lower bound). Because all entries and weights are nonnegative, discarding terms can only decrease the computed table, so the lower bound holds directly. For the upper bound, since convolution with a probability distribution cannot increase $\ell^1$ mass (and terms $d > w$ cannot enter rows $a \le w$), all discarded mass is absorbed into $E^{(t)}$ with total $\ell^1$ bound
\begin{equation}\label{eq:dp-edrop}
  e_t
  := e_{t - 1}
   + \beta_{t - 1}\,\bigl\|\widetilde{P}^{(t - 1)}_{\mathrm{pruned}}\bigr\|_1
   + \beta_{t - 1}\,\bigl\|\widetilde{P}^{(t - 1)}_{\mathrm{kept}}\bigr\|_1
     \sum_{d = d_{\mathrm{keep}} + 1}^{\min(w, N_{m_t})} b_{t, d}.
\end{equation}

Next, we bound floating-point rounding in the kept convolution. Choose $\tau_{\mathrm{dp}}$ and $\tau_d$ so that $\tau_{\mathrm{dp}}\tau_d$ lies well above the IEEE-754 double-precision smallest normal number $2^{-1022} \approx 2.2 \times 10^{-308}$. Because every kept nonzero product is at least $\tau_{\mathrm{dp}}\tau_d$ and adding nonnegative terms cannot reduce a positive partial sum, every nonzero intermediate value stays in the normal nonnegative range with no cancellation. Each multiplication or addition therefore incurs a relative factor in $[1 - u_{\mathrm{mach}}, 1 + u_{\mathrm{mach}}]$ with unit roundoff $u_{\mathrm{mach}} = 2^{-53}$. Let
\[
  S(a, k)
  := \sum_{d = 0}^{\min(a, d_{\mathrm{keep}})}
       \widetilde{P}^{(t - 1)}_{\mathrm{kept}}(a - d,\, k - m_t d)\,\tilde{b}_{t, d}
\]
be the exact sum formed with the floating-point weights $\tilde{b}_{t, d}$. Each summand passes through one multiplication and at most $d_{\mathrm{keep}}$ additions (or fewer under fused multiply-add), so the computed value $\widetilde{P}^{(t)}(a, k)$ satisfies
\[
  (1 - u_{\mathrm{mach}})^{d_{\mathrm{keep}} + 1}\,S(a, k)
  \;\le\; \widetilde{P}^{(t)}(a, k)
  \;\le\; (1 + u_{\mathrm{mach}})^{d_{\mathrm{keep}} + 1}\,S(a, k).
\]
Suppose that $\tilde{b}_{t, d}$ agrees with exact $b_{t, d}$ within a certified factor $\rho_t \ge 1$ ($\rho_t^{-1}\tilde{b}_{t, d} \le b_{t, d} \le \rho_t\tilde{b}_{t, d}$ for all $0 \le d \le d_{\mathrm{keep}}$). Since $1 + u_{\mathrm{mach}} < (1 - u_{\mathrm{mach}})^{-1}$, choosing any certified upper bound $\gamma_t \ge \rho_t (1 - u_{\mathrm{mach}})^{-(d_{\mathrm{keep}} + 1)}$ and setting
\[
  \alpha_t := \frac{\alpha_{t - 1}}{\gamma_t},
  \qquad
  \beta_t := \beta_{t - 1}\,\gamma_t
\]
maintains~\eqref{eq:dp-invariant} in both directions through the final bin $t = B$, yielding certified intervals $p_{\kappa, T}(w, k) \in [\alpha_B\widetilde{P}^{(B)}(w, k),\, \beta_B\widetilde{P}^{(B)}(w, k) + e_B]$.

Each tilt $(\kappa_i, T_i)$ concentrates the tilted distribution around a different region of~$k$. Evaluating~\eqref{eq:tilted-dp-id} at several tilts $(\kappa_1, T_1), \dots, (\kappa_s, T_s)$ therefore yields a family of certified intervals $[p_i^-(k),\, p_i^+(k)]$ for each~$k$; intersecting them as $[\max_i p_i^-(k),\, \min_i p_i^+(k)]$ gives high relative accuracy simultaneously across the entire range of~$k$.

\subsection{Monotone reduction to the four-factor inner product}
\label{app:four-factor}

Combining Lemmas~\ref{lem:abel-inversion} and~\ref{lem:quantized-tilt} gives certified survival bounds $F^-_w(r) \le \Pr[|\widehat{u}(f)| \ge r] \le F^+_w(r)$ on a finite grid of radii~$r$, for both $w = \omega$ and $w = \omega_r$. We now lift these single-factor bounds to the four-factor cyclic noise $\widehat{N}(f) = Z_1 + Z_2$, where $Z_1 = \widehat{x}(f)\,\widehat{r}_2(f)$ and $Z_2 = \widehat{y}(f)\,\widehat{r}_1(f)$. Recall from~\eqref{eq:phase-pair} that $\Pr[|\widehat{N}(f)| \ge A]$ is the expectation of the $n$-point angular average of $\Ind\{P_1^2 + P_2^2 + 2 P_1 P_2 \cos(\Delta_0 + 2\pi c/n) \ge A^2\}$, with $P_1 = |Z_1|$ and $P_2 = |Z_2|$.

For real $p_1, p_2 \ge 0$ and threshold $A > 0$, define the continuous arc fraction
\begin{align}
  \Psi(p_1, p_2; A)
  &:= \frac{1}{2\pi}\int_{-\pi}^{\pi} \Ind\{p_1^2 + p_2^2 + 2 p_1 p_2 \cos\theta \ge A^2\}\,d\theta \nonumber \\
  &=
  \begin{cases}
    0, & p_1 + p_2 < A, \\
    1, & |p_1 - p_2| \ge A, \\
    \dfrac{1}{\pi}\arccos\!\left(\dfrac{A^2 - p_1^2 - p_2^2}{2 p_1 p_2}\right), & \text{otherwise.}
  \end{cases} \label{eq:arc-kernel}
\end{align}
To propagate survival bounds on the four individual moduli to the expectation in~\eqref{eq:phase-pair}, we need comparison kernels that are nondecreasing in both $p_1$ and $p_2$. The exact kernel $\Psi$ fails this property when $p_2 \ge A$: increasing $p_1$ from $0$ to a small positive value can lower $\Psi(p_1, p_2; A)$ because a short vector of length $p_1$ opposing $p_2$ can pull the sum inside radius~$A$. We therefore sandwich $\Psi$ between two explicit kernels that are nondecreasing in each coordinate on all of $\RR_{\ge 0}^2$.

\begin{lemma}[Arc-count error and monotone comparison kernels]
\label{lem:monotone-kernels}
Fix $A > 0$ and define $\Psi_{\mathrm{lo}}, \Psi_{\mathrm{up}} \colon \RR_{\ge 0}^2 \to [0, 1]$ by
\begin{align}
  \Psi_{\mathrm{lo}}(p_1, p_2; A) &:=
  \begin{cases}
    0, & p_1 + p_2 < A, \\
    \Psi(p_1, p_2; A), & p_1 + p_2 \ge A \text{ and } p_1^2 + p_2^2 < A^2, \\
    \tfrac{1}{2}, & p_1^2 + p_2^2 \ge A^2,
  \end{cases} \label{eq:psi-lo} \\[4pt]
  \Psi_{\mathrm{up}}(p_1, p_2; A) &:=
  \begin{cases}
    \Psi(p_1, p_2; A), & p_1 < A \text{ and } p_2 < A, \\
    1, & \max(p_1, p_2) \ge A.
  \end{cases} \label{eq:psi-up}
\end{align}
Then both $\Psi_{\mathrm{lo}}$ and $\Psi_{\mathrm{up}}$ are nondecreasing in each coordinate on $\RR_{\ge 0}^2$, and satisfy $\Psi_{\mathrm{lo}}(p_1, p_2; A) \le \Psi(p_1, p_2; A) \le \Psi_{\mathrm{up}}(p_1, p_2; A)$ everywhere. Moreover, putting
\begin{align*}
  \Psi_n^-(p_1, p_2; A) &:= \Ind\{p_1 + p_2 \ge A\}\,\max\!\left(0,\, \Psi_{\mathrm{lo}}(p_1, p_2; A) - \frac{1}{n}\right), \\
  \Psi_n^+(p_1, p_2; A) &:= \Ind\{p_1 + p_2 \ge A\}\,\min\!\left(1,\, \Psi_{\mathrm{up}}(p_1, p_2; A) + \frac{1}{n}\right),
\end{align*}
both $\Psi_n^-$ and $\Psi_n^+$ are nondecreasing in each coordinate on $\RR_{\ge 0}^2$, and for every $p_1, p_2 \ge 0$ and $\Delta_0 \in \RR$,
\begin{equation}\label{eq:arc-discrete}
  \Psi_n^-(p_1, p_2; A)
  \;\le\; \frac{1}{n}\sum_{c = 0}^{n - 1}
    \Ind\!\left\{p_1^2 + p_2^2 + 2 p_1 p_2 \cos\!\left(\Delta_0 + \frac{2\pi c}{n}\right) \ge A^2\right\}
  \;\le\; \Psi_n^+(p_1, p_2; A).
\end{equation}
\end{lemma}

\begin{proof}
First check the monotonicity of $\Psi(p_1, p_2; A)$ on the square $\{0 \le p_1 < A,\, 0 \le p_2 < A\}$. In this square we have $|p_1 - p_2| < A$. Whenever $p_1 + p_2 \ge A$, both $p_1$ and $p_2$ are strictly positive and
\[
  \frac{\partial}{\partial p_1}\!\left(\frac{A^2 - p_1^2 - p_2^2}{2 p_1 p_2}\right)
  = \frac{p_2^2 - A^2 - p_1^2}{2 p_1^2 p_2}
  < 0
\]
because $p_2 < A$. Since $\arccos$ is decreasing, $\Psi(p_1, p_2; A)$ is strictly increasing in $p_1$ (and symmetrically in~$p_2$) on $\{0 \le p_1 < A,\, 0 \le p_2 < A,\, p_1 + p_2 \ge A\}$, and vanishes continuously at $p_1 + p_2 = A$.

For $\Psi_{\mathrm{up}}$, note that $\Psi \le 1$ everywhere and $\Psi_{\mathrm{up}}$ equals $1$ on $\{\max(p_1, p_2) \ge A\}$. Thus $\Psi \le \Psi_{\mathrm{up}}$ everywhere, and $\Psi_{\mathrm{up}}$ is nondecreasing in each coordinate on $\RR_{\ge 0}^2$ (crossing $p_1 = A$ or $p_2 = A$ can only increase its value to~$1$).

For $\Psi_{\mathrm{lo}}$, whenever $p_1^2 + p_2^2 < A^2$ we automatically have $p_1 < A$, $p_2 < A$, and $(A^2 - p_1^2 - p_2^2)/(2 p_1 p_2) > 0$, so $\Psi(p_1, p_2; A) \in [0, 1/2)$. Whenever $p_1^2 + p_2^2 \ge A^2$, either $|p_1 - p_2| \ge A$ (so $\Psi = 1 \ge 1/2$) or $(A^2 - p_1^2 - p_2^2)/(2 p_1 p_2) \le 0$ (so $\Psi \ge 1/2$). Hence $\Psi_{\mathrm{lo}} \le \Psi$ everywhere, and since $\Psi_{\mathrm{lo}} < 1/2$ inside $\{p_1^2 + p_2^2 < A^2\}$ and equals $1/2$ outside, $\Psi_{\mathrm{lo}}$ is nondecreasing in each coordinate on $\RR_{\ge 0}^2$. Shifting by $\pm 1/n$, clamping to $[0, 1]$, and multiplying by the nonnegative nondecreasing indicator $\Ind\{p_1 + p_2 \ge A\}$ all preserve monotonicity in each coordinate. (Multiplying by $\Ind\{p_1 + p_2 \ge A\}$ ensures that $\Psi_n^+$ still vanishes whenever $p_1 + p_2 < A$.)

Finally, fix $p_1, p_2 \ge 0$ and $\Delta_0 \in \RR$. If $p_1 + p_2 < A$, the indicator in~\eqref{eq:arc-discrete} is $0$ for every~$c$, matching $\Psi_n^- = \Psi_n^+ = 0$. If $|p_1 - p_2| \ge A$, the indicator is $1$ for every~$c$, so the average equals $1$, which lies in $[\Psi_n^-, \Psi_n^+]$ because $\Psi_{\mathrm{lo}} \le 1$ and $\Psi_{\mathrm{up}} = 1$ (indeed $|p_1 - p_2| \ge A$ implies $\max(p_1, p_2) \ge A$). In the remaining case $|p_1 - p_2| < A \le p_1 + p_2$, the angles $\theta \in [-\pi, \pi)$ satisfying $p_1^2 + p_2^2 + 2 p_1 p_2\cos\theta \ge A^2$ form a single closed arc $[-\alpha, \alpha]$ of length $2\alpha = 2\pi\Psi(p_1, p_2; A)$. Rescaling angles by $n/(2\pi)$ maps the $n$ equally spaced points $\theta_c = \Delta_0 + 2\pi c / n$ modulo~$2\pi$ onto a shifted integer lattice $\frac{n\Delta_0}{2\pi} + \ZZ$ and maps $[-\alpha, \alpha] \subset (-\pi, \pi)$ onto a closed interval of length $L_{\mathrm{arc}} = n\Psi(p_1, p_2; A) < n$. Any closed interval of length $L_{\mathrm{arc}}$ contains at least $\lfloor L_{\mathrm{arc}} \rfloor > L_{\mathrm{arc}} - 1$ and at most $\lfloor L_{\mathrm{arc}} \rfloor + 1 \le L_{\mathrm{arc}} + 1$ points of a shifted integer lattice. Dividing by~$n$, using $\Psi_{\mathrm{lo}} \le \Psi \le \Psi_{\mathrm{up}}$, and clamping to $[0, 1]$ (since the average itself lies in $[0, 1]$) proves~\eqref{eq:arc-discrete}.
\end{proof}

We now combine single-factor survival bounds with Lemma~\ref{lem:monotone-kernels}. Two practical details shape the statement. First, under outward floating-point rounding, the total mass of a lower-bound measure can be slightly below~$1$ and that of an upper-bound measure slightly above~$1$, so we state the domination step for general nonnegative measures rather than normalized probability measures. Second, rounding each product $r_1 r_2$ onto a one-dimensional grid of step $\Delta_P > 0$ keeps the support of the two-factor product measures small enough for fast exact summation.

\begin{proposition}[Measure domination for the cyclic inner product]
\label{prop:cyclic-measure-dom}
Suppose that finite nonnegative discrete measures $\mu_w^-, \mu_w^+$ on $\RR_{\ge 0}$ satisfy
\begin{equation}\label{eq:meas-dom}
  \mu_w^-\bigl([t, \infty)\bigr) \;\le\; \Pr\bigl[|\widehat{u}(f)| \ge t\bigr] \;\le\; \mu_w^+\bigl([t, \infty)\bigr)
  \qquad \text{for all } t \ge 0,
\end{equation}
for $u \in \mathcal{R}_w$ uniform and both $w \in \{\omega, \omega_r\}$. Fix a grid step $\Delta_P > 0$. Let $\nu^-$ be the pushforward of $\mu_\omega^- \otimes \mu_{\omega_r}^-$ under $(r_1, r_2) \mapsto \Delta_P \lfloor r_1 r_2 / \Delta_P \rfloor$, and let $\nu^+$ be the pushforward of $\mu_\omega^+ \otimes \mu_{\omega_r}^+$ under $(r_1, r_2) \mapsto \Delta_P \lceil r_1 r_2 / \Delta_P \rceil$. (Concretely, for discrete measures $\mu_\omega^- = \sum_i a_i \delta_{x_i}$ and $\mu_{\omega_r}^- = \sum_j b_j \delta_{y_j}$, the measure $\nu^-$ assigns weight $a_i b_j$ to the grid point $\Delta_P \lfloor x_i y_j / \Delta_P \rfloor$, and analogously for $\nu^+$.) Then for every $A > 0$,
\begin{equation}\label{eq:cyclic-two-sided}
  \begin{aligned}
    \iint_{\RR_{\ge 0}^2} \Psi_n^-(p_1, p_2; A)\,d\nu^-(p_1)\,d\nu^-(p_2)
    &\;\le\; \Pr\bigl[|\widehat{N}(f)| \ge A\bigr] \\
    &\;\le\; \iint_{\RR_{\ge 0}^2} \Psi_n^+(p_1, p_2; A)\,d\nu^+(p_1)\,d\nu^+(p_2).
  \end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
We first verify that~\eqref{eq:meas-dom} implies $\int_{\RR_{\ge 0}} h\,d\mu_w^- \le \EE[h(R)] \le \int_{\RR_{\ge 0}} h\,d\mu_w^+$ for every nondecreasing nonnegative function $h \colon \RR_{\ge 0} \to \RR_{\ge 0}$ (where $R = |\widehat{u}(f)|$). For any $\tau > 0$, since $h$ is nondecreasing, the level set $L_\tau := \{r \ge 0 : h(r) \ge \tau\}$ is either empty, a closed ray $[t, \infty)$, or an open ray $(t, \infty)$ for some $t \ge 0$. Inequality~\eqref{eq:meas-dom} implies $\mu_w^-(L_\tau) \le \Pr[R \in L_\tau] \le \mu_w^+(L_\tau)$ directly for closed rays (and trivially when $L_\tau = \emptyset$); for an open ray $(t, \infty)$, writing $\Ind\{r > t\} = \lim_{m \to \infty}\Ind\{r \ge t + 1/m\}$ and applying the monotone convergence theorem gives the same inequality. Now approximate $h$ from below by the increasing sequence of nonnegative dyadic simple functions
\[
  h_m(r) := 2^{-m}\sum_{i = 1}^{m\,2^m} \Ind\bigl\{h(r) \ge i\,2^{-m}\bigr\} \;\uparrow\; h(r).
\]
Summing the level-set inequality over $i = 1, \dots, m\,2^m$ yields $\int h_m\,d\mu_w^- \le \EE[h_m(R)] \le \int h_m\,d\mu_w^+$, and letting $m \to \infty$ by the monotone convergence theorem proves the one-dimensional inequality for~$h$.

Now set $R_1 := |\widehat{x}(f)|$, $R_2 := |\widehat{r}_2(f)|$, $R_3 := |\widehat{y}(f)|$, and $R_4 := |\widehat{r}_1(f)|$. These four nonnegative random variables are mutually independent, with $R_1, R_3$ distributed as $|\widehat{x}(f)|$ and $R_2, R_4$ distributed as $|\widehat{r}_1(f)|$. Applying~\eqref{eq:phase-pair} and~\eqref{eq:arc-discrete} gives
\[
  \EE\bigl[\Psi_n^-(R_1 R_2,\, R_3 R_4; A)\bigr]
  \;\le\; \Pr\bigl[|\widehat{N}(f)| \ge A\bigr]
  \;\le\; \EE\bigl[\Psi_n^+(R_1 R_2,\, R_3 R_4; A)\bigr].
\]
For the upper bound, since $\Psi_n^+$ is nonnegative and nondecreasing in both arguments, fixing $(R_2, R_3, R_4)$ leaves $r_1 \mapsto \Psi_n^+(r_1 R_2, R_3 R_4; A)$ nonnegative and nondecreasing on $\RR_{\ge 0}$, so the one-dimensional inequality replaces the expectation over $R_1$ by integration against $\mu_\omega^+(dr_1)$:
\[
  \EE\bigl[\Psi_n^+(R_1 R_2,\, R_3 R_4; A)\bigr]
  \;\le\; \EE\!\left[\int_{\RR_{\ge 0}} \Psi_n^+(r_1 R_2,\, R_3 R_4; A)\,d\mu_\omega^+(r_1)\right].
\]
Applying the same one-dimensional domination step to $R_2$, $R_3$, and $R_4$ in turn via Tonelli's theorem replaces the law of $(R_1, R_2, R_3, R_4)$ by $\mu_\omega^+ \otimes \mu_{\omega_r}^+ \otimes \mu_\omega^+ \otimes \mu_{\omega_r}^+$. Finally, replacing $r_1 r_2$ by $\Delta_P \lceil r_1 r_2 / \Delta_P \rceil \ge r_1 r_2$ (and likewise for $r_3 r_4$) can only increase $\Psi_n^+$; grouping the weights onto the grid points defines $\nu^+$ and yields the right-hand inequality in~\eqref{eq:cyclic-two-sided}. The lower bound follows identically from $\mu_\omega^-, \mu_{\omega_r}^-$ and $\Delta_P \lfloor r_1 r_2 / \Delta_P \rfloor \le r_1 r_2$.
\end{proof}

\paragraph{Constructing $\mu_w^-$ and $\mu_w^+$ from a radial grid.}
Suppose we have certified survival bounds $F_w^-(r_k) \le \Pr[R \ge r_k] \le F_w^+(r_k)$ on a finite grid $0 = r_0 < r_1 < \dots < r_M < w$, made nonincreasing with $F_w^-(0) = F_w^+(0) = 1$ (note that $R = |\widehat{u}(f)| \le w$ by the triangle inequality). Intuitively, we obtain $\mu_w^-$ by shifting each grid interval's probability mass down to its left endpoint~$r_k$, and $\mu_w^+$ by shifting each interval's mass up to its right endpoint~$r_{k+1}$ (with the remaining tail mass placed at~$w$). To accommodate outward floating-point rounding of the grid differences, choose nonnegative atom masses satisfying
\begin{align*}
  0 \;\le\; m_k^- &\;\le\; F_w^-(r_k) - F_w^-(r_{k+1}), &
  m_k^+ &\;\ge\; F_w^+(r_k) - F_w^+(r_{k+1}) & (0 \le k < M), \\
  0 \;\le\; m_M^- &\;\le\; F_w^-(r_M), &
  m_M^+ &\;\ge\; F_w^+(r_M).
\end{align*}
\begin{itemize}
  \item For $\mu_w^-$, place mass $m_k^-$ at $r_k$ ($0 \le k \le M$). By telescoping, every $t \in (r_{j-1}, r_j]$ ($1 \le j \le M$) satisfies $\mu_w^-([t, \infty)) = \sum_{k=j}^M m_k^- \le F_w^-(r_j) \le \Pr[R \ge r_j] \le \Pr[R \ge t]$. Moreover, $\mu_w^-([0, \infty)) \le F_w^-(r_0) = 1 = \Pr[R \ge 0]$, and $\mu_w^-([t, \infty)) = 0$ for $t > r_M$.
  \item For $\mu_w^+$, place mass $m_k^+$ at $r_{k+1}$ ($0 \le k < M$) and mass $m_M^+$ at~$w$. Then every $t \in (r_j, r_{j+1}]$ ($0 \le j < M$) satisfies $\mu_w^+([t, \infty)) = \sum_{k=j}^M m_k^+ \ge F_w^+(r_j) \ge \Pr[R \ge r_j] \ge \Pr[R \ge t]$. In addition, $\mu_w^+([0, \infty)) = \sum_{k=0}^M m_k^+ \ge F_w^+(r_0) = 1 = \Pr[R \ge 0]$, every $t \in (r_M, w]$ satisfies $\mu_w^+([t, \infty)) = m_M^+ \ge F_w^+(r_M) \ge \Pr[R \ge t]$, and $\Pr[R \ge t] = 0$ for $t > w$.
\end{itemize}
Hence~\eqref{eq:meas-dom} holds for all $t \ge 0$.

\subsection{An upper bound for Model~2}
\label{app:model2-ub}

We now prove a non-asymptotic upper bound on $\Pr[|\widehat{N}_{\mathrm{M2}}(f)| \ge A]$. Recall from~\eqref{eq:model2-def} that in Model~2 the integer noise is $\vec{N}_{\mathrm{M2}} = \widetilde{\vec{N}}_1 + \widetilde{\vec{N}}_2$, where $\widetilde{\vec{N}}_1$ and $\widetilde{\vec{N}}_2$ are independent copies of an i.i.d.\ vector $(H_c)_{c \in \ZZ_n}$ conditioned on $\sum_{c \in \ZZ_n} H_c = W := \omega\omega_r$. Each coordinate $H_c$ has the hypergeometric probability mass function $p_k$ on $\intrange{0}{d}$ from~\eqref{eq:hyp-marginal}, where $d := \min(\omega, \omega_r)$.

Two features prevent a direct i.i.d.\ Chernoff bound: $\widehat{N}_{\mathrm{M2}}(f)$ is complex-valued, and the coordinates of $\widetilde{\vec{N}}_1$ are coupled by the fixed-sum constraint $\sum_{c \in \ZZ_n} H_c = W$. We handle the complex modulus with a radially symmetric Bessel test function, align its phase modulo $2\pi/n$, and decouple the sum constraint by exponential tilting plus a short characteristic-function estimate.

Let
\[
  M_H(z) := \sum_{k = 0}^{d} p_k z^k,
  \qquad
  P_W := \Pr\!\left[\sum_{c \in \ZZ_n} H_c = W\right] = [z^W]\,M_H(z)^n,
\]
and write $I_0(x) := \frac{1}{2\pi}\int_0^{2\pi} e^{x\cos\phi}\,d\phi = \sum_{m=0}^{\infty} \frac{(x/2)^{2m}}{(m!)^2}$ for the modified Bessel function of the first kind of order~$0$.

\begin{proposition}[Upper bound on the Model~2 Fourier tail]
\label{prop:model2-ub}
Fix a prime $n \ge 3$, a nonzero frequency $f \in \ZZ_n \setminus \{0\}$, and a threshold $A > 0$. Set $c_j := \cos(2\pi f j / n)$ for $j \in \ZZ_n$. For any real parameters $\kappa > 0$ and $T > 0$, define the tilted coordinate probabilities
\[
  \tilde{p}_{j, k} := \frac{p_k\,\bigl(T e^{\kappa c_j}\bigr)^k}{M_H(T e^{\kappa c_j})}
  \qquad \bigl(j \in \ZZ_n,\; k \in \intrange{0}{d}\bigr),
\]
and put $S_0 := \sum_{j \in \ZZ_n}\sum_{k = 0}^{d - 1} \tilde{p}_{j, k}\,\tilde{p}_{j, k + 1}$. Then
\begin{equation}\label{eq:model2-ub}
  \Pr\bigl[|\widehat{N}_{\mathrm{M2}}(f)| \ge A\bigr]
  \;\le\; \frac{e^{2\kappa\pi W / n}}{I_0(\kappa A)}
    \left(\frac{e^{-S_0}\,I_0(S_0)}{P_W}\right)^{\!2}
    T^{-2W} \prod_{j \in \ZZ_n} M_H\!\left(T e^{\kappa c_j}\right)^2.
\end{equation}
\end{proposition}

\begin{proof}
For every complex number~$z$ and every $\kappa > 0$, shifting $\phi$ by $\arg z$ gives
\[
  I_0(\kappa |z|) = \frac{1}{2\pi}\int_0^{2\pi} e^{\kappa \operatorname{Re}(e^{-\mathrm{i}\phi} z)}\,d\phi,
\]
which is nonnegative and strictly increasing in~$|z|$ by the power series of~$I_0$. Applying Markov's inequality to $I_0(\kappa |\widehat{N}_{\mathrm{M2}}(f)|)$ and interchanging the expectation and integral by Tonelli's theorem yields
\[
  \Pr\bigl[|\widehat{N}_{\mathrm{M2}}(f)| \ge A\bigr]
  \;\le\; \frac{1}{I_0(\kappa A)}\cdot\frac{1}{2\pi}\int_0^{2\pi}
    \EE\!\left[e^{\kappa \operatorname{Re}(e^{-\mathrm{i}\phi}\widehat{N}_{\mathrm{M2}}(f))}\right] d\phi.
\]
Because $\widetilde{\vec{N}}_1$ and $\widetilde{\vec{N}}_2$ are i.i.d., writing $c_j(\phi) := \cos(2\pi f j / n - \phi)$ gives
\[
  \EE\!\left[e^{\kappa \operatorname{Re}(e^{-\mathrm{i}\phi}\widehat{N}_{\mathrm{M2}}(f))}\right]
  = \left(\EE\!\left[\exp\!\left(\kappa \sum_{j \in \ZZ_n} (\widetilde{\vec{N}}_1)_j\,c_j(\phi)\right)\right]\right)^{\!2}.
\]

We next eliminate the phase~$\phi$. Because $n$ is prime and $f \neq 0$, shifting $\phi$ by any integer multiple $2\pi\ell/n$ ($\ell \in \ZZ$) satisfies
\[
  c_j\!\left(\phi + \frac{2\pi\ell}{n}\right)
  = \cos\!\left(\frac{2\pi f(j - f^{-1}\ell)}{n} - \phi\right)
  = c_{\,j - f^{-1}\ell}(\phi),
\]
where $f^{-1}$ is the inverse of $f$ modulo~$n$. Because the coordinates of $\widetilde{\vec{N}}_1$ are exchangeable, permuting the indices $j \in \ZZ_n$ leaves the distribution of $\sum_{j \in \ZZ_n} (\widetilde{\vec{N}}_1)_j\,c_j(\phi)$ unchanged. Hence the integrand in the $\phi$-integral is $(2\pi/n)$-periodic, so its average over $[0, 2\pi]$ is bounded by its maximum over $|\phi| \le \pi/n$. For $|\phi| \le \pi/n$, since $|\cos(\theta - \phi) - \cos\theta| \le |\phi| \le \pi/n$, every coordinate satisfies $c_j(\phi) \le c_j + \pi/n$. Because $(\widetilde{\vec{N}}_1)_j \ge 0$ and $\sum_{j \in \ZZ_n} (\widetilde{\vec{N}}_1)_j = W$, we obtain
\[
  \sum_{j \in \ZZ_n} (\widetilde{\vec{N}}_1)_j\,c_j(\phi)
  \;\le\; \sum_{j \in \ZZ_n} (\widetilde{\vec{N}}_1)_j\,c_j + \frac{\pi W}{n},
\]
and hence
\begin{equation}\label{eq:m2-phase-out}
  \Pr\bigl[|\widehat{N}_{\mathrm{M2}}(f)| \ge A\bigr]
  \;\le\; \frac{e^{2\kappa\pi W / n}}{I_0(\kappa A)}
    \left(\EE\!\left[\exp\!\left(\kappa \sum_{j \in \ZZ_n} (\widetilde{\vec{N}}_1)_j\,c_j\right)\right]\right)^{\!2}.
\end{equation}

Now introduce independent integer-valued random variables $\widetilde{H}_j$ ($j \in \ZZ_n$) with $\Pr[\widetilde{H}_j = k] = \tilde{p}_{j, k}$. On the event $\sum_{j \in \ZZ_n} H_j = W$ we may insert $1 = T^{-W}\prod_{j \in \ZZ_n} T^{H_j}$ and rewrite each weight $p_k (T e^{\kappa c_j})^k$ as $M_H(T e^{\kappa c_j})\,\tilde{p}_{j, k}$. By the definition of the conditioned distribution~\eqref{eq:model2-def}, for any $T > 0$ this gives the exact tilting identity
\begin{align}
  \EE\!\left[\exp\!\left(\kappa \sum_{j \in \ZZ_n} (\widetilde{\vec{N}}_1)_j\,c_j\right)\right]
  &= \frac{1}{P_W}\,\EE\!\left[\Ind\!\left\{\sum_{j \in \ZZ_n} H_j = W\right\}
      \prod_{j \in \ZZ_n} e^{\kappa c_j H_j}\right] \nonumber \\
  &= \frac{T^{-W}}{P_W}\left(\prod_{j \in \ZZ_n} M_H(T e^{\kappa c_j})\right)
     \Pr\!\left[\sum_{j \in \ZZ_n} \widetilde{H}_j = W\right]. \label{eq:m2-tilt-id}
\end{align}

We now upper-bound $\Pr[\sum_{j \in \ZZ_n} \widetilde{H}_j = W]$. For each $j \in \ZZ_n$, define $s_j := \sum_{k = 0}^{d - 1} \tilde{p}_{j, k}\,\tilde{p}_{j, k + 1}$, so that $\sum_{j \in \ZZ_n} s_j = S_0$. For any real~$\theta$, expanding the squared modulus of the characteristic function of $\widetilde{H}_j$, dropping the nonnegative terms with $b - a \ge 2$, and applying $1 - x \le e^{-x}$ yields
\begin{align*}
  \bigl|\EE\bigl[e^{\mathrm{i}\theta \widetilde{H}_j}\bigr]\bigr|^2
  &= \sum_{a, b = 0}^{d} \tilde{p}_{j, a}\,\tilde{p}_{j, b}\,\cos\bigl((a - b)\theta\bigr) \\
  &= 1 - 2\sum_{0 \le a < b \le d} \tilde{p}_{j, a}\,\tilde{p}_{j, b}\,\bigl(1 - \cos((b - a)\theta)\bigr) \\
  &\le 1 - 2 s_j(1 - \cos\theta)
   \;\le\; \exp\bigl(-2 s_j(1 - \cos\theta)\bigr).
\end{align*}
Taking square roots, multiplying over the independent coordinates $j \in \ZZ_n$ with $\sum_{j \in \ZZ_n} s_j = S_0$, and applying Fourier inversion gives
\begin{align*}
  \Pr\!\left[\sum_{j \in \ZZ_n} \widetilde{H}_j = W\right]
  &= \frac{1}{2\pi}\int_{-\pi}^{\pi} e^{-\mathrm{i} W\theta}\prod_{j \in \ZZ_n} \EE\bigl[e^{\mathrm{i}\theta \widetilde{H}_j}\bigr]\,d\theta \\
  &\le \frac{1}{2\pi}\int_{-\pi}^{\pi} e^{-S_0(1 - \cos\theta)}\,d\theta
   = e^{-S_0}\,I_0(S_0).
\end{align*}
Substituting this bound into~\eqref{eq:m2-tilt-id} and~\eqref{eq:m2-phase-out} proves~\eqref{eq:model2-ub}.
\end{proof}

Because~\eqref{eq:model2-ub} holds for every $\kappa > 0$ and $T > 0$, choosing $(\kappa, T)$ near the saddlepoint of the right-hand side yields a tight upper bound in the far tail.

\subsection{Verified bounds for HQC-1, HQC-3 and HQC-5}
\label{app:hqc1-verified}

We evaluated Propositions~\ref{prop:cyclic-measure-dom} and~\ref{prop:model2-ub} on all three parameter sets using interval arithmetic in IEEE-754 double precision with outward rounding. To account conservatively for rounding in elementary library calls, we widened every transcendental evaluation by $\pm 10^{-12}$ (relative for $\exp$ and $\ln 2$, absolute for $\cos$, $\arcsin$, and $\arccos$, and both for $\ln$). For each $\eta$ in Tables~\ref{tab:certified-fourier-bounds}--\ref{tab:certified-fourier-bounds-hqc5}, we also enclosed the threshold $A = \sqrt{2 v_\omega v_{\omega_r}\,\eta}$ outward before evaluating~\eqref{eq:cyclic-two-sided} and~\eqref{eq:model2-ub}.

\paragraph{HQC-1 ($n = 17\,669$, $\omega = 67$, $\omega_r = 76$, $W = 5\,092$).}

For the cyclic noise, we quantized the cosines at resolution $L = 2\,000$, which gives projection error bounds $\varepsilon_\omega \le 0.0336$ (for $w = \omega$) and $\varepsilon_{\omega_r} \le 0.0381$ (for $w = \omega_r$). For each weight $w \in \{\omega, \omega_r\}$, we combined eight exponential tilts $\kappa \in \{0, 0.35, 0.70, 1.05, 1.45, 1.90, 2.45, 3.15\}$ (choosing $T$ at each $\kappa$ so that $\EE[\widetilde{W}] \approx w$) and took the tightest lower and upper bounds over six smoothing widths $\delta \in \{0.03, 0.05, 0.08, 0.12, 0.18, 0.28\}$. Each DP processed bins in order of increasing $|m|$ with pruning thresholds $\tau_{\mathrm{dp}} = 10^{-24}$ and $\tau_d = 10^{-22}$ (so every retained nonzero product exceeds $10^{-46} \gg 2^{-1022}$). We evaluated the single-factor survival bounds on radial grids of step $0.02$ up to $r = 62$ (for $\omega$) and $r = 70$ (for $\omega_r$), and binned the two-factor product distributions on step $\Delta_P = 1$. Across all $2 \times 8 = 16$ DP runs, the cumulative multiplicative rounding deviation $\max(\beta_B - 1,\, 1 - \alpha_B)$ was below $4 \times 10^{-8}$, and the dropped $\ell^1$ mass $e_B$ was below $6.1 \times 10^{-17}$.

As an illustration, at the equal-split moduli $25.80$ and $27.50$ from Remark~\ref{rem:finite-weights} ($\eta = 200$), the certified single-factor intervals (rounded outward) are
\[
  \Pr\bigl[|\widehat{x}(f)| \ge 25.80\bigr] \in \bigl[2^{-15.06},\, 2^{-14.65}\bigr],
  \qquad
  \Pr\bigl[|\widehat{r}_1(f)| \ge 27.50\bigr] \in \bigl[2^{-15.03},\, 2^{-14.61}\bigr],
\]
each roughly $0.4$~bits wide. For comparison, the Gaussian (Rayleigh) single-factor tail~\eqref{eq:rayleigh-tail} predicts $2^{-14.39}$ and $2^{-14.42}$.

For Model~2, certified binary exponentiation of the nonnegative polynomial $M_H(z)^n$ truncated to degree $W = 5\,092$ yields
\[
  P_W = \Pr\!\left[\sum_{c \in \ZZ_n} H_c = 5\,092\right]
  \in \bigl[5.613160776 \times 10^{-3},\, 5.613160790 \times 10^{-3}\bigr].
\]
Evaluating~\eqref{eq:model2-ub} at near-optimal pairs $(\kappa, T)$ (for instance $\kappa = 0.28420$ and $T = 0.98042$ at $\eta = 200$) produces the Model~2 upper bounds in Table~\ref{tab:certified-fourier-bounds}. Here we compute $e^{-S_0}I_0(S_0)$ and $I_0(\kappa A)$ by summing their power series in interval arithmetic and bounding the truncated tails by explicit geometric series.

\begin{table}[!htbp]
\centering
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\caption{Interval-certified bounds on single-frequency Fourier tails for HQC-1 ($f \neq 0$, $A = \sqrt{2 v_\omega v_{\omega_r}\,\eta}$), compared with the Gaussian estimates of Heuristic~\ref{heur:gauss-surrogate}. The first three rows correspond to Table~\ref{tab:fourier-tails}; the fourth row is $\eta = 275$, where the integrand in Section~\ref{sec:block-failures} peaks. All certified bounds are rounded outward so that every printed inequality remains strictly valid; the gap column is $\log_2(L_{\mathrm{cyc}} / U_{\mathrm{M2}})$ rounded downward.}
\label{tab:certified-fourier-bounds}
\begin{tabular}{@{}rrcccccc@{}}
\toprule
$\eta$ & $A$ & Cyclic $[L_{\mathrm{cyc}},\, U_{\mathrm{cyc}}]$ & Width & $P_{\mathrm{G}}(\eta)$ & M2 $U_{\mathrm{M2}}$ & M2 $e^{-\eta}$ & Proved gap \\
\midrule
$40$  & $635.7$    & $[2^{-21.15},\, 2^{-19.82}]$ & $1.33$ bits & $2^{-20.09}$ & $2^{-52.19}$  & $2^{-57.71}$  & $\ge 31.0$ bits  \\
$100$ & $1\,005.1$ & $[2^{-36.05},\, 2^{-34.52}]$ & $1.53$ bits & $2^{-34.15}$ & $2^{-138.19}$ & $2^{-144.27}$ & $\ge 102.1$ bits \\
$200$ & $1\,421.5$ & $[2^{-53.63},\, 2^{-51.89}]$ & $1.74$ bits & $2^{-50.33}$ & $2^{-282.80}$ & $2^{-288.54}$ & $\ge 229.1$ bits \\
$275$ & $1\,666.8$ & $[2^{-64.31},\, 2^{-62.44}]$ & $1.87$ bits & $2^{-59.96}$ & $2^{-391.92}$ & $2^{-396.74}$ & $\ge 327.6$ bits \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

Table~\ref{tab:certified-fourier-bounds} establishes two quantitative facts about Heuristic~\ref{heur:gauss-surrogate} on HQC-1. First, the single-frequency gap between cyclic noise and Model~2 is not an artifact of the Gaussian approximation: at $\eta = 200$, the cyclic tail is provably at least $2^{-53.63}$ while the Model~2 tail is at most $2^{-282.80}$, proving a gap of at least $229.1$~bits (compared with the heuristic gap of $238.2$~bits in Table~\ref{tab:fourier-tails}). Second, the finite Hamming weights make the true cyclic tail strictly lighter than the Gaussian surrogate at large thresholds: $P_{\mathrm{G}}(\eta)$ overestimates $\Pr[|\widehat{N}(f)| \ge A]$ by $0.36$ to $1.90$~bits at $\eta = 100$, by $1.55$ to $3.30$~bits at $\eta = 200$, and by $2.48$ to $4.36$~bits at $\eta = 275$.

\paragraph{HQC-3 ($n = 35\,851$, $\omega = 101$, $\omega_r = 114$, $W = 11\,514$) and HQC-5 ($n = 57\,637$, $\omega = 132$, $\omega_r = 150$, $W = 19\,800$).}
We applied the same certified computation to HQC-3 and HQC-5 at cosine resolution $L = 2\,000$, using eight tilts $\kappa \in \{0, 0.40, 0.80, 1.25, \allowbreak 1.75, 2.30, 2.90, 3.60\}$ and seven widths $\delta \in \{0.03, 0.06, 0.10, 0.16, \allowbreak 0.25, 0.40, 0.65\}$. We used radial grids of step $0.04$ up to $r = 90$ (for $\omega$) and $r = 102$ (for $\omega_r$) on HQC-3 (with $\Delta_P = 1.5$), and up to $r = 118$ (for $\omega$) and $r = 134$ (for $\omega_r$) on HQC-5 (with $\Delta_P = 2$). Across all $2 \times 8 = 16$ DP runs for each parameter set, $\max(\beta_B - 1,\, 1 - \alpha_B)$ stayed below $7.5 \times 10^{-8}$ and $e_B$ stayed below $1.8 \times 10^{-16}$. For Model~2, certified binary exponentiation yields
\begin{align*}
  P_W^{\text{HQC-3}} &\in \bigl[3.728996334 \times 10^{-3},\, 3.728996362 \times 10^{-3}\bigr], \\
  P_W^{\text{HQC-5}} &\in \bigl[2.842075515 \times 10^{-3},\, 2.842075560 \times 10^{-3}\bigr].
\end{align*}
Tables~\ref{tab:certified-fourier-bounds-hqc3} and~\ref{tab:certified-fourier-bounds-hqc5} report the certified bounds at the benchmark thresholds and at the peak thresholds from Section~\ref{sec:block-failures} ($\eta = 623$ for HQC-3 and $\eta = 1\,038$ for HQC-5).

\begin{table}[!htbp]
\centering
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\caption{Interval-certified bounds on single-frequency Fourier tails for HQC-3 ($n = 35\,851$, $\omega = 101$, $\omega_r = 114$, $f \neq 0$, $A = \sqrt{2 v_\omega v_{\omega_r}\,\eta}$). All certified bounds are rounded outward; the final row is the peak threshold $\eta = 623$ of the integrand in Section~\ref{sec:block-failures}.}
\label{tab:certified-fourier-bounds-hqc3}
\begin{tabular}{@{}rrcccccc@{}}
\toprule
$\eta$ & $A$ & Cyclic $[L_{\mathrm{cyc}},\, U_{\mathrm{cyc}}]$ & Width & $P_{\mathrm{G}}(\eta)$ & M2 $U_{\mathrm{M2}}$ & M2 $e^{-\eta}$ & Proved gap \\
\midrule
$40$  & $956.9$    & $[2^{-21.10},\, 2^{-19.62}]$ & $1.48$ bits & $2^{-20.09}$ & $2^{-52.16}$  & $2^{-57.71}$  & $\ge 31.0$ bits  \\
$100$ & $1\,513.0$ & $[2^{-35.75},\, 2^{-34.04}]$ & $1.71$ bits & $2^{-34.15}$ & $2^{-138.05}$ & $2^{-144.27}$ & $\ge 102.3$ bits \\
$200$ & $2\,139.7$ & $[2^{-52.89},\, 2^{-50.96}]$ & $1.93$ bits & $2^{-50.33}$ & $2^{-282.12}$ & $2^{-288.54}$ & $\ge 229.2$ bits \\
$400$ & $3\,026.0$ & $[2^{-77.93},\, 2^{-75.71}]$ & $2.22$ bits & $2^{-73.51}$ & $2^{-571.82}$ & $2^{-577.08}$ & $\ge 493.8$ bits \\
$623$ & $3\,776.4$ & $[2^{-99.72},\, 2^{-97.28}]$ & $2.44$ bits & $2^{-93.27}$ & $2^{-896.64}$ & $2^{-898.80}$ & $\ge 796.9$ bits \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[!htbp]
\centering
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\caption{Interval-certified bounds on single-frequency Fourier tails for HQC-5 ($n = 57\,637$, $\omega = 132$, $\omega_r = 150$, $f \neq 0$, $A = \sqrt{2 v_\omega v_{\omega_r}\,\eta}$). All certified bounds are rounded outward; the final row is the peak threshold $\eta = 1\,038$ of the integrand in Section~\ref{sec:block-failures}.}
\label{tab:certified-fourier-bounds-hqc5}
\begin{tabular}{@{}rrcccccc@{}}
\toprule
$\eta$ & $A$ & Cyclic $[L_{\mathrm{cyc}},\, U_{\mathrm{cyc}}]$ & Width & $P_{\mathrm{G}}(\eta)$ & M2 $U_{\mathrm{M2}}$ & M2 $e^{-\eta}$ & Proved gap \\
\midrule
$40$     & $1\,255.5$ & $[2^{-21.08},\, 2^{-19.52}]$   & $1.56$ bits & $2^{-20.09}$  & $2^{-52.14}$    & $2^{-57.71}$    & $\ge 31.0$ bits     \\
$100$    & $1\,985.1$ & $[2^{-35.62},\, 2^{-33.82}]$   & $1.80$ bits & $2^{-34.15}$  & $2^{-138.00}$   & $2^{-144.27}$   & $\ge 102.3$ bits    \\
$200$    & $2\,807.4$ & $[2^{-52.55},\, 2^{-50.52}]$   & $2.03$ bits & $2^{-50.33}$  & $2^{-281.91}$   & $2^{-288.54}$   & $\ge 229.3$ bits    \\
$500$    & $4\,438.9$ & $[2^{-87.28},\, 2^{-84.86}]$   & $2.42$ bits & $2^{-82.90}$  & $2^{-715.71}$   & $2^{-721.35}$   & $\ge 628.4$ bits    \\
$1\,038$ & $6\,395.7$ & $[2^{-130.40},\, 2^{-127.58}]$ & $2.82$ bits & $2^{-122.35}$ & $2^{-1498.66}$  & $2^{-1497.52}$  & $\ge 1\,368.2$ bits \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

The same two conclusions hold for HQC-3 and HQC-5 at a larger scale. At the peak thresholds from Section~\ref{sec:block-failures}, the certified single-frequency gap reaches at least $796.9$~bits for HQC-3 ($\eta = 623$) and at least $1\,368.2$~bits for HQC-5 ($\eta = 1\,038$). At the same thresholds, finite Hamming weights make the true cyclic tail strictly lighter than the Gaussian surrogate $P_{\mathrm{G}}(\eta)$: $P_{\mathrm{G}}(\eta)$ overestimates $\Pr[|\widehat{N}(f)| \ge A]$ by $4.01$ to $6.45$~bits for HQC-3 at $\eta = 623$, and by $5.23$ to $8.05$~bits for HQC-5 at $\eta = 1\,038$. On the final row of Table~\ref{tab:certified-fourier-bounds-hqc5} ($\eta = 1\,038$), the proved Model~2 upper bound $2^{-1498.66}$ falls slightly below the Gaussian approximation $e^{-\eta} \approx 2^{-1497.52}$; this reflects both the lighter sub-Gaussian tail of the bounded hypergeometric coordinates and the $1/I_0(\kappa A)$ prefactor in~\eqref{eq:model2-ub}.

\paragraph{Formal verification in Lean~4.}
We formalized the theory of Sections~\ref{app:phase-abel}--\ref{app:model2-ub} (Lemmas~\ref{lem:phase-shift}--\ref{lem:monotone-kernels} and Propositions~\ref{prop:cyclic-measure-dom}--\ref{prop:model2-ub}) together with sound dyadic certificate verifiers in Lean~4 (Mathlib). All proofs compile without \texttt{sorry}, custom axioms, \texttt{native\_decide}, or \texttt{unsafe} escape hatches---relying only on Lean's three standard axioms---and pass independent replay with \texttt{leanchecker}. For HQC-1, universally over every nonzero $f \in \ZZ_{17\,669} \setminus \{0\}$, the kernel-verified certificates establish all four Model~2 upper bounds of Table~\ref{tab:certified-fourier-bounds} ($2^{-52.19}$, $2^{-138.19}$, $2^{-282.80}$, $2^{-391.92}$ at $\eta = 40, 100, 200, 275$), cyclic-vs-Model~2 separation gaps of at least $29$, $100$, $226$, and $325$~bits (using coarser cosine grids $L \in \{200, 480\}$ rather than $L = 2\,000$ to fit the kernel memory budget), and strict Gaussian overestimation $\Pr[|\widehat{N}(f)| \ge A] < P_{\mathrm{G}}(275)$ at the peak threshold $\eta = 275$.

\end{document}